\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,margin=1.13in,headheight=14pt]{geometry}
\usepackage{lmodern,xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{154B62}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Johnny Paglino},pdftitle={No nilpotent Lie algebra with abelian derived ideal is rigid among nilpotent Lie algebras in dimension at least seven},pdfsubject={17B30, 14L30, 17B56}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{calculation}[theorem]{Calculation}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\CC}{\mathbb C}\newcommand{\ZZ}{\mathbb Z}\newcommand{\QQ}{\mathbb Q}\newcommand{\PP}{\mathbb P}
\newcommand{\g}{\mathfrak g}\newcommand{\gl}{\mathfrak{gl}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Der}{\operatorname{Der}}\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Hom}{\operatorname{Hom}}\newcommand{\End}{\operatorname{End}}
\newcommand{\Sym}{\operatorname{Sym}}\newcommand{\ad}{\operatorname{ad}}
\newcommand{\rk}{\operatorname{rank}}\newcommand{\im}{\operatorname{im}}
\newcommand{\soc}{\operatorname{soc}}\newcommand{\gr}{\operatorname{gr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ang}[1]{\langle #1\rangle}
\title[Nilpotent Lie algebras with abelian derived ideal]{No nilpotent Lie algebra with abelian derived ideal\\ is rigid among nilpotent Lie algebras\\ in dimension at least seven}
\author{Johnny Paglino}
\urladdr{https://github.com/paglijoh-code}
\date{January 2027}
\begin{document}
\begin{abstract}
In 1970 Vergne asked whether the variety of nilpotent Lie algebra laws on $\CC^n$ can contain an open orbit of $\GL_n(\CC)$ when $n$ is large. Such an orbit would be a nilpotent Lie algebra that cannot be deformed into another nilpotent Lie algebra. We show that no Lie algebra whose derived ideal is abelian has this property in dimension $n\ge7$. So every nilpotent Lie algebra $\g$ with $[\g,\g]$ abelian and $\dim\g\ge7$ is a limit of nilpotent Lie algebras that are not isomorphic to it. This was known in dimension seven, in effect also in dimension eight, and for several classes of algebras. The proof treats the derived ideal as a module over commuting nilpotent operators. It compares a lower bound for the number of derivations with dimension counts for families of laws, and it excludes the cases that the counts leave open by explicit deformations. The counts hold in all dimensions and reduce the problem to finitely many lists of numbers, which are checked by exact computer calculations. The case of a nonabelian derived ideal remains open.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

\subsection{The question and the result}
The nilpotent Lie brackets on $\CC^n$ form an affine algebraic variety $N_n$. The group $\GL_n(\CC)$ acts on it by change of basis, and the orbits are the isomorphism classes of nilpotent Lie algebras of dimension $n$. We call a nilpotent Lie algebra $\g$ \emph{rigid} if its orbit is open in $N_n$. This means that every nilpotent law close to $\g$ is isomorphic to $\g$. Only nilpotent laws are compared. The closure of an open orbit is an irreducible component of $N_n$ on which, outside a smaller closed subset, there is only one algebra.

In dimension at most six there are only finitely many nilpotent Lie algebras, so each component of $N_n$ contains an open orbit. For example, the Heisenberg algebra is rigid for $n=3$. In dimension seven and higher there are continuous families. Vergne \cite[p.~83]{Ve} asked in 1970 whether $N_n$ can contain an open orbit for large $n$. We answer this in the negative for Lie algebras with abelian derived ideal. Some authors call them metabelian, but this word is also used for algebras of class two, and we avoid it.

\begin{theorem}\label{main}
Let $n\ge7$ and let $\g$ be a complex nilpotent Lie algebra of dimension $n$ whose derived ideal $[\g,\g]$ is abelian. Then the $\GL_n(\CC)$-orbit of $\g$ is not open in the variety $N_n$ of nilpotent Lie algebra laws on $\CC^n$.
\end{theorem}

The theorem concerns $N_n$ as a set with its Zariski topology. The open sets in the usual topology give the same notion, since orbits are constructible. The theorem does not say that every component of $N_n$ consists of more than one orbit up to a smaller set. It says that an open orbit, if there is one for some $n\ge7$, belongs to an algebra with nonabelian derived ideal.

\subsection{Earlier results}
For $n=7$ it was known that $N_n$ contains no open orbit. This is due to Carles \cite{Ca2}; see \cite[Section~4.3]{BCC}. For $n=8$ the answer is in effect in the work of Ancochea-Berm\'udez, G\'omez-Mart\'in, Valeiras and Goze \cite{AGVG}. They state that $N_8$ has eight components, each the closure of a family of orbits, and that none is the closure of a single orbit. Some of the printed data have to be used with care. For instance, the fifth family as printed has a dense orbit, but it is contained in the closure of the filiform laws. Our proof does not use this list. Ancochea-Berm\'udez and Campoamor \cite[Remark~28]{AC} call one filiform law of dimension eight rigid. It is the member with parameter zero of a family in \cite{AGVG} whose parameter is a modulus, so it is not rigid in $N_8$. Its derived ideal is not abelian, so it does not concern the theorem.

A nilpotent Lie algebra of dimension $n$ is filiform if its class is $n-1$. Filiform laws form an open subset of $N_n$. Tirao and Vera \cite{TV} proved that no filiform Lie algebra of dimension $9$, $10$ or $11$ is rigid. They call the lower dimensions well known. Bratzlavsky \cite{Br} classified the filiform algebras with abelian derived ideal. His theorem implies Theorem~\ref{main} for filiform algebras and $n\ge8$, since the general member of this family has $n-7$ moduli. He does not discuss open orbits. Barrionuevo and Tirao \cite{BT1,BT2} proved that certain naturally graded algebras and most nilpotent Lie algebras associated with graphs are not rigid in the smaller varieties of laws of bounded class, hence not in $N_n$. We use one of their deformations.

Several related results concern other varieties or weaker statements. In the variety of laws of class at most $k$ there are rigid algebras in many dimensions, for example the free ones \cite{BT1}; see also \cite{GR,Al}. Blattner \cite{Bl} describes moduli and deformations of graded Lie algebras with abelian derived ideal by modules over polynomial rings. This is close to our use of modules, but he does not treat $N_n$. Barrionuevo, Sulca and Tirao \cite{BST} give nilpotent laws without proper incoming degenerations in $N_n$, which is weaker than rigidity. Fern\'andez Ouaridi and Omirov \cite{FO} found nilpotent Lie algebras in every dimension at least ten that are not degenerations of any other single Lie algebra, nilpotent or not. These are not rigid in $N_n$.

To our knowledge the general case of Theorem~\ref{main} is new. Some older works that may contain related statements were not available to us, and we know them only through reviews and other papers: G\'omez, Goze and Khakimdjanov \cite{GGK} and Goze and Khakimdjanov \cite{GK1}, both on filiform laws, the book \cite{GK2}, the paper \cite{GA} on dimensions seven and eight, and \cite{Ca2}.

\subsection{Why this is not a finite check}
The theorem is a statement about infinitely many dimensions. In each dimension $n\ge7$ there are infinitely many algebras with abelian derived ideal, and they cannot be listed, since such a list would contain a classification of tuples of commuting nilpotent matrices. Nor are the components of $N_n$ known. So one needs an argument that applies to a hypothetical rigid algebra of unknown shape. We also know no single deformation that works for all of them, and for some small algebras a comparison of dimensions does not decide.

\subsection{Outline of the proof}
Suppose that $\g$ is rigid and that $K=[\g,\g]$ is abelian. Put $P=\g/K$ and $r=\dim P$. Since $K$ is abelian, $P$ acts on $K$ by commuting nilpotent operators. So the dual space $N=K^*$ is a module over a local commutative algebra $A=\CC+J$, where $J$ is generated by the operators of $P$. The algebra $\g$ consists of this module and a class in $H^2(P,K)$. Its center has dimension $z=\dim N/JN$, and its class is four if $J^3=0\ne J^2$.

\emph{Three principles.} First, in any irreducible family of nilpotent laws that contains $\g$, almost all members are isomorphic to $\g$. So invariants such as the dimension of the center cannot change near $\g$, and the dimension of the family is at most that of its part in the orbit of $\g$. This gives upper bounds for $\dim\Der\g$. Second, $\g$ is an extension of a hyperplane ideal $H$ by one derivation. Counting these extensions gives
\[ \dim\Der\g-n\le r-1+t(H), \]
where $t(H)$ is the dimension of a maximal torus of $\Aut H$ (Lemma~\ref{marked}). Third, there are many derivations of $\g$ with values in $K$, and their number is given by the first Betti number $\mu$ of the module $N$ (Lemma~\ref{insertion}). Together these statements bound $\mu$ from above, while commutative algebra bounds the Betti numbers from below. A further tool is that some maximal torus of $\Aut H$ preserves $K$ if $H$ is general (Lemma~\ref{torus}).

\emph{Steps.} Class at most three is treated in Section~\ref{sec:three}. In Section~\ref{sec:cyclic} $N$ has one-dimensional socle. Then $K$ is generated by one element under two operators, and we use a theorem of Baranovsky \cite{Ba}: the variety of pairs of commuting nilpotent matrices is irreducible. This is the only place where it is used. Section~\ref{sec:seven} treats $n=7$ and Section~\ref{sec:zone} treats $z=1$, where $N\cong A$. In Section~\ref{sec:redundant} there are more letters than generators of $J$, that is $r>\dim J/J^2$. We show that then $z=2$ and the class is four, with finitely many possible numbers. In Section~\ref{sec:minimal} $r=\dim J/J^2$. Here we show $z\le3$, then that the class is four, and again bound all numbers. For $z=2$ the multiplication $P\otimes N/JN\to JN/J^2N$ is a pencil of matrices, and we use Kronecker's normal form. Section~\ref{sec:four} excludes class four. More precise counts leave a few algebras of dimension eight to ten, for which we either show that no open orbit exists in the corresponding family, or find it and give a deformation that leaves it.

\emph{Calculations.} The bounds are proved for all values of the parameters. For large values they contradict each other by estimates given in the text. For the finitely many remaining values, and for the small algebras, we use computer calculations in exact arithmetic. Each is stated as a numbered Calculation, with what is enumerated and what comes out. The programs are listed in Section~\ref{sec:calc}.

\subsection{What remains}
If the derived ideal is not abelian, then $\g/[\g,\g]$ no longer acts on $[\g,\g]$ by commuting operators, and the description by modules is lost. Lemmas~\ref{marked}, \ref{rankone}, \ref{centerin} and \ref{torus} hold without the assumption on the derived ideal, but the lower bound for the number of derivations does not. We do not know whether $N_n$ contains an open orbit for some $n\ge7$.
\section{Conventions and general tools}\label{sec:tools}

\subsection{Conventions}
All vector spaces and algebras are finite-dimensional over $\CC$. A \emph{law} on $\CC^n$ is a Lie bracket on $\CC^n$. We often write $\g$ both for a law and for the algebra it defines. $N_n$ is the variety of nilpotent laws on $\CC^n$ with its reduced structure, and $\GL_n=\GL_n(\CC)$ acts by change of basis. The orbits are the isomorphism classes. We call $\g$ \emph{rigid} if its orbit is open in $N_n$.

We write $\g'=[\g,\g]$, $Z(\g)$ for the center, and $\gamma_1=\g$, $\gamma_{j+1}=[\g,\gamma_j]$. The class of $\g$ is the largest $c$ with $\gamma_c\neq0$. The stabilizer of $\g$ in $\GL_n$ is $\Aut\g$, of dimension $\dim\Der\g$, so the orbit has dimension $n^2-\dim\Der\g$. A subalgebra of codimension one in a nilpotent algebra is an ideal and contains $\g'$. We call it a \emph{hyperplane ideal}. The hyperplane ideals form a projective space of dimension $\dim\g/\g'-1$. A \emph{general} hyperplane ideal is one in a suitable nonempty open subset of this space. We write $\binom ab=0$ for $a<b$ and $x_+=\max(x,0)$.

\begin{lemma}\label{principle}
Let $\g$ be rigid, let $X$ be an irreducible variety and $X\to N_n$ a morphism whose image contains $\g$. Then the laws isomorphic to $\g$ form a nonempty open and dense subset of $X$. In particular every isomorphism invariant has the same value at $\g$ and at the general point of $X$.
\end{lemma}
\begin{proof}
The preimage of an open orbit is open. It is not empty.
\end{proof}

We use this in two ways. A \emph{motion} is a line, or a larger irreducible family, of nilpotent laws through $\g$ on which some number such as $\dim\gamma_j$, $\dim Z$ or $\dim\Der$, or the property that $\g'$ is abelian, changes. By the lemma a law with a motion is not rigid. A \emph{count} compares the dimension of a family $X$ with the dimension of the set of its members isomorphic to $\g$. If the second is smaller, $\g$ is not rigid. Motions may also be used in the other direction: if $\g$ is rigid and lies in an irreducible family, we may replace it by a general member of that family. If an open set of a family is cut out by equations in an affine space of dimension $a$ and has $c$ equations, then each of its components has dimension at least $a-c$ (Krull).

\subsection{Counting hyperplane ideals}

\begin{lemma}\label{cone}
Let $G$ be a linear algebraic group with Lie algebra $L\subset\gl_m$ and let $t$ be the dimension of its maximal tori. The nilpotent elements of $L$ form an irreducible variety of dimension $\dim L-t$.
\end{lemma}
\begin{proof}
We may take $G$ connected. Let $B$ be a Borel subgroup with unipotent radical $B_u$. A nilpotent element exponentiates to a unipotent one-parameter group, which lies in a conjugate of $B$ and hence of $B_u$. So the nilpotent elements are the image of $G\times^B\operatorname{Lie}B_u$, which is irreducible of dimension $\dim G-t$. Conversely, the map taking an element of $L$ to its characteristic polynomial has image of dimension at most $t$, because semisimple parts are conjugate into one torus. The nilpotent elements are a fiber of it, so their dimension is at least $\dim L-t$.
\end{proof}

\begin{lemma}[compare {\cite[Prop.~2.22]{Ca1}}]\label{marked}
Let $\g$ be rigid of dimension $n$ and let $H$ be a hyperplane ideal. Let $t(H)$ be the dimension of a maximal torus of $\Aut H$ and $f(H)$ the dimension of the set of hyperplane ideals of $\g$ isomorphic to $H$. Then
\begin{equation}\label{eq:marked}
 \dim\Der\g-n=f(H)+t(H)\le\dim\g/\g'-1+t(H).
\end{equation}
\end{lemma}
\begin{proof}
Consider the pairs $(\nu,L)$ with $\nu\in N_n$ and $L$ a hyperplane ideal of $\nu$ isomorphic to $H$. Choose $L$ ($n-1$ parameters), its law ($(n-1)^2-\dim\Der H$ parameters), and for a fixed vector $x\notin L$ the derivation $\ad x|_L$. It must be nilpotent. Conversely each nilpotent derivation gives a nilpotent law, since it acts nilpotently on the lower central quotients of $L$, where the inner derivations of $L$ vanish. By Lemma~\ref{cone} the pairs form an irreducible variety of dimension
\[ (n-1)+(n-1)^2-\dim\Der H+\dim\Der H-t(H)=n^2-n-t(H). \]
The pairs with $\nu\cong\g$ are a nonempty open subset, of dimension $n^2-\dim\Der\g+f(H)$. The equality follows, and $f(H)\le\dim\g/\g'-1$ is clear.
\end{proof}

A torus of $\Aut H$ acts on $H/H'$ with finite kernel, because $H$ is generated by lifts of weight vectors. So $t(H)\le\dim H/H'$.

\subsection{Two consequences for centers}

\begin{lemma}\label{rankone}
Let $\g$ be rigid of dimension $n\ge5$. Then $\rk\ad v\ge2$ for every $v\notin\g'$. Hence $Z(\g)\subset\g'$, and $Z(H)\subset\g'$ for every hyperplane ideal $H$.
\end{lemma}
\begin{proof}
Write $K=\g'$. Suppose $v\notin K$ and $\rk\ad v\le1$. If $v$ is not central, $\ker\ad v$ is a hyperplane ideal; if it is central, take any hyperplane ideal containing $v$. In both cases we have a hyperplane ideal $H$ with $v\in Z(H)$. Let $x\notin H$, $D=\ad x|_H$, $V=H/H'$, let $\bar D$ be induced by $D$ on $V$, and $U\subset V$ the image of $Z(H)$. Then $\bar DU\subset U$, and $U\not\subset\bar DV$ because $K/H'=\bar DV$. Choose $u\in U\setminus\bar DV$ with a lift $\tilde u\in Z(H)$, and put $S=\ang{u,\bar Du,\bar D^2u,\dots}\subset U$.

Suppose first that $S\ne V$. This holds if $H$ is not abelian, since $H=Z(H)+H'$ would give $H'=[H',H']=0$. A vector outside $\bar DV$ generates $V$ if $\bar D$ has one Jordan block, so $\bar D$ has at least two blocks. As $\ker\bar D\cap S$ is a line, there are $w\in\ker\bar D\setminus S$ and $\psi\in V^*$ with $\psi|_S=0$, $\psi(w)=1$. The maps $D_s=D+s\,\psi(\cdot)\tilde u$ are derivations of $H$, as the added map kills $H'$ and has central values. They are nilpotent: on $V$ they agree with $\bar D$ on $S$ and on $V/S$. So we get a line of nilpotent laws. Let $\tilde w$ be a lift of $w$. Then $[x,\tilde w]\in H'$ is a sum $\sum[a_i,b_i]$ with $a_i,b_i\in H$. So $\omega=x\wedge\tilde w-\sum a_i\wedge b_i$ lies in the kernel of the bracket $\Lambda^2\g\to\g$. The derivative of the line takes the value $\tilde u\notin K$ on $\omega$. But a tangent vector $E\cdot[\,,]$ to the orbit maps $\omega$ to $-[E\omega]\in K$. So the line leaves the orbit.

If $S=V$ then $H$ is abelian and $\bar D=D$ has one block. So $\g$ has a basis with $[e_1,e_j]=e_{j+1}$ for $2\le j<n$ and no other products. Add $[e_2,e_3]=s\,e_n$. The Jacobi identity holds because a product of two basis vectors equals $e_2$ never and $e_3$ only for $[e_1,e_2]$. The laws are nilpotent. A tangent vector to the orbit takes the pair $e_2,e_3$ with zero product to $\ang{e_3,e_4}$, which does not contain $e_n$ as $n\ge5$.

The last statements follow since $v\in Z(\g)$ has $\rk\ad v=0$, and $v\in Z(H)$ has $\rk\ad v\le1$.
\end{proof}

\begin{lemma}\label{centerin}
Let $\g$ be rigid of dimension $n\ge5$. Then $Z(\g)\subset H'$ for every hyperplane ideal $H$.
\end{lemma}
\begin{proof}
By Lemma~\ref{rankone}, $Z(\g)\subset Z(H)\subset\g'$. As $\dim\g'\le n-2$, $H$ is not abelian and $A=Z(H)\cap H'$ is not zero. Let $D=\ad x|_H$ with $x\notin H$. It preserves $Z(H)$ and $A$, and $Z(\g)=\ker D|_{Z(H)}$. Suppose $Z(\g)\not\subset H'$. Then $Z(H)/A\ne0$. Choose $v_1,\dots,v_k\in Z(H)$ inducing a basis of $Z(H)/A$ in which $D$ is strictly triangular, mapping each $v_i$ to later ones. They are independent modulo $H'$. Let $D'$ agree with $D$ on a complement of $\ang{v_1,\dots,v_k}$ containing $H'$ and set
\[ D'v_1=v_2,\ \dots,\ D'v_{k-1}=v_k,\ D'v_k=a,\qquad a\in A\setminus DA. \]
Then $D'-D$ kills $H'$ and has values in $Z(H)$, so it is a derivation. All maps $D+s(D'-D)$ are nilpotent, since they act on $A$ and on $H/Z(H)$ as $D$ and on $Z(H)/A$ strictly triangularly. They define a line of nilpotent laws. At $s=1$ no element outside $H$ is central, because $D'\ne0$ on $Z(H)$ and $\ad H$ vanishes there. The center is then $\ker D'|_{Z(H)}=\ker D|_A=Z(\g)\cap A$, which is smaller than $Z(\g)$. So the dimension of the center drops at $s=1$, and hence for general $s$. This is a motion.
\end{proof}

\subsection{A torus that preserves the derived ideal}

\begin{lemma}\label{torus}
Let $\g$ be nilpotent and let $H$ be a hyperplane ideal for which $\dim\Der H$ is minimal among the hyperplane ideals of $\g$. Then some maximal torus of $\Aut H$ preserves $K=\g'$.
\end{lemma}
The condition on $H$ holds for a general hyperplane ideal.
\begin{proof}
Let $x\notin H$, $D=\ad x|_H$, $V=H/H'$. Choose a Borel subgroup $B$ of $(\Aut H)^\circ$ whose Lie algebra contains $D$, and a maximal torus $T$ of $B$. As $D$ is nilpotent it lies in the Lie algebra of the unipotent radical of $B$. This is $T$-stable and consists of nilpotent maps. Write $D=\sum D_i$ with weight components $D_i$ of distinct weights $\alpha_i$. So every $D_i$ is a nilpotent derivation. We write $D_0$ for the component of weight zero, if there is one. Let $d,d_i$ be the maps induced on $V$. We show
\begin{equation}\label{eq:sumd}
 dV=\sum_i d_iV .
\end{equation}
Then $K$, the preimage of $dV$ in $H$, is $T$-stable. Let $\psi\in V^*$ with $\psi d=0$. We have to show $\psi d_i=0$ for all $i$.

\emph{Invariance.} For $s\in\CC$ the space $\{h+s\psi(h)x: h\in H\}$ contains $\g'=H'+DH$, so it is a hyperplane ideal. Carried back to $H$ by the projection along $x$, its law is $[h,h']+s(\psi\wedge D)(h,h')$, where $(\psi\wedge D)(h,h')=\psi(h)Dh'-\psi(h')Dh$. By minimality the dimension of the derivation algebra is constant for small $s$. So each derivation $F$ of $H$ extends to an analytic family $F_s$ of derivations of these laws. The derivative at $s=0$ of the derivation equation says that $F$ maps $\psi\wedge D$ to a coboundary of $H$ with values in $H$. In particular the class of $\psi\wedge D$ in $H^2(H,H)$ is $T$-invariant, and each component of $\psi\wedge D$ of nonzero weight $\sigma$ is a coboundary. This component is $\sum_i\rho_i\wedge D_i$, where $\rho_i=\psi_{\alpha_i-\sigma}$ and $\psi_\tau$ denotes the restriction of $\psi$ to the weight space $V_\tau$, extended by zero to the other weight spaces. So there is a linear map $P\colon H\to H$ with
\begin{equation}\label{eq:P}
 P[y,y']-[Py,y']-[y,Py']=\sum_i\bigl(\rho_i(y)D_iy'-\rho_i(y')D_iy\bigr).
\end{equation}

\emph{A graded identity.} Let $C^1=H$, $C^{a+1}=[H,C^a]$ and $G=\bigoplus_{a\ge1}C^a/C^{a+1}$, so $G_1=V$. By induction on $a\ge2$, \eqref{eq:P} gives $PC^a\subset C^{a-1}$, because $\rho_i$ vanishes on $H'$ and derivations preserve each $C^a$. So $P$ induces a map $P_-$ of degree $-1$ on $G$, with $P_-=0$ on $V$. For $y\in V$ let $N_y=\ad_Gy$. Take \eqref{eq:P} for a lift of $y$ and an element of $C^a$, modulo $C^{a+1}$. The term $[Py,y']$ vanishes there and we obtain
\begin{equation}\label{eq:PN}
 [P_-,N_y]=\sum_i\rho_i(y)\gr D_i+C_y,\qquad C_y=-\sum_i d_iy\otimes\rho_i\ \text{on }V,\quad C_y=0\text{ on }G_{\ge2}.
\end{equation}
Suppose $\rho_i(y)=0$ for all $i$. Since $C_yN_y=0$, we get $[P_-,N_y^j]=N_y^{j-1}C_y$ for $j\ge1$. Applied to $v\in V\cap\ker N_y^j$ this gives $C_yv\in\ker N_y^{j-1}$. So
\begin{equation}\label{eq:filt}
 C_y\ \text{maps}\ V\cap\ker N_y^j\ \text{into}\ V\cap\ker N_y^{j-1}\quad\text{for all }j\ge1 .
\end{equation}
This filtration of $V$ depends on $y$ only. Hence every product of operators $C_y$ belonging to various $\sigma$, for one fixed $y$ killed by all rows involved, is nilpotent.

\emph{Inputs of nonzero weight.} Let $\lambda\ne0$ and use $\sigma=-\lambda$, so $\rho_i=\psi_{\lambda+\alpha_i}$. For $y\in V_\lambda$ only $\rho_0$ can be nonzero at $y$, and \eqref{eq:PN} reads $[P_-,N_y]=\psi(y)B+C_y$ with $B=\gr D_0$. Put $w_i=d_iy\in V_{\lambda+\alpha_i}$. As the $\alpha_i$ are distinct, $C_yw_i=-\psi(w_i)w_i$.

If $\psi(y)=0$, then \eqref{eq:filt} shows $\psi(w_i)=0$ for all $i$. In particular $\psi d_0$ vanishes on $V_\lambda\cap\ker\psi$, so $\psi d_0=c\psi$ on $V_\lambda$. As $d_0$ is nilpotent, $\psi d_0=0$ on $V_\lambda$.

Suppose $\psi(y)=1$ and $c=\psi(w)\ne0$ for $w=w_i$. Choose a basis $e_0=y,e_1,\dots,e_m$ of $V_\lambda$ with $\psi(e_j)=0$ for $j>0$ such that $d_0$ maps each $e_j$ into the span of later basis vectors. This is possible since $\psi d_0=0$ on $V_\lambda$. For basis vectors $x_1,\dots,x_q$ put $T(x_1,\dots,x_q)=N_{x_1}\cdots N_{x_q}w$. Take the largest $q$ for which some value is not zero, and then the largest index sum $b$ of a tuple of this length with nonzero value. Let $U\ne0$ be the span of the values with length $q$ and index sum $b$. For such a tuple set $x_{q+1}=e_0$. Since products of length $q+1$ kill $w$ and $P_-w=0$, we have $[P_-,N_{x_1}\cdots N_{x_{q+1}}]w=0$. Expand this. Among the operators $C_{x_j}$ only the last one contributes, and $C_{e_0}w=-cw$. An operator $B$ occurs once for each $j$ with $x_j=e_0$. Move it to the left by $N_{x}B=BN_x-N_{d_0x}$. The corrections have length $q$ and index sum larger than $b$, so they vanish. Hence
\[ c\,T(x_1,\dots,x_q)=B\sum_{j:\,x_j=e_0}T(x_1,\dots,\widehat{x_j},\dots,x_{q+1}), \]
where all terms on the right belong to $U$. So $U\subset BU$, which contradicts the nilpotence of $B$. We have shown that $\psi d_i=0$ on $V_\lambda$ for all $i$ and all $\lambda\neq0$.

\emph{Inputs of weight zero.} Let $y\in V_0$ with $\psi(y)=0$ and suppose $\psi(d_iy)\ne0$ for some $i$. Since $\psi dy=0$ there is $j\ne i$ with $\psi(d_jy)\ne0$. Use $\sigma=\pm(\alpha_i-\alpha_j)$. All rows vanish at $y$. The two operators $C_y$ map $d_jy$ to $-\psi(d_jy)d_iy$ and $d_iy$ to $-\psi(d_iy)d_jy$, respectively. Their product has a nonzero eigenvalue, against \eqref{eq:filt}. So $\psi d_i$ vanishes on $V_0\cap\ker\psi$, and as before $\psi d_0=0$ on $V_0$. Now $\psi_0$ kills every $d_iV$: an output of weight zero comes from an input of weight $-\alpha_i$, which is covered by the first case if $\alpha_i\ne0$ and was just treated if $\alpha_i=0$. So $\psi-\psi_0$ also kills $dV$, and it vanishes on $V_0$. What we have shown, applied to $\psi-\psi_0$, gives $(\psi-\psi_0)d_i=0$ on $V_0$. Hence $\psi d_i=0$ on $V_0$.
\end{proof}

\subsection{Gradings of a hyperplane ideal}

\begin{proposition}\label{grading}
Let $\g$ be rigid, $H$ a hyperplane ideal with $\dim\Der H$ minimal, $x\notin H$ and $D=\ad x|_H$. Let $H=\bigoplus_{i\ge0}H_i$ be a grading of the Lie algebra $H$ with $H\ne H_0$, and suppose that the homogeneous components $D_j$ of $D$ vanish for $j<0$.
\begin{enumerate}
\item[(i)] Every Lie law $\nu=\nu_0+\sum_{k>0}\nu_k$ on the space $H$, where $\nu_0$ is the law of $H$ and $\nu_k$ raises the degree by $k$, equals $u\cdot\nu_0$ for some $u=1+(\text{terms of positive degree})$. If $\nu_a$ is the first nonzero term among the $\nu_k$, it is the coboundary of a linear map $H\to H$ of degree $a$.
\item[(ii)] $\dim H_0\le1$.
\item[(iii)] If $H_0=\CC e$ and $B=H_{>0}$, then every derivation of $B$ of degree $j>0$ is $\ad b$ with $b\in B_j$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Let $X$ be the affine variety of all such laws. They are nilpotent, since $\ad_\nu(h)$ preserves the filtration by degree and induces $\ad_{\nu_0}(h_0)$ on the graded space. The map $D_0$ is a nilpotent derivation. Let $U$ be the group of maps $1+(\text{positive degree})$ and $W=\exp(\CC D_0)U$. Then $W$ is unipotent and acts on $X$, and $W\nu_0=U\nu_0$. The group $\CC^*$ acts by the grading. It acts on $X$, normalizes $W$, and $s\cdot\nu\to\nu_0$ for $s\to0$. Suppose $X\ne U\nu_0$ and put $p=\dim W\nu_0$.

\emph{There is $\nu\in X\setminus U\nu_0$ with $\dim W\nu=p$.} Choose $\nu\in X\setminus U\nu_0$ whose orbit $O=W\nu$ has the least dimension $q$. As $\nu_0$ is a limit of the $s\cdot\nu$, $p\le q$. Suppose $p<q$. Let $\Gamma$ be the closure in $\mathbb A^1\times X$ of $\{(s,y):s\ne0,\ y\in s\cdot O\}$. It is irreducible of dimension $q+1$, and its fiber $F$ over $0$ contains $\nu_0$, so $F$ has pure dimension $q$. It is stable under $W$ and $\CC^*$, and it is not contained in $U\nu_0$. By the choice of $q$ all $W$-orbits in $F\setminus U\nu_0$ have dimension $q$, so there are finitely many, and the connected group $\CC^*$ preserves each of them. Orbits of a unipotent group on an affine variety are closed \cite[Prop.~4.10]{Bo}. So such an orbit contains $\lim_{s\to0}s\cdot y=\nu_0$, a contradiction.

\emph{Derivations lift.} For $\nu$ as just found, the stabilizers of $\nu$ and $\nu_0$ in $\operatorname{Lie}W=\CC D_0\oplus\operatorname{Lie}U$ have the same dimension. The term of lowest degree of an element killing $\nu$ kills $\nu_0$. So every homogeneous element of $\operatorname{Lie}W$ killing $\nu_0$ is the lowest term of an element killing $\nu$. Apply this to each $D_j$ and rescale by $s$. We obtain derivations $D^{(s)}\in\operatorname{Lie}W$ of $s\cdot\nu$ with $D^{(s)}\to D$ for $s\to0$. They are nilpotent, so the extensions of $s\cdot\nu$ by $D^{(s)}$ are nilpotent laws tending to $\g$. For small $s$ they are isomorphic to $\g$. Hence $\nu\cong s\cdot\nu$ is isomorphic to a hyperplane ideal of $\g$.

\emph{End of the proof of (i).} So $\dim\Der\nu\ge\dim\Der H$, and equality holds by semicontinuity. Filter $\gl(H)$ by degree. Lowest terms of elements of $\Der\nu$ lie in $\Der\nu_0$. The dimensions agree, so the derivation $E$ of $\nu_0$ that multiplies $H_i$ by $i$ lifts to $E+(\text{positive degree})\in\Der\nu$. As $\ad E$ is invertible on maps of positive degree, this lift is conjugate to $E$ under $U$. So $E$ is a derivation of $u\cdot\nu$ for some $u\in U$, which means $u\cdot\nu=\nu_0$, a contradiction. For the last claim write $\nu=u\cdot\nu_0$ with $u=\exp(E_1+E_2+\cdots)$, $E_i$ of degree $i$. Comparing degrees $1,\dots,a-1$ shows one after the other that $E_i$ is a derivation for $i<a$, and degree $a$ shows that $\nu_a$ is the coboundary of $E_a$ up to sign.

(ii) Let $c>0$ be the top degree and $M=H_c$, a module of the subalgebra $H_0$. Let $w$ be a two-cocycle of $H_0$ with values in $M$, extended by zero. Then $\nu_0+w$ is a Lie law, since new terms of the Jacobi identity occur only for three inputs in $H_0$. By (i), $w$ is the coboundary of a map of degree $c$, which can only be a map $H_0\to M$. So $H^2(H_0,M)=0$. But if a nilpotent Lie algebra $L$ acts nilpotently on $M\ne0$, then $H^i(L,M)\ne0$ for $0\le i\le\dim L$. To see this let $L_1$ be an ideal of codimension one and $y\in L\setminus L_1$. Then $H^i(L,M)$ contains $H^{i-1}(L_1,M)/yH^{i-1}(L_1,M)$, and $y$ acts nilpotently. So induction applies, starting from $H^0(L,M)\neq0$. Hence $\dim H_0<2$.

(iii) Let $\delta$ be such a derivation. Adding the product $(e,b)\mapsto\delta(b)$ to $\nu_0$ gives a Lie law with one new term, of degree $j$. By (i) there is $E$ of degree $j$ with $[Ea,b]+[a,Eb]-E[a,b]$ equal to $0$ for $a,b\in B$ and to $\delta(b)$ for $a=e$. So $E|_B$ is a derivation of $B$ and $\delta=[\ad e,E|_B]+\ad(Ee)$ with $Ee\in B_j$. So $\ad e$ maps the space of derivations of $B$ of degree $j$ modulo $\ad B_j$ onto itself. It acts nilpotently, so this space is zero.
\end{proof}

\begin{corollary}\label{strict}
Let $\g$ be rigid with $K=\g'$ abelian, and $H$ a hyperplane ideal with $\dim\Der H$ minimal. Suppose $\dim(Z(\g)\cap K)\ge2$ and $\dim H/C_H(K)\ge2$. Then
\[ t(H)\le\dim H/H'-1. \]
\end{corollary}
\begin{proof}
By Lemma~\ref{torus} there is a maximal torus $T$ of $\Aut H$ preserving $K$. Suppose $t(H)\ge\dim H/H'$. Then the weights of $T$ on $H/H'$ are linearly independent. The ideal $C_H(K)$ contains $K\supset H'$ and is $T$-stable. So there are weight vectors $e,e'$ in $H$, part of a system of generators of $H$ by weight vectors, that are independent modulo $C_H(K)$. By independence there is a grading of $H$, given by a one-parameter subgroup of $T$, in which $e$ has degree $0$ and all other generators have degree $1$. Then $H_0=\CC e$ and $K\cap H_0=0$. Since $D=\ad x|_H$ maps $H$ into the $T$-stable space $K$, so do all its homogeneous components $D_j$. For $j<0$, $D_j$ kills $e$ and maps the other generators into $K\cap H_0=0$. So Proposition~\ref{grading} applies. Let $B=H_{>0}$, which is generated by $B_1$, and let $c$ be its top degree. We have $[B,B]=B_{\ge2}\subset K\subset B$.

If $c=1$, then $B$ is abelian and $e'\in B$ centralizes $K$, a contradiction. Let $c\ge2$. Every linear map $B_1\to B_c$, extended by zero, is a derivation of $B$ of degree $c-1$, so it is $\ad b$ with $b\in B_{c-1}$. If $c\ge3$ then $b\in K$ kills $K\cap B_1$. So $K\cap B_1=0$, hence $[e,B_1]=0$. Then $e$ centralizes $B\supset K$, a contradiction. If $c=2$, comparing dimensions gives $\dim B_2=1$, and the map $B_1\to\Hom(B_1,B_2)$ is bijective. An element of $Z(\g)\cap K$ lies in $B$ and commutes with $B_1$, so it lies in $B_2$. This contradicts $\dim(Z(\g)\cap K)\ge2$.
\end{proof}
\section{Algebras with abelian derived ideal}\label{sec:setup}

\subsection{The operator algebra}\label{ss:operators}
From now on $\g$ is a nilpotent Lie algebra of dimension $n$ whose derived ideal $K=\g'$ is abelian. Put
\[ P=\g/K,\quad r=\dim P,\quad z=\dim Z(\g),\quad N=K^* . \]
We call elements of $P$ and their lifts to $\g$ \emph{letters}. Since $K$ is abelian, $P$ acts on $K$, and by the Jacobi identity the actions of two letters commute. The actions are nilpotent. We write $pk=[\tilde p,k]$ for $p\in P$, $k\in K$ with a lift $\tilde p$. On $N$ we use the transposed operators. Since they commute, $N$ is a module over the polynomial ring $\Sym P$. Let
\[ A=\CC+J\subset\End K \]
be the algebra with unit generated by $P$, and $J$ its radical, which is the ideal generated by the image of $P$. Put
\[ h=\dim J/J^2,\qquad l=\dim J^2,\qquad R=r-h,\qquad d=\dim C_\g(K)/K . \]
So $\dim J=h+l$. The image of $P$ in $J$ spans $J/J^2$. If $d=0$ then $P\to J$ is injective. We put
\[ u=\dim JN/J^2N,\qquad v=\dim J^2N,\qquad b=\dim K/[\g,K]=\dim\soc N . \]
By duality $\dim N/JN$ is the dimension of the common kernel of $P$ on $K$. This is $Z(\g)\cap K$. When $\g$ is rigid, it equals $Z(\g)$ by Lemma~\ref{rankone}, so
\[ \dim K=z+u+v . \]
Here $\soc N$ is the space of elements killed by $J$. For $j\ge2$ we have $\gamma_j=J^{j-2}K$. So the class is at least four if and only if $l\ge1$, and it is four if and only if $l\ge1$ and $J^3=0$.

\subsection{Koszul homology}
For commuting operators $x_1,\dots,x_m$ on a space $N$ we denote the homology of the Koszul complex $\Lambda^\bullet\CC^m\otimes N$ by $H_i(x_1,\dots,x_m;N)$. If the operators are the action of letters forming a basis of a space $E$, this is $\operatorname{Tor}_i^{\Sym E}(N,\CC)$, and its dual is the cohomology $H^i(E,N^*)$ of the abelian Lie algebra~$E$. In particular $\dim H_0$ is the minimal number of generators of $N$, and $\dim H_1$ is the minimal number of relations between them.

\begin{lemma}\label{module}
Let $m\ge1$ commuting nilpotent operators act on $N\ne0$. If $N$ has $z$ minimal generators, then $\dim H_1\ge z+m-1$.
\end{lemma}
\begin{proof}
Let $S=\CC[x_1,\dots,x_m]$ with maximal ideal $\mathfrak m$ at the origin and $0\to L\to S^z\to N\to0$ a minimal presentation, so $L\subset\mathfrak mS^z$ and $\dim H_1=\dim L/\mathfrak mL=:q$. Near the origin $L$ is generated by the columns of a $z\times q$ matrix $M$ over $S$. Since $\mathfrak m^kS^z\subset L$ for some $k$, $M$ has rank $z$ at every point near the origin except the origin, where it vanishes. So $q\ge z$. The $z\times q$ matrices of rank less than $z$ form an irreducible variety of codimension $q-z+1$. So the set of points near the origin where $\rk M<z$ has dimension at least $m-(q-z+1)$ at the origin. It is a point, hence $q\ge z+m-1$.
\end{proof}

Choose letters $x_1,\dots,x_h$ whose images form a basis of $J/J^2$. They generate $J$ as an ideal of $A$. We write
\[ \mu=\dim H_1(x_1,\dots,x_h;N),\qquad \beta=\dim H_2(x_1,\dots,x_h;N). \]
The remaining letters $y_1,\dots,y_R$ act as $\sum_ia_{ji}x_i$ with $a_{ji}\in A$. The Koszul complex of all letters is a complex of $A$-modules, and replacing $y_j$ by $y_j-\sum_ia_{ji}x_i$ is an invertible change of basis over $A$. So we may compute its homology as if the $y_j$ acted by zero, and
\begin{equation}\label{eq:extra}
 \dim H^1(P,K)=\mu+Rz,\qquad \dim H^2(P,K)=\beta+R\mu+\tbinom R2z .
\end{equation}
In particular $\mu,\beta$ do not depend on the choice of the $x_i$.

\subsection{Derivations}
\begin{lemma}\label{insertion}
\begin{enumerate}
\item[(i)] The derivations of $\g$ that kill $K$ and map $\g$ into $K$ form the space $Z^1(P,K)$, of dimension $\dim H^1(P,K)+\dim K-z$.
\item[(ii)] For every $a\in J$ there is a derivation of $\g$ that maps $\g$ into $K$ and acts on $K$ as $a$.
\item[(iii)] $\dim\Der\g\ge\mu+Rz+\dim K-z+h+l$ if $Z(\g)\subset K$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) A linear map $\varphi\colon P\to K$, extended by zero on $K$, is a derivation if and only if $p\varphi(q)=q\varphi(p)$ for all $p,q$. This is the cocycle condition. The coboundaries $p\mapsto pk$ form a space of dimension $\dim K-\dim(Z(\g)\cap K)$.

(ii) It suffices to treat $a=pF$ with $p\in P$, $F\in A$. Fix a lift of $p$ and define $\Delta(k)=pFk$ on $K$ and $\Delta(y)=F[p,y]$ for lifts $y$ of a basis of $P$. For two such lifts
\[ [\Delta y,y']+[y,\Delta y']=F\bigl(y[p,y']-y'[p,y]\bigr)=Fp[y,y']=\Delta[y,y'] \]
by the Jacobi identity. The products of $K$ with lifts are also respected, as $A$ is commutative.

(iii) The derivations in (i) kill $K$, and those in (ii) act on $K$ by all of $J$.
\end{proof}
The derivations in (ii) are called \emph{insertions}.

\subsection{Families}\label{ss:families}
Fix the action of $P$ on $K$ and lifts of $P$. Then the laws on $\g$ with $K$ an abelian ideal and the given action are described by the cocycles $w\in Z^2(P,K)$, $w(p,q)=[\tilde p,\tilde q]$, which form a linear space. All these laws are nilpotent. Changing the lifts adds coboundaries. The derived ideal of each such law is contained in $K$. So if it is isomorphic to $\g$, its derived ideal is $K$, by dimension.

\begin{lemma}\label{normalizer}
Let $\g$ be rigid, and let $\mathcal N$ be the normalizer of the linear space $J$ in $\GL(N)$.
\begin{enumerate}
\item[(i)] $r(h+l)+\beta+R\mu+\binom R2z\le\dim\mathcal N+r^2-(h+l)$.
\item[(ii)] The map $P\to J$ has maximal rank $\min(r,h+l)$.
\item[(iii)] Fix the action of $P$. Let $\mathcal S$ be the group of pairs $(k,a)\in\GL(N)\times\GL(P)$ such that $k$ transforms the action of $p$ into that of $a p$ for all $p$. Then $\mathcal S$ has an open orbit on $H^2(P,K)$, which contains the class of $\g$, and $\dim\mathcal S\ge\dim H^2(P,K)+h+l$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\rho\colon P\to J$ be the action of $\g$. Consider maps $\rho'\colon P\to J$ near $\rho$ with cocycles $w'\in Z^2(P,K)$ for $\rho'$. As $\rho(P)$ generates the ideal $J$, $\rho'=\rho(1+M)$ with a small element $M$ of $A\otimes\gl(P)$. So $1+M$ identifies the Koszul complexes of $\rho$ and $\rho'$. Hence $H^2(P,K)$ has constant dimension near $\rho$, and the pairs $(\rho',w')$ form an irreducible family. By Lemma~\ref{principle} a dense open part of it consists of laws isomorphic to $\g$. Such an isomorphism preserves $K$, and it transforms the algebra generated by $\rho'(P)$, which is $A$ near $\rho$, into $A$. So the classes of pairs $(\rho',[w'])$ near $(\rho,[w])$ lie in one orbit of $\mathcal N\times\GL(P)$. The subgroup $1+J$ of $\mathcal N$ acts trivially on $\rho'$, and on $H^2(P,K)$, since $J$ acts on it by zero. So the orbit has dimension at most $\dim\mathcal N-(h+l)+r^2$, which gives (i). It maps onto an open subset of $\Hom(P,J)$ and consists of maps of one rank. This gives (ii). For (iii) keep $\rho$ fixed.
\end{proof}
That $J$ acts by zero on $H^2(P,K)$ is the usual fact that $\Sym P$ acts on $\operatorname{Tor}(N,\CC)$ through $\CC$.
\section{Class at most three}\label{sec:three}

\begin{theorem}\label{class3}
A nilpotent Lie algebra of dimension $n\ge7$ and class at most three is not rigid.
\end{theorem}
In class at most three $[\g',\g']\subset\gamma_4=0$, so $\g'$ is abelian automatically. In this section we use the following notation. Choose complements so that
\[ \g=V\oplus W\oplus Z,\qquad \gamma_2=W\oplus Z,\quad\gamma_3=Z,\qquad \dim V=r,\ \dim W=w,\ \dim Z=z . \]
Here $Z$ and $z$ denote $\gamma_3$ and its dimension, not the center. The brackets are
\[ [a,a']=B(a,a')+Q(a,a'),\qquad [a,y]=F(a,y)\qquad(a,a'\in V,\ y\in W) \]
with a surjection $B\colon\Lambda^2V\to W$, a linear map $Q\colon\Lambda^2V\to Z$ and $F\colon V\otimes W\to Z$ surjective. The Jacobi identity is
\begin{equation}\label{eq:cyc}
 F(a,B(a',a''))+F(a',B(a'',a))+F(a'',B(a,a'))=0 .
\end{equation}
Let $C=\{y\in W:F(V,y)=0\}$, $\mathcal D=\{x\in V:F(x,W)=0\}$, and
\[ c=\dim C,\quad \delta=\dim\mathcal D,\quad s=w-c,\quad t=r-\delta,\quad T=V/\mathcal D,\quad S=W/C,\quad L=\tbinom r2 . \]

\subsection{Two motions}
\begin{lemma}\label{motions}
\begin{enumerate}
\item[(i)] Let $0\ne x\in\mathcal D$ and suppose the map $[\,\cdot\,,x]$ has rank at most two and $r\ge3$. If the class of $\g$ is two and $[V,x]\ne0$, or if the class is three and $B(V,x)\not\subset C$, then $\g$ is not rigid. The same holds if $[\,\cdot\,,x]$ has rank two with coordinate forms $\lambda,\kappa\in V^*$ and $\lambda\wedge\kappa\notin B^*W^*$.
\item[(ii)] Let $0\ne y\in C$. If $r(w-1)-\binom r3>z$, then $\g$ is not rigid. More precisely, it suffices that there is $\psi\colon V\otimes W\to\CC$ with $\psi(V,y)=0$ that satisfies the cyclic condition $\sum\psi(a,B(a',a''))=0$ and is not in the span of the coordinates of $F$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) This is the deformation of \cite[Cor.~3.2]{BT1}. Let $\lambda,\kappa\in V^*$ be independent forms that kill $x$ and whose span contains the coordinates of $[\,\cdot\,,x]$. Extend them by zero on $\gamma_2$ and add $s\,(\lambda\wedge\kappa)\,x$ to the bracket. The new terms of the Jacobi identity are $\lambda\wedge\kappa\wedge[\,\cdot\,,x]=0$ in order $s$ and zero in order $s^2$. The products with $x$ do not change. So $\gamma_2,\gamma_3,\gamma_4$ of the new law lie in $\CC x+W+Z$, $W+Z$, $Z$, and $\gamma_5=0$. In class two $[V,x]\ne0$ lies in the new $\gamma_3$. In class three the product $[a,[a',[a'',a''']]]$ gets the term $s(\lambda\wedge\kappa)(a'',a''')F(a,B(a',x))$, so the class becomes four if $B(V,x)\not\subset C$. In the last case $\dim\gamma_2$ increases by one, since $[V,W]=Z$ is unchanged and the products modulo $Z$ have $w+1$ independent coordinates $B$ and $\lambda\wedge\kappa$.

(ii) Add $s\,\psi(a,q)y$ to $[a,q]$ for $a\in V$, $q\in W$. The element $y$ stays central, and the Jacobi identity holds. For $s\neq0$ the new $\gamma_3$ is $Z+\CC y$, which is central. So $\dim\gamma_3$ increases. The forms $\psi$ with $\psi(V,y)=0$ and the cyclic condition form a space of dimension at least $r(w-1)-\binom r3$.
\end{proof}

\subsection{Class at most two}
If $\g$ is abelian, add $[e_1,e_2]=s\,e_3$. Let $\g$ have class two, so $Z=0$, $C=W\neq0$, $\mathcal D=V$.

Let $w\le3$. Then $r\ge4$. We find $x$ with $1\le\rk B(\cdot,x)\le2$, and Lemma~\ref{motions}(i) applies. This is clear for $w\le2$. For $w=3$ let $\bar V$ be the quotient of $V$ by the common radical of the three coordinate forms of $B$. The determinant of a combination of the three forms on $\bar V$ is zero or a form of positive degree in three variables. So some nonzero combination is singular on $\bar V$. Take $x$ over a nonzero vector of its radical.

Let $w\ge4$. By Lemma~\ref{motions}(ii) we may assume $w\le1+(r-1)(r-2)/6$. Then $r\ge6$ and $w\le L/2$. The surjections $B$ form a family of dimension $wL$. Isomorphic members are related by $\GL(V)\times\GL(W)$, in which the pairs $(a,a^2)$ of scalars act trivially. The family is larger than every orbit in it, since
\[ wL-(r^2+w^2-1)=w(L-w)-r^2+1\ge4(L-4)-r^2+1=r^2-2r-15>0 . \]

\subsection{Class three with \texorpdfstring{$z=1$}{z=1}}
Identify $Z=\CC$. Then $F$ is a pairing of rank $s=t\ge1$ and $S=T^*$. Equation \eqref{eq:cyc} gives $B(\mathcal D,\mathcal D)\subset C$, and for $x\in\mathcal D$ the form $S_x(a,a')=F(a,B(a',x))$ is well defined and symmetric on $T$. For fixed $F$ the $B$ with \eqref{eq:cyc} form a linear space. In it $x\mapsto S_x$ is an arbitrary linear map $\mathcal D\to\Sym^2T^*$, the $C$-component of $B$ is arbitrary, and $Q$ is free. The image of the map $B\mapsto\sum F(a,B(a',a''))$ consists of the three-forms on $V$ that vanish on $\Lambda^3\mathcal D$. So the space of $B$ has dimension $wL-\binom r3+\binom\delta3$. The group preserving $F$ on the three layers has dimension
\[ G=r^2+w^2+1-s(r+w-s), \]
because the pairings of rank $s$ form one orbit. Consider the coordinates $(B,Q|_{\mathcal D\times\mathcal D})$. Of the changes of complements, those of $V$ inside $V+W$ do not change them, and those of $W$ inside $W+Z$ change $Q|_{\mathcal D\times\mathcal D}$ by at most $c$ parameters, since $B(\mathcal D,\mathcal D)\subset C$. So $\g$ is not rigid if
\begin{equation}\label{eq:M1}
 M=wL-\tbinom r3+\tbinom\delta3+\tbinom\delta2-G-c>0 .
\end{equation}
If $c=0$ and $\delta\le1$, it suffices that $M+1>0$, since the scalars $(a,a^2,a^3)$ act trivially.

\emph{The case $c>0$.} If $s=1$, write $F=\alpha\otimes\ell$. By \eqref{eq:cyc}, $\alpha\wedge(\ell\circ B)=0$, so $\ell\circ B=\alpha\wedge\eta\ne0$. Lemma~\ref{motions}(ii) applies with $\psi=\eta\otimes\ell$. Let $s\ge2$. By Lemma~\ref{motions}(ii) we may assume $w\le1+\frac1r+\frac16(r-1)(r-2)$. As $w\ge3$ this gives $r\ge5$ and $w\le L/2$. If $c$ increases by one with $r,s$ fixed, $M$ changes by $L-2(w+1)+s>0$. For $c=1$
\[ M=-r-\tfrac16s^3+s^2\bigl(\tfrac r2-1\bigr)+s\bigl(\tfrac r2-\tfrac56\bigr)-3 . \]
This increases with $s$, by $(s+1)(r-\frac s2-2)$, and equals $2r-10$ at $s=2$. So only $(r,w,s)=(5,3,2)$ is left.

In this case $\delta=3$, $c=1$. For a general member of the family, $x\mapsto S_x$ is an isomorphism of $\mathcal D$ onto the binary quadratic forms, and the restrictions to $\mathcal D$ of the $C$-component of $B$ and of $Q$ are two independent alternating forms. With a volume form on $\mathcal D$ they are $\operatorname{vol}(p,\cdot,\cdot)$ and $\operatorname{vol}(q,\cdot,\cdot)$ with independent $p,q\in\mathcal D$, and we may assume $\det S_p\ne0$. There is $0\ne x\in\ang{p,q}$ with $\det S_x=0$. Then $S_x$ has rank one and $x\notin\CC p$. So the $C$-coordinate $\kappa$ of $[\,\cdot\,,x]$ is not zero on $\mathcal D$, and the $Z$-coordinate is proportional to it on $\mathcal D$. Replacing $x$ by $x+y$ with $y\in W$ adds an arbitrary form on $T$ to the $Z$-coordinate. So we may assume that it is proportional to $\kappa$ on $V$. Then $[\,\cdot\,,x]$ has rank two, and $B(V,x)\not\subset C$ as $S_x\ne0$. Lemma~\ref{motions}(i) applies.

\emph{The case $c=0$.} Here $w=s$, $r=s+\delta$. If $\delta>\binom s2$ then for a general member the image of $\mathcal D\to\Sym^2T^*$ contains a form of rank one, because the projective dimension of the image plus that of the Veronese variety, $s-1$, is at least $\binom{s+1}2-1$. So there is $0\neq x\in\mathcal D$ with $\rk S_x=1$. Then $[\,\cdot\,,x]$ has rank at most two and $B(V,x)\ne0$. Lemma~\ref{motions}(i) applies. If $\delta\le\binom s2$, then
\[ M=-\tfrac12\delta^2+\delta\Bigl(\tbinom s2-\tfrac12\Bigr)+\tfrac13s^3-s^2-\tfrac13s-1 . \]
The part with $\delta$ is not negative for $s\ge2$, and the rest is positive for $s\ge4$. For $s\le2$ we have $n\le6$. For $s=3$ and $\delta=1,2,3$ we get $M=0,1,1$, which suffices. There remains $r=w=s=3$. Identify $W=\Lambda^2V$ by $B$ and write $F(a,B(a',a''))=\operatorname{vol}(Ua,a',a'')$ with $U\in\gl(V)$. Equation \eqref{eq:cyc} means $\tr U=0$, and isomorphic laws have $U$ conjugate up to a scalar. The function $(\tr U^2)^3/(\det U)^2$ is not constant on invertible traceless matrices, for instance on $\operatorname{diag}(1,a,-1-a)$. So $\g$ is not rigid.

\subsection{Class three with \texorpdfstring{$z\ge2$}{z>1}: necessary conditions}\label{ss:tests}
Now $r\ge3$. Let $k$ be the dimension of the space of maps $E\colon T\to S$ with $F(a,Ea')=F(a',Ea)$ for all $a,a'\in T$. Then $k\ge(st-z\binom t2)_+$. By definition of $S$ and $T$, and since $B(\mathcal D,\mathcal D)\subset C$,
\begin{equation}\label{eq:elem}
 z\le st,\quad s\le zt,\quad t\le zs,\quad s\le L-\tbinom\delta2 .
\end{equation}
\begin{lemma}\label{tests}
Let $\g$ be rigid of class three, $z\ge2$, $n\geq 7$, and put
\[ \tau=\max\bigl(0,\ z(L-w)-rs+t+k,\ z(\tbinom\delta2-c)\bigr),\qquad
 p=\begin{cases}0&w<r-1\\ \lfloor2w/r\rfloor&w\ge r-1.\end{cases} \]
Then the following hold.
\begin{align}
&\dim\Der\g\ge r(z+c)+t+k,\label{t1}\\
&f(w)+\tau\le0,\quad f(w)=w(L-w)-r^2+z\bigl(rw-\tbinom r3-z\bigr),\label{t2}\\
&t\delta+sc+stz+wL-z\tbinom t3-\delta z\tbinom t2-s\tbinom\delta2-r^2-w^2-z^2+\tau\le0,\label{t3}\\
&\tau\le r\delta+\min(s^2,t^2)+z^2,\label{t4}\\
&r(z+c)+t+k\le3r+w+z-2+p+\lfloor z/r\rfloor,\qquad (r-2)z\le3r+2w-2,\label{t6}\\
&r(z-1)+\tbinom w2\le wL+\tbinom r3\quad\text{and, if }r=3,\quad r(z-1)+\tbinom w2\le wL.\label{t7}
\end{align}
If $k=0$, then in \eqref{t3} the term $\delta z\binom t2$ may be replaced by $\delta st$.
\end{lemma}
\begin{proof}
\emph{Changes of complements.} A map $E\colon V\to W$ and a map $H\colon W\to Z$ change $Q$ by $F(a,Ea')-F(a',Ea)-HB(a,a')$. Here only $E$ modulo $C$ matters. This linear map on $\Hom(V,S)\oplus\Hom(W,Z)$ has a kernel of dimension at least $k+t$: the symmetric maps $E$ with $H=0$, and for $x\in V$ modulo $\mathcal D$ the pairs $E(a)=B(x,a)$, $H(y)=F(x,y)$, which lie in the kernel by \eqref{eq:cyc}. On $\mathcal D\times\mathcal D$ the change is $-HB$ with values of $B$ in $C$, so it has rank at most $cz$. Since $\dim\Hom(\Lambda^2V,Z)=zL$, for fixed $B$ and $F$ at least $\tau$ parameters of $Q$ remain after changes of complements.

\eqref{t1}: Each pair $(E,H)$ in the kernel defines a derivation mapping $V$ to $W$, $W$ to $Z$ and $Z$ to $0$. Every linear map $V\to C+Z$, extended by zero, is a derivation.

\eqref{t2}: The triples $(F,B,Q)$ are $zrw+wL+zL$ parameters with $z\binom r3$ equations. Isomorphic members are related by the layer group, of dimension $r^2+w^2+z^2$, and changes of complements, which add at most $zL-\tau$. Near $\g$ the members isomorphic to $\g$ are all members.

\eqref{t3}: Do the same with the ranks $s,t$ fixed. The maps $F$ have $t\delta+sc+stz$ parameters. For given $F$ condition \eqref{eq:cyc} splits. Three inputs from a complement of $\mathcal D$ give at most $z\binom t3$ equations. For $x\in\mathcal D$ the map $B(\cdot,x)$ from $T$ to $S$ has to be symmetric in the sense of the definition of $k$, which costs at most $z\binom t2$ equations. Two inputs from $\mathcal D$ give $B(\mathcal D,\mathcal D)\subset C$, which are $s\binom\delta2$ equations. If $k=0$ these symmetric maps are zero, also near $\g$, and $st$ equations suffice for each $x$.

\eqref{t4}: Fix $B$ and $F$ and vary $Q$. The stabilizer of $(B,F)$ in the layer group must have dimension at least $\tau$. Its action on $W$ and $Z$ is determined by that on $V$, as $B$ and $F$ are onto. Over each transformation of $T$ there are at most $r\delta$ parameters on $V$. The transformation of $T$ has at most $t^2$ parameters, and it is determined by those of $S$ and $Z$.

\eqref{t6}: Let $H=E_0+W+Z$ with a general hyperplane $E_0=\ker a$ of $V$. Let $p'$ be the codimension of $B(\Lambda^2E_0)$ in $W$ and $q'$ that of $F(E_0,W)$ in $Z$. Then $\dim H'\ge w+z-p'-q'$ and Lemma~\ref{marked} gives $\dim\Der\g\le n+(r-1)+\dim H/H'\le3r+w+z-2+p'+q'$. We show $p'\le p$ and $q'\le z/r$. The number $p'$ is the dimension of $B^*W^*\cap(a\wedge V^*)$. Take a basis of $V^*$ of general covectors $a_1,\dots,a_r$, and $w$ coordinates $a_i\wedge a_j$ on which $B^*W^*$ projects isomorphically. Elements of $B^*W^*\cap(a_i\wedge V^*)$ have only coordinates involving $i$, so at least $p'$ of the chosen coordinates do. Summing over $i$ gives $rp'\le2w$. If $p'>0$, then the lines in $\PP(V^*)$ belonging to decomposable forms in $\PP(B^*W^*)$ cover a dense subset of $\PP(V^*)$, so $(w-1)+1\ge r-1$. In the same way $q'$ is the dimension of $F^*Z^*\cap(a\otimes W^*)$ and $rq'\le z$. For the second inequality use $t(H)\le n-1$ and \eqref{t1}.

\eqref{t7}: Fix $0\ne\zeta\in Z$. Add $sQ'(a,\cdot)\zeta$ to the products $V\times Z$, $sR(\cdot,\cdot)\zeta$ to $W\times W$ and $sE(\cdot,\cdot)\zeta$ to $V\times W$, where $Q'(V,\zeta)=0$. The Jacobi identity holds if
\[ Q'(a,F(a',y))-Q'(a',F(a,y))=R(B(a,a'),y),\qquad \sum_{\rm cyc}\bigl(Q'(a,Q(a',a''))+E(a,B(a',a''))\bigr)=0 . \]
Take $E=0$. If the inequality fails, there is a solution $(Q',R)\ne0$. Then $Q'\ne0$, since $B$ is onto. The new product $[V,W]$ is still $Z$, and $[V,Z]=\CC\zeta$. So the class becomes four. For $r=3$ the second condition is one equation, and it can be solved by $E$ since $B\ne0$.
\end{proof}

\subsection{Three or more outputs}
Let $\g$ be rigid of class three. Put $j=\binom r3$.

\emph{$z\ge5$, $r\ge40$.} By \eqref{t6}, $z\le r+5$ and $(r-1-\frac1r)z-3r+2\le(1+\frac2r)w$. Put $u_0=(zj+r^2+z^2)/L$. Then $u_0\le z(r-2)/3+6<rz$. We have $f(u_0)=u_0(rz-u_0)>0$ and $f(L)=L(rz-u_0)>0$, and $f$ is concave in $w$. So \eqref{t2} gives $w<u_0$. Inserting this, $z(\frac23r-1+\frac1{3r})<3r+4+\frac{12}r$, which is false.

\emph{$z=4$, $r\ge6$.} As $f(\frac43(r-3))=(17r^2-42r-288)/9>0$ and $f(L)>0$, we have $w<\frac43(r-3)$. So $\lfloor z/r\rfloor=0$ and $p'\le2$ in the proof of \eqref{t6}. In fact $p'\le1$. Suppose $p'\ge2$. For a general basis $a_1,\dots,a_r$ of $V^*$ the spaces $B^*W^*\cap(a_i\wedge V^*)$ modulo $\ang{a_1,\dots,a_{i-1}}\wedge V^*$ have dimension at least $\min(2,r-i)$. So $w\ge\sum_i\min(2,r-i)=2r-3$, a contradiction. Now $w=s+c\le4t+c\le4(rc+t)$, and \eqref{t6} with $p'\le1$ gives $4r+\frac w4\le3r+w+3$, so $w\ge\frac43(r-3)$, a contradiction.

\emph{$z=3$, $r\ge6$.} As $f(r-2)=r^2-2r-13>0$ and $f(L)>0$, $w\le r-3$. Then \eqref{t6} reads $rc+t+k\le w+1$, so $c=0$ and $s=w$. We improve it. For a general $H=E_0+W+Z$ we have $H'=W+Z$ and $\gamma_3(H)=Z$. Let $a_1,\dots,a_{r-1}$ be weight vectors in $H/H'$ for a maximal torus of $\Aut H$, with weights $\lambda_i$. At least $t-1$ of them act nontrivially on $W=B(\Lambda^2E_0)$. For each of these there is a nonzero product $[a_i,[a_j,a_k]]$, so $\lambda_i+\lambda_j+\lambda_k$ is one of the three weights on $Z$. These equations have rank at least $\lceil(t-1)/3\rceil$ in the $\lambda_i$, since a maximal independent set of them involves all indices that occur. So $t(H)\le r-1+3-\lceil(t-1)/3\rceil$, and with \eqref{t1}
\begin{equation}\label{t6b}
 t+k\le s+4-\lceil(t-1)/3\rceil .
\end{equation}
Put $a=s-t$ and $e=r-s\ge3$. Then $t\le3a+13$ by \eqref{t6b}. With $t\le3s$ and $s\ge1$ this gives $-2\le a\le2t$. Twice \eqref{t3} and twice \eqref{t4}, with $\tau\ge3(L-s)-rs+t$, give
\begin{align}
&2a^2t-3a^2+4at-9a+e^2+e(2at-t^2+5t-3)+5t^2-9t-18\le0,\label{t8a}\\
&-a^2-9a+e^2+e(2t-3)-t^2-7t-18\le0.\label{t8b}
\end{align}
Let $t\ge62$. By \eqref{t8a}, $a<t/2$. Then \eqref{t8b} gives $e<t/2+5$, since at $a=t/2$, $e=t/2+5$ its left side is $2t-8$. In \eqref{t8a} drop $e^2$ and replace $a$ by $(t-13)/3$, which does not increase the left side. The result is linear in $e$. It is positive at $e=0$, and at $e=t/2+5$ it is $(t^3-59t^2-53t-906)/18>0$. This is a contradiction. If $t<62$, then \eqref{t8b} gives $e<4t+20$. So finitely many cases are left.

\begin{calculation}\label{calc:three}
(a) For $z=3$, $c=0$, $1\le t\le61$, $-2\le a\le2t$, $3\le e\le4t+19$, $r=s+e\ge6$, and all $k$ allowed by $k\ge(st-3\binom t2)_+$ and \eqref{t6b}, no case satisfies \eqref{eq:elem}, \eqref{t2}, \eqref{t3} (with the sharper form for $k=0$) and \eqref{t4}.
(b) For $z\ge5$ and $3\le r<40$ there are $140102$ triples $(r,w,z)$ with $w\le L$ and $z\le\min(rw,(3r+2w-2)/(r-2))$. For none of them is there a pair $(t,s)$ with \eqref{eq:elem}, \eqref{t2}, \eqref{t3}, \eqref{t6}, \eqref{t7}, where $k=(st-z\binom t2)_+$.
(c) For $z=3,4$ and $3\le r\le5$, $n\geq7$, the same conditions leave only $(r,w,z)=(5,2,3)$, $(t,s)=(3,2)$.
\end{calculation}
In (c) we have $c=0$, $\delta=2$. If $k=0$, the sharper form of \eqref{t3} fails, and for $k\ge1$ \eqref{t3} fails. So $z\le2$.

\subsection{Two outputs}
Let $z=2$. The two coordinates of $F$ define a pair of maps $F_1,F_2\colon S\to T^*$ without common kernel whose images span $T^*$.

\begin{lemma}\label{pencil3}
Let $m=t-s\ge0$ and let $\varepsilon$ be the dimension of the algebra of endomorphisms of the pair, that is of pairs $(X,Y)\in\End S\times\End T^*$ with $YF_i=F_iX$ for $i=1,2$. Then
\[ \varepsilon-k\le ms+\max\bigl\{\tfrac13s(s-m),\tfrac12(s-m)^2\bigr\} . \]
Moreover $k\le2s-t$ for $(s,t)=(2,3),(2,4),(3,5),(3,6)$, and $k\leq 2$ for $(s,t)=(2,1),(2,2)$ provided $F_1,F_2$ are linearly independent.
\end{lemma}
\begin{proof}
By Kronecker's theorem \cite[Ch.~XII]{Ga} the pair is, after an invertible recombination of $F_1,F_2$, a direct sum of blocks $P_a$ of size $\dim S\times\dim T^*=a\times(a+1)$, $I_a$ of size $(a+1)\times a$, where $a\ge1$ by our hypothesis, and regular blocks $R_a(\lambda)$ of size $a\times a$ with maps $1$ and a Jordan block. In $P_a$ the two maps send the $i$-th basis vector to the $i$-th and the $(i+1)$-st one, and $I_a$ is the transpose. The dimensions of the spaces of homomorphisms between blocks are as follows.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule from $\backslash$ to & $P_{a'}$ & $I_{a'}$ & $R_{a'}(\lambda')$\\ \midrule
$P_a$ & $(a'-a+1)_+$ & $a+a'$ & $a'$\\
$I_a$ & $0$ & $(a-a'+1)_+$ & $0$\\
$R_a(\lambda)$ & $0$ & $a$ & $\min(a,a')$ if $\lambda=\lambda'$, else $0$\\
\bottomrule
\end{tabular}
\end{center}
Indeed, a homomorphism from $P_a$ is given by images $v_1,\dots,v_a$ with $F_2v_i=F_1v_{i+1}$, a homomorphism from $I_a$ by images with $F_1v_{a+1}=F_2v_1=0$ and $F_1v_i=F_2v_{i+1}$. The entries follow by solving these recursions, by duality, and for regular blocks from the theory of Jordan blocks.

Let there be $p$ blocks $P$ with index sum $A_0$, $i$ blocks $I$ with index sum $B_0$, and let $q$ be the total regular size. Then $p-i=m$, $A_0+B_0+i+q=s$, and $B_0\ge i$, $A_0\geq p$, so $0\le 3i\le s-m$. Let $h_R\le q^2$ be the sum of the entries between regular blocks. Adding the table gives $\varepsilon\le pA_0+iB_0+p B_0+iA_0+pq+iq+h_R=(p+i)(s-i)+h_R$. Here two blocks $P_a,P_{a'}$ contribute $(a'-a+1)_+\leq a'$, and similarly for $I$.

A symmetric map $E$ has components $E_{\alpha\beta}$ from the dual of the $T^*$-part of block $\beta$ to the $S$-part of block $\alpha$. For $\alpha\ne\beta$ the condition couples $E_{\alpha\beta}$ and $E_{\beta\alpha}$, and the solutions for the unordered pair are the homomorphisms from the dual of block $\beta$ to block $\alpha$. Duality exchanges $P$ and $I$. So two blocks $I_a,I_{a'}$ contribute $a+a'$, a block $I$ and a regular block of size $a$ contribute $a$, two regular blocks their table entry, a pair containing a block $P$ and a block $P$ or $R$ nothing. On the diagonal, $I_a$ has the $2a$-dimensional space of matrices constant along antidiagonals, a regular block of size $a$ contributes $a$, and $P_a$ nothing. Hence
\[ k\ge(i+1)B_0+iq+\tfrac12(h_R+q)\ge iB_0+iq+\tfrac12h_R, \]
and $k=\frac12(h_R+q)$ if $i=0$.
We get, using $B_0\ge i$,
\[ \varepsilon-k\le(p+i)(s-i)-i^2-iq+\tfrac12q^2=ms+i(2s-m-3i)+\tfrac12q^2-iq,\qquad 0\le q\le s-m-3i . \]
The right side is convex in $q$. At $q=0$ it increases in $i$ up to $i=(s-m)/3$, where it is $ms+\frac13s(s-m)$. At $q=s-m-3i$ it is convex in $i$, and its values at $i=0$ and $i=(s-m)/3$ are the two numbers of the lemma.

In the four cases with $s<t$ and $s\ge2$ we have $3i\le s-m=2s-t\le1$, so $i=0$ and $q\le2s-t\le1$. Then $k=q$. For $(2,1)$, $k\le st=2$. For $(2,2)$ we have $i=0$, $p=0$ and there are only regular blocks. Since $F_1,F_2$ are independent, the regular part is one Jordan block or has two eigenvalues, and $k=2$.
\end{proof}

\begin{lemma}\label{radical}
Let $\g$ be rigid of class three with $z=2$ and $w<\binom{r-1}2$. Then there is no $0\ne x\in V$ with $B(x,V)=0$. If moreover $c=0$, then $\delta\le k$.
\end{lemma}
\begin{proof}
If $B(x,V)=0$, then $x\in\mathcal D$ by \eqref{eq:cyc}. As $Q$ is free, we may assume that the two coordinate forms of $Q(\cdot,x)$ are independent and that their wedge is not in $B^*W^*$, since decomposable forms span $\Lambda^2(V/x)^*$, which has dimension $\binom{r-1}2>w$. This contradicts Lemma~\ref{motions}(i). If $c=0$ then $B(\mathcal D,\mathcal D)=0$, and $x\mapsto B(\cdot,x)$ is an injective map of $\mathcal D$ into the space of symmetric maps $T\to S$.
\end{proof}

\emph{The case $r\ge8$.} As $f(\frac23(r-1))=(2r^2-7r-40)/9>0$ and $f(L)>0$, $w<\frac23(r-1)$. So \eqref{t6} reads $rc+t+k\le r+w$, hence $c\le1$.

Let $c=1$. Then $t+k\le s+1$. As $k\ge t(s-t+1)$, we get $(t-1)(s-t+1)\le0$, and $t\le s+1$. So $t=1$, $s=2$, or $t=s+1$. In \eqref{t3} use $\tau\ge2(L-w)-rs+t$. The left side is then at least $L-15$ in the first case, and $L+(t^3-13t-30)/6$ in the second. Both are positive.

Let $c=0$. By Lemma~\ref{radical}, $\delta\le k$. If $t=1$ then $k\le s\le2$, so $r\le3$. So $t\ge2$. With $\tau\ge2(L-s)-rs+t+\delta$, \eqref{t3} becomes
\begin{equation}\label{t9}
 M=\delta\bigl((t-1)(s-t+1)+1\bigr)-s^2+\tfrac12s(t^2+t-4)-2\tbinom t3-4\le0 .
\end{equation}
Next we sharpen \eqref{t4}. The stabilizer of $(B,F)$ acts on $Z$ with at most four parameters. Elements acting trivially on $Z$ act on $S=W$ and $T^*$ by an automorphism of the pair, which are $\varepsilon$ parameters. The action on $\mathcal D$ is then determined, as $\mathcal D$ embeds into $\Hom(T,S)$. There remain $t\delta$ parameters $T\to\mathcal D$. So $2(L-s)-rs+t+k\le t\delta+\varepsilon+4$. For $m=t-s\ge0$, Lemma~\ref{pencil3} gives
\begin{equation}\label{t10}
 \delta(\delta+m-1)+m^2-2s-4-\max\bigl\{\tfrac13s(s-m),\tfrac12(s-m)^2\bigr\}\le0 .
\end{equation}
If $s\ge t-1$, the coefficient of $\delta$ in \eqref{t9} is positive. For $t\ge5$ the value at $\delta=0$ is concave in $s$ on $[t-1,2t]$ with end values $(t^3-7t-18)/6$ and $\frac23(t^3-3t^2-7t-6)$, which are positive. For $t\le4$ we use $\delta\ge8-t$; see Calculation~\ref{calc:two}. So let $m\ge2$. Then $m\le t/2$.

Let $t\ge1000$. If $\delta\ge t$, \eqref{t10} fails. Let $\delta<t$, $\xi=m/t\le\frac12$. Since
\[ M-\tfrac16t^2(t-3m)+tm\delta=\delta(m+t)-m^2+\tfrac32mt+2m+\tfrac12t^2-\tfrac83t-4>0, \]
\eqref{t9} gives $\delta/t>\eta:=\bigl(\frac{1-3\xi}{6\xi}\bigr)_+$. Then the left side of \eqref{t10} is at least
\[ t^2\,G(\xi)-3t-4,\qquad G(\xi)=\eta(\eta+\xi)+\xi^2-\max\bigl\{\tfrac13(1-\xi)(1-2\xi),\tfrac12(1-2\xi)^2\bigr\} . \]
\begin{calculation}\label{calc:two}
(a) $G(\xi)>\frac1{200}$ for $0<\xi\le\frac12$. For $\xi\le\frac1{40}$ this is clear, as $\eta>6$. The interval $[\frac1{40},\frac12]$ is divided into $19000$ equal parts. On each of them $G$ is bounded below in exact rational arithmetic by using the monotonicity of each term.
(b) For $2\le t<1000$, $\frac t2\le s\le2t$ and $r=t+\delta\ge8$, no $\delta$ satisfies both \eqref{t9} and, if the coefficient of $\delta$ in \eqref{t9} is not positive, \eqref{t10}. Since the left side of \eqref{t10} increases with $\delta$, only the least $\delta$ allowed by \eqref{t9} has to be tested.
(c) For $z=2$, $3\le r\le7$, $n\ge7$ the conditions \eqref{eq:elem}, \eqref{t2}, \eqref{t3}, \eqref{t6}, \eqref{t7} with $k=(st-2\binom t2)_+$ leave exactly the following cases.
\begin{center}
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule $(r,w)$ & $(t,s)$ & $(r,w)$ & $(t,s)$\\ \midrule
$(3,2)$ & $(2,1),(2,2),(3,2)$ & $(5,2),(6,2)$ & $(1,2),(2,2),(3,2),(4,2)$\\
$(4,1),\dots,(7,1)$ & $(2,1)$ & $(7,2)$ & $(1,2),(3,2),(4,2)$\\
$(4,2)$ & $(2,2),(3,2),(4,2)$ & $(7,3)$ & $(5,3),(6,3)$\\
\bottomrule
\end{tabular}
\end{center}
\end{calculation}
As $t^2/200>3t+4$ for $t\ge1000$, this finishes $r\ge8$. In the table all cases with $r\ge4$ have $c=0$ and $w<\binom{r-1}2$, so $\delta\le k$ by Lemma~\ref{radical}. If $w=1$, then $F_1,F_2$ are two independent covectors on $T$ and $k=0<\delta$. If $w=2$ and $r\ge5$, Lemma~\ref{pencil3} gives $k\le2$ for $t\le2$ and $k\le4-t$ for $t=3,4$, which is less than $\delta=r-t$. If $(r,w)=(7,3)$ then $k\le6-t<7-t$. So only $(r,w,z)=(3,2,2)$ and $(4,2,2)$ are left.

\emph{The case $(3,2,2)$.} The kernel of $B$ is spanned by a decomposable bivector. So $V$ has a basis $X,Y_1,Y_2$ with $B(Y_1,Y_2)=0$, and $A_i=[X,Y_i]$ gives a basis of $W$. By \eqref{eq:cyc} the matrix $([Y_i,A_j])$ is symmetric, and there is no other condition. So for fixed $B$ these laws form an open subset of a linear space. We may take a general member. Two general binary quadratic forms can be diagonalized simultaneously. So there is a basis $C_1,C_2$ of $Z$ with $[Y_i,A_j]=\delta_{ij}C_i$. Adding a combination of $Y_1,Y_2$ to $X$ we obtain $[X,A_1]=pC_2$, $[X,A_2]=qC_1$ with $pq\ne0$, and scaling $X,Y_1,Y_2$ gives $p=q=1$. Adding elements of $W$ to the $Y_i$ gives $[Y_1,Y_2]=0$. So $\g$ is the algebra
\[ [X,Y_i]=A_i,\quad[Y_i,A_i]=C_i,\quad[X,A_1]=C_2,\quad[X,A_2]=C_1 . \]
Let $\alpha\in V^*$, $\alpha(X)=-2$, $\alpha(Y_1)=\alpha(Y_2)=1$. For $a\in V$ add $s\alpha(a)(A_1-A_2)$ to both $[a,A_1]$ and $[a,A_2]$, and put $[a,C_1]=-[a,C_2]=s\alpha(a)(C_1+C_2)$. One checks that the actions of $X,Y_1,Y_2$ on $W+Z$ commute and that the Jacobi identity holds for $X,Y_1,Y_2$. So this is a line of Lie laws. For them $\gamma_3\subset\ang{A_1-A_2}+Z$, $\gamma_4\subset Z$, $\gamma_5\subset\CC(C_1+C_2)$, $\gamma_6=0$, so they are nilpotent, and
\[ [Y_1,[Y_1,[Y_1,[X,Y_1]]]]=s^2(C_1+C_2) . \]
For $s\ne0$ the class is five. This is a motion.

\emph{The case $(4,2,2)$.} If all forms in the pencil $B^*W^*$ were singular, two independent ones would be decomposable with product zero, so they would have a common factor, and $B$ would have a radical, against Lemma~\ref{radical}. So the pencil contains a nonsingular form. Wedging with it is an isomorphism $V^*\to\Lambda^3V^*$. So for all such $B$ the condition \eqref{eq:cyc} on each coordinate of $F$ has the same rank four, and the laws of this type form an irreducible family. Take a general member. The pencil then contains two decomposable forms with nonzero product. So $V=U_1\oplus U_2$ with bases $x_i,y_i$ of $U_i$, $B(x_i,y_i)=A_i$ is a basis of $W$ and $B(U_1,U_2)=0$. By \eqref{eq:cyc}, $F(U_1,A_2)=F(U_2,A_1)=0$, and the maps $F(\cdot,A_i)\colon U_i\to Z$ are arbitrary, hence isomorphisms. A change of basis $g\in\GL(U_i)$ changes the matrix of this map by $g\det g$, and every invertible matrix has this form. So we may assume $F(x_i,A_i)=C_1$, $F(y_i,A_i)=C_2$ for a basis $C_1,C_2$ of $Z$. As $Q$ is free, also $Q(x_1,x_2)\notin\CC C_1$.

Let $H$ be the hyperplane ideal generated by $X=y_1+y_2$, $Y_1=-x_1$, $Y_2=-x_2$ and $W+Z$. Modulo $Z$ we have $[X,Y_i]=A_i$ and $[Y_1,Y_2]=0$, and $[Y_i,A_j]=-\delta_{ij}C_1$, $[X,A_i]=C_2$. So $H'=W+Z$, $\dim H/H'=3$, and $U=\ang{Y_1,Y_2}\subset H/H'$ is determined by the kernel of $\Lambda^2(H/H')\to W$. We have $[U,W]=\CC C_1$. For a general hyperplane $E_0\subset V$ the corresponding plane is spanned by general vectors of $U_1$ and $U_2$, and its product with $W$ is $Z$. So $f(H)\le2$. We show $t(H)\le1$. Consider a semisimple derivation of $H$. It preserves $U$. Let $\xi$ be its eigenvalue on $(H/H')/U$. On $U$ we have the symmetric form $(a,a')\mapsto[a,[X,a']]$ with values in $\CC C_1$, which is minus the unit matrix, and the function $a\mapsto[X,[X,a]]$ modulo $C_1$ with values $(1,1)$. They do not depend on lifts, and adding an element of $U$ to $X$ does not change them. So the derivation preserves the line $Y_1-Y_2$, which is not isotropic, and its orthogonal line. By the form it has the same eigenvalue $\eta$ on both, so it acts on $U$ by $\eta$. Its eigenvalue on $Z/\CC C_1$ is $2\xi+\eta$, and it is also $2\eta$ as $[Y_1,Y_2]\notin\CC C_1$. So $\eta=2\xi$. This proves $t(H)\le1$. By Lemma~\ref{marked}, $\dim\Der\g\le8+2+1=11$. But $t=4$, and \eqref{t1} gives $\dim\Der\g\ge4\cdot2+4=12$.

This completes the proof of Theorem~\ref{class3}.\qed
\section{One generator of the dual module}\label{sec:cyclic}

\begin{theorem}\label{cyclic}
Let $\dim\g=n\ge7$, $K=\g'$ abelian and $b=\dim K/[\g,K]=1$. Then $\g$ is not rigid.
\end{theorem}
By Theorem~\ref{class3} we may assume that the class is at least four. Put $L_K=\dim K$ and $p=r-2$, so $n=p+2+L_K$. In this section we write $m=L_K$ for short. The remark after Lemma~\ref{b2} explains how the theorem is used later.

\subsection{A description of the laws}\label{ss:cyclic}
The bracket of $P$ modulo $[\g,K]$ is an alternating form $\omega_0\ne0$. Choose a linear function on $\gamma_3/\gamma_4$ that is not zero on $[\g,K]$. Composed with the action on a generator of $K/[\g,K]$ it gives $0\ne\lambda\in P^*$, and the Jacobi identity gives $\lambda\wedge\omega_0=0$. So $\omega_0$ has rank two. Choose letters $x,y$ with $\omega_0(x,y)=1$ and letters $u_1,\dots,u_p$ whose images are a basis of the radical of $\omega_0$. Put $w=[x,y]$, let $X,Y$ be the actions of $x,y$ on $K$, and
\[ A_i=[u_i,x],\qquad B_i=[u_i,y] . \]
These lie in $[\g,K]$. The action $D_i$ of $u_i$ satisfies $D_iw=XB_i-YA_i$ by the Jacobi identity. The element $w$ generates $K$ under $P$, because $K=\CC w+[\g,K]$. Hence $D_iK\subset XK+YK$, so $[\g,K]=XK+YK$ and $w$ generates $K$ under $X$ and $Y$ alone. So
\[ K\cong\CC[X,Y]/\operatorname{Ann}(w)=A,\qquad w\leftrightarrow1, \]
where $A$ is the algebra of Section~\ref{ss:operators}. We identify $K$ with $A$ and multiply elements of $K$ in $A$. The Lie bracket on $K$ is still zero. We have $[\g,K]=J$, $\dim J=m-1$, and $\Sigma=\{a\in A:Ja=0\}$ is the center of $\g$, of dimension $z$. Since an operator in $A$ is determined by its value on $1$,
\begin{equation}\label{c1}
 D_i=XB_i-YA_i,\qquad [u_i,u_j]=A_iB_j-B_iA_j+\omega_{ij},\qquad \omega_{ij}\in\Sigma .
\end{equation}
Indeed $X[u_i,u_j]=D_jA_i-D_iA_j=X(A_iB_j-B_iA_j)$, and the same holds for $Y$. Conversely, for commuting nilpotent $X,Y$ with cyclic vector $w$ and any $A_i,B_i\in J$, $\omega_{ij}=-\omega_{ji}\in\Sigma$ these formulas define a nilpotent Lie law. The Jacobi identity for $u_i,u_j,u_k$ is the vanishing of a determinant with two equal rows after expansion, $\sum_{\rm cyc}(XB_i-YA_i)(A_jB_k-B_jA_k)=0$, and for the other triples it was used to derive the formulas. The terms $\gamma_2,\gamma_3,\dots$ are $A,J,J^2,\dots$.

\emph{Adapted frames.} The data $(X,Y,w;A_i,B_i,\omega_{ij})$ up to isomorphism of $K$ are given by the choice of the letters $x,y,u_i$ in $\g$. We need the following invariance. For $s,t\in K$ replace
\begin{equation}\label{c2}
 x\mapsto x+s,\qquad y\mapsto y+t,\qquad u_i\mapsto u_i+B_is-A_it .
\end{equation}
Then $w$ becomes $f=1+Xt-Ys$, a unit of $A$. Using \eqref{c1} one finds that $A_i,B_i,\omega_{ij}$ become $fA_i,fB_i,\omega_{ij}=f\omega_{ij}$. For example $[u_i+B_is-A_it,x+s]=A_i+D_is-X(B_is-A_it)=(1+Xt-Ys)A_i$. Dividing by the new cyclic vector we get the same data as before. Also $u_i\mapsto u_i+\sigma_i$ with $\sigma_i\in\Sigma$ does not change the data. So \eqref{c2} and these changes define automorphisms of $\g$, and they form a group of dimension $2m+pz$.

Let a family of laws \eqref{c1} be given. The members isomorphic to $\g$ are given by the adapted frames of $\g$. These have at most $4+2p+p^2$ parameters for the images of $x,y,u_i$ in $P$, where the span of the $u_i$ is fixed, and $(2+p)m$ for the lifts. By the invariance,
\begin{equation}\label{c3}
 \text{the members isomorphic to $\g$ have dimension at most }4+2p+p^2+p(m-z).
\end{equation}

\subsection{One-dimensional layers}
\begin{proposition}\label{width}
In the situation of Theorem~\ref{cyclic} suppose $\dim J^i/J^{i+1}\le1$ for all $i\ge1$, and that the class is at least four. Then $\g$ is not rigid.
\end{proposition}
\begin{proof}
Suppose $\g$ is rigid. Some letter acts as a generator $T$ of $J$, so $A=\CC[T]/T^m$ with $m\ge3$ and $\Sigma=\CC T^{m-1}$, $z=1$. The form $\lambda$ above is the coefficient of $T$ in the action, and $\omega_0=\lambda\wedge\eta$. So we may choose $x$ with $\lambda(x)=1$ and $X=T$, $y$ with $\lambda(y)=0$, and $\lambda(u_i)=0$. Then $Y,D_i\in T^2A$. Since $[x,u_i]\in TK$, we may add elements of $K$ to the $u_i$ and assume $[x,u_i]=0$. Let $D_{u}$ denote the action of $u\in\ang{u_1,\dots,u_p}$.

(1) \emph{$D_u\ne0$ for $u\ne0$.} Suppose $D_u=0$. Then $T[y,u]=[x,[y,u]]=[w,u]=0$ and $T[u',u]=0$ for $u'$ in the span. So $\ad u$ has image in $\Sigma$ and rank at most one, against Lemma~\ref{rankone}.

(2) \emph{$D_u\notin\CC T^{m-1}$ for $u\ne0$.} Suppose $D_u=T^{m-1}$. Let $H=\ang{x,u_1,\dots,u_p}+K$, a hyperplane ideal. Then $[u,a]=\lambda'(a)\sigma$ for $a\in H$ with $\sigma=T^{m-1}$, $\lambda'\in H^*$. Here $H'=TK$ or $H'=TK+\Sigma=TK$, and $\lambda'$ vanishes on it. The map $E(a)=\lambda'(a)u$ is a derivation of $H$: it kills $H'$, and $[Ea,a']+[a,Ea']=\lambda'(a)\lambda'(a')\sigma-\lambda'(a')\lambda'(a)\sigma=0$. Consider $\ad y|_H+sE$. On $H/H'$, with basis $x,w,u_i$, the map $\ad y$ sends $x\mapsto-w$ and the others to zero, since $[y,u_i]\in\Sigma+J=TK$. As $\lambda'(x)=0$, $\lambda'(u)=0$ and $\lambda'(w)=1$, $E$ sends $x\mapsto0$, $w\mapsto u$, $u\mapsto0$ and $u_i$ into $\CC u$. So the sum is nilpotent on $H/H'$, hence nilpotent, and we get a line of nilpotent laws. For $s\ne0$ their derived ideal is spanned modulo $H'$ by $w$ and $u$, so its dimension is $\dim K+1$. This is a motion.

(3) So $u\mapsto D_u$ is injective into $T^2A/T^{m-1}A$, and $p\le m-3$ if $p\ge1$.

(4) Consider the family of all laws \eqref{c1} with $K$ and the basis $w,Xw,\dots,X^{m-1}w$ fixed. Then $Y$ is a polynomial in $X$ without constant term, which has $m-1$ parameters, and the family is irreducible of dimension $(m-1)+2p(m-1)+\binom p2$. By \eqref{c3} with $z=1$
\[ (p+1)(m-1)+\tbinom p2\le4+2p+p^2 . \]
If $p\ge1$ then $m\ge p+3$ and we get $p^2+p\le4$, so $p=1$ and $m=4$. If $p=0$ then $m\le5$. Since $n=p+2+m\ge7$, either $p=0$, $m=5$ or $p=1$, $m=4$, and $n=7$.

(5) Let $p=0$, $m=5$. Then $\g$ has a basis $e_1=x$, $e_2=y$, $e_3=w,\dots,e_7$ with
\[ [e_1,e_i]=e_{i+1}\ (2\le i\le6),\quad [e_2,e_3]=\alpha e_5+\beta e_6+\gamma e_7,\quad [e_2,e_4]=\alpha e_6+\beta e_7,\quad [e_2,e_5]=\alpha e_7 . \]
Add $s\,e_7$ to $[e_3,e_4]$ and $-s\,e_7$ to $[e_2,e_5]$. The Jacobi identity holds: the only triple where new terms occur is $e_1,e_2,e_4$, where $[e_2,e_5]$ and $[e_3,e_4]$ cancel. The laws are nilpotent, as $[e_i,e_j]\in\ang{e_k:k\ge i+j}$ holds throughout, and the derived ideal $\ang{e_3,\dots,e_7}$ is not abelian for $s\ne0$. So this is a motion.

(6) Let $p=1$, $m=4$. By (3), after scaling $u=u_1$ and subtracting a multiple of $u$ from $y$, $Y=\alpha T^3$ and $D_u=T^2+\beta T^3$. By \eqref{c1} with $A_1=0$, $[u,y]=T+\beta T^2+\gamma T^3$. Write $e_3,\dots,e_6$ for $1,T,T^2,T^3$. So
\begin{gather*}
 [x,y]=e_3,\quad[x,e_3]=e_4,\quad[x,e_4]=e_5,\quad[x,e_5]=e_6,\quad[y,e_3]=\alpha e_6,\\
 [u,y]=e_4+\beta e_5+\gamma e_6,\quad[u,e_3]=e_5+\beta e_6,\quad[u,e_4]=e_6 .
\end{gather*}
On the ideal $H=\ang{x,y}+K$ let $Ex=y$, $Ee_4=\alpha e_6$ and $Ey=Ee_3=Ee_5=Ee_6=0$. This is a derivation: the conditions that involve $x$ are
\begin{align*}
 E[x,y]&=0=[y,y],& E[x,e_3]&=\alpha e_6=[y,e_3],\\
 E[x,e_4]&=0=[y,e_4]+[x,\alpha e_6],& E[x,e_5]&=0=[y,e_5],
\end{align*}
and all others are trivial. On $H/H'=\ang{x,y}$ the map $\ad u$ is zero and $E$ is nilpotent. So $\ad u|_H-sE$ is nilpotent for all $s$ and defines a line of nilpotent laws. For $s\ne0$ the derived ideal contains $y$, so its dimension increases from $4$ to $5$. This is a motion.
\end{proof}

\subsection{Proof of Theorem~\ref{cyclic}}
Suppose $\g$ is rigid. By Proposition~\ref{width} we may assume $\dim J/J^2=2$.

\emph{The case $z=1$ or $p\le1$.} Here we use the theorem of Baranovsky \cite{Ba}: the variety $\mathcal C$ of pairs of commuting nilpotent operators on $K$ is irreducible. Choose monomials $m_0=1,m_1,\dots,m_{m-1}$ in two variables such that the vectors $m_i(X,Y)w$ form a basis of $K$. They also form a basis for all $(X',Y')$ in an open neighborhood of $(X,Y)$ in $\mathcal C$. For such pairs let $A_i',B_i'$ have the same coordinates in the new basis as $A_i,B_i$ had in the old one. If $p\le1$, there are no $\omega_{ij}$. If $z=1$, the common kernel of $X',Y'$ is a line near $(X,Y)$, and it is spanned by a vector that depends regularly on the pair. Let $\omega_{ij}'$ be the corresponding multiples. By \eqref{c1} we get a morphism from an open subset of $\mathcal C$ to $N_n$ whose image contains $\g$. The condition $X'^{\,m-1}w\ne0$ defines an open subset of $\mathcal C$. It is not empty, as it contains a pair with $Y'=0$ and $X'$ a single Jordan block. So it is dense. Hence $\g$ is isomorphic to a law with $X'^{\,m-1}w\ne0$. This has one-dimensional layers, against Proposition~\ref{width}.

\emph{The case $z,p\ge2$.} For fixed $X,Y$ the laws \eqref{c1} form a linear space of dimension $2p(m-1)+\binom p2z$. By \eqref{c3}
\begin{equation}\label{c4}
 p(m+z-2)+\tbinom p2z\le4+2p+p^2 .
\end{equation}
The left side minus the right side is at least $p(m-3)-4$, and it is larger if $z>2$. So $m\le5$, and $m=5$ only if $p=z=2$ with equality. Suppose $m=5$. Then $\dim J^2=2$ and the kernel of $\Sym^2(J/J^2)\to J^2/J^3$ is a proper subspace, not zero. The $D_i$ lie in $J^2$. So an isomorphism between two members induces on $P$ modulo the radical of $\omega_0$ a transformation of $J/J^2$ that preserves this subspace. As $\Sym^2\CC^2$ is an irreducible representation, such transformations form a group of dimension at most three. So the right side of \eqref{c4} may be lowered by one, a contradiction. Hence $m=4$, because the class is at least four and $\dim J/J^2=2$. The product $\Sym^2(J/J^2)\to J^2=\CC$ has rank one since $z\ge2$. So we may choose $x,y$ with
\[ A=\CC[X,Y]/(XY,Y^2,X^3),\qquad \Sigma=\ang{Y,X^2},\qquad z=2. \]

Let $p=2$. We may assume $\omega_{12}\ne0$, as it can be varied freely. If $\omega_{12}\in\CC X^2$, change the multiplication on the space $A$ to $Y^2=sX^2$, $XY=X^3=0$, and keep the vectors $A_i,B_i\in J$ and $\omega_{12}$. For $s\ne0$ the common kernel of $X,Y$ is the line $\CC X^2$. So \eqref{c1} gives a line of nilpotent laws whose members with $s\ne0$ have $z=1$. They are not rigid by the first case, so $\g$ is not rigid. Otherwise $\omega_{12}$ is a multiple of $W=Y+aX^2$. In the basis $1,X,X^2,W$ put $XW=W^2=0$ and $X^3=sW$, and let $Y=W-aX^2$. This is an associative algebra which for $s=0$ is $A$. For $s\ne0$ it is generated by $X$, and $W$ spans its socle. Again \eqref{c1} with fixed $A_i,B_i,\omega_{12}$ is a line of nilpotent laws, and for $s\ne0$ they are not rigid by Proposition~\ref{width}.

Let $p\ge3$. Let $\beta_i$ be the coefficient of $X$ in $B_i$. Then $D_i=\beta_iX^2$. Let $\eta,\theta$ be the alternating forms on $M=\ang{u_1,\dots,u_p}$ that give the $Y$- and $X^2$-coordinate of $[u_i,u_j]$. They can be varied freely by $\omega_{ij}$. So we may assume $\beta\ne0$ and $\eta|_{\ker\beta}\ne0$. By the remarks after \eqref{c2}, $\dim\Aut\g\ge2m+pz=8+2p$, while $n=p+6$. So $\dim\Der\g-n\ge p+2$. Let $H=\ang{y}+M+K$. Since $[y,1]=Y$, $[u_i,1]=\beta_iX^2$, $[u_i,y]=B_i$, we have $H'=\ang{X,Y,X^2}$, and this is central in $H$. Any other hyperplane ideal contains $K$ and an element $x'$ that acts as $X$ plus a combination of $Y$ and $X^2$. Then $[x',[x',1]]=X^2\ne0$, so its class is at least three. Hence $f(H)=0$, and Lemma~\ref{marked} gives $t(H)\ge p+2=\dim H/H'$. So a maximal torus of $\Aut H$ has independent weights on $H/H'$, and its weights on $\Lambda^2(H/H')^*$ are distinct and belong to decomposable forms. Therefore the image of $(H')^*$ in $\Lambda^2(H/H')^*$ is spanned by decomposable forms. Let $a,c$ be the coordinates dual to $y$ and $1$, and view $\beta,\eta,\theta$ as forms in the remaining coordinates. The image is spanned by
\[ -a\wedge\beta,\qquad a\wedge c+a\wedge\lambda_1+\eta,\qquad -c\wedge\beta+a\wedge\lambda_2+\theta \]
with $\lambda_1,\lambda_2\in M^*$. Let a combination with coefficients $c_1,s,t$ be decomposable. If $t\ne0$, set $a=0$ and square. The terms with $c$ give $\beta\wedge(s\eta+t\theta)=0$. If $t=0$, the terms with $a\wedge c$ give $s^2\eta=0$, so $s=0$. In both cases $(s\eta+t\theta)|_{\ker\beta}=0$. This is a linear condition on $(s,t)$, which fails for $(1,0)$. So decomposable forms do not span the image, a contradiction. \qed

\begin{lemma}\label{b2}
Let $\g$ be rigid of dimension $n\ge7$ with $K=\g'$ abelian. Then the class of $\g$ is at least four, $b\ge2$ and $r\ge3$.
\end{lemma}
\begin{proof}
Theorems~\ref{class3} and \ref{cyclic} give the first two statements, and $b\le\binom r2$ since the brackets of letters span $K/[\g,K]$.
\end{proof}
This is the only way in which Theorem~\ref{cyclic}, and with it the irreducibility of the commuting variety, enters the rest of the proof.

\section{Dimension seven}\label{sec:seven}

\begin{proposition}\label{dim7}
A nilpotent Lie algebra of dimension seven with abelian derived ideal is not rigid.
\end{proposition}
\begin{proof}
Suppose $\g$ is rigid. By Lemma~\ref{b2} the numbers $\dim\gamma_i/\gamma_{i+1}$ are $3,2,1,1$. Let $c_0$ induce a basis of $\gamma_3/\gamma_4$ and let $\gamma_4=\CC d_0$. Then $[p,c_0]=\lambda(p)d_0$ with $0\ne\lambda\in P^*$. For $k\in K$ let $\chi_k(p)$ be the coefficient of $c_0$ in $[p,k]$. Applying $[p,[q,k]]=[q,[p,k]]$ we find $\chi_k=\kappa(k)\lambda$, where $\kappa\ne0$ is a linear function on $K/\gamma_3$. By the Jacobi identity modulo $\gamma_4$ the form $\alpha=\kappa([\cdot,\cdot])$ on $P$ satisfies $\lambda\wedge\alpha=0$, and $\alpha\neq0$. So there are letters $x,y,z$, a basis of $P$, with dual basis satisfying $\lambda=x^*$, $\alpha=x^*\wedge y^*$. Put $a=[x,y]$, $c=[x,a]$, $d=[x,c]$. They can serve as an element with $\kappa(a)=1$, as $c_0$ and as $d_0$. Let $b_0\in K$ induce a basis of $\ker\kappa\subset K/\gamma_3$. Modulo $\gamma_3$ we have $[x,z]=\rho b_0$, $[y,z]=\sigma b_0$.

We may assume $\sigma\ne0$. Indeed, add $s\,b_0$ to $[y,z]$ and $-s[x,b_0]$ to $[z,a]$. As $[x,b_0]\in\CC d$ is central and $[z,\gamma_3]=0$, the Jacobi identity has to be checked only for $x,y,z$, where the two terms cancel. So $\g$ lies on a line of nilpotent laws of the same type with $\sigma\ne0$ in general. Replace $x$ by $x-(\rho/\sigma)y$ and recompute $c,d$. Then $[x,z]\in\ang{c,d}$, and adding a combination of $a,c$ to $z$ gives $[x,z]=0$. With $b=[y,z]$ all products of basis vectors that are not zero are
\begin{gather*}
 [x,y]=a,\quad[y,z]=b,\quad[x,a]=c,\quad[x,c]=d,\quad[x,b]=\epsilon d,\quad[z,a]=-\epsilon d,\\
 [y,a]=\varphi d,\quad[y,b]=\chi d,\quad[z,b]=\iota d .
\end{gather*}
The Jacobi identity for $x,y,z$ gives the relation between $[x,b]$ and $[z,a]$. The coefficient $\iota$ is free, so we may assume $\iota\ne0$. On the ideal $H=\ang{x,z,a,b,c,d}$ let
\[ Ex=z,\qquad Eb=-\iota c,\qquad Ec=-\epsilon d,\qquad Ez=Ea=Ed=0 . \]
This is a derivation: from $[x,a]=c$ we need $[z,a]=-\epsilon d$, from $[x,b]=\epsilon d$ we need $[z,b]-\iota[x,c]=0$, and the other conditions are trivial. So $\ad y|_H+sE$ defines a line of Lie laws. They are nilpotent, since in the order $y,x,z,b,a,c,d$ all products are combinations of later vectors. The derived ideal contains $[y,x]=-a+sz$ and $[y,z]=b$, and $[-a+sz,b]=s\iota d\ne0$ for $s\ne0$. So it is not abelian. This is a motion.
\end{proof}

\begin{calculation}\label{calc:laws}
The Jacobi identity holds, with all parameters as indeterminates, for the lines of laws in the case $(3,2,2)$ of Section~\ref{sec:three}, in parts (5) and (6) of the proof of Proposition~\ref{width}, and in the proof of Proposition~\ref{dim7}. At one point with integral parameters the dimensions of the lower central series are: in the case $(3,2,2)$, $7,4,2,0$ for $s=0$ and $7,4,3,2,1,0$ for $s=1$; in part (6), $7,4,3,2,1,0$ and $7,5,4,3,2,1,0$; for Proposition~\ref{dim7}, $7,4,2,1,0$ and $7,4,3,2,1,0$.
\end{calculation}

From now on $n\ge8$.
\section{One-dimensional center}\label{sec:zone}

\begin{theorem}\label{zone}
Let $n\ge8$, let $K=\g'$ be abelian and $\dim Z(\g)=1$. Then $\g$ is not rigid.
\end{theorem}
Suppose $\g$ is rigid. By Lemma~\ref{b2} we have $l\ge1$, $b\ge2$, $r\ge3$.

\subsection{Inequalities}
The module $N$ has one generator and $A$ acts faithfully. So $N\cong A$ as an $A$-module, $\dim K=1+h+l$ and $b=\dim\soc A$. If $h=1$ then $A=\CC[T]/T^m$ and $b=1$. So $h\ge2$. Let $I$ be the ideal of relations between $x_1,\dots,x_h$ in the polynomial ring $S$ localized at the origin, $A=S/I$, $I\subset\mathfrak m^2$. Put
\[ a=\dim J^2/J^3,\qquad q=\tbinom{h+1}2-a . \]
The initial forms of degree two of elements of $I$ form a space $\mathcal Q\subset\Sym^2(J/J^2)$ of dimension $q$. We have $\mu=\dim I/\mathfrak mI$ and $\beta=\dim\operatorname{Tor}_2^S(A,\CC)$.

\begin{lemma}\label{z1bounds}
\begin{enumerate}
\item[(i)] $\mu\ge\max(h+1,q)$, $\beta\ge\mu-1$, and $\beta=\mu-1+b\ge\mu+1$ if $h=3$.
\item[(ii)] $\beta\ge\frac13(h^3-h)-hl+(l-a)$.
\item[(iii)] Let $c=h(h+l)-\dim\Der A$. Then $c\ge0$, and $c\ge h-1$ if $q>0$.
\item[(iv)] $\beta+c+R(\mu-h+l)-\binom{R+1}2\le h^2+1$.
\item[(v)] If $d>0$ then $R=l+d$ and $d\le\mu$.
\item[(vi)] If $d=0$ then $R\le l$ and $\mu+l-1\le2(r-1)+k$, where $k=1$ if $R>0$, and $k$ is the least order of an element of $I$ if $R=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) If $\mu=h$, then $A$ is a complete intersection and $b=1$. Elements of $I$ with independent quadratic initial forms are independent modulo $\mathfrak mI\subset\mathfrak m^3$. The kernel of $S^\mu\to I$ has rank $\mu-1$. For $h=3$ use the Euler characteristic $1-\mu+\beta-\dim\operatorname{Tor}_3=0$ and $\operatorname{Tor}_3\cong\soc A$.

(ii) In the Koszul complex consider chains $\sum e_i\wedge e_j\otimes x_k$ with constant coefficients, a space of dimension $h\binom h2$. Their boundaries lie in the kernel of the surjection $\CC^h\otimes J^2\to J^3$, of dimension $hl-(l-a)$. Modulo $\Lambda^2\CC^h\otimes J^2$ a boundary in this space comes from $\Lambda^3\CC^h\otimes1$. So at least $h\binom h2-\binom h3-hl+(l-a)$ classes are independent.

(iii) A derivation of $A$ maps $J$ to $J$ and is determined by the images of the $x_i$. Its linear part in $\gl(J/J^2)$ preserves $\mathcal Q$. So $c$ is at least the dimension of the $\GL_h$-orbit of $\mathcal Q$ in a Grassmannian of $\Sym^2\CC^h$. The closure of this orbit contains a closed orbit $\GL_h/Q_0$ with $Q_0$ parabolic. Since $\Sym^2\CC^h$ is irreducible and $0<q<\binom{h+1}2$, $Q_0$ is not the whole group, and then $\dim\GL_h/Q_0\ge h-1$. (If $q=\binom{h+1}2$ then $l=0$.)

(iv) An element of the normalizer $\mathcal N$ of $J$ in $\GL(A)$ induces an automorphism of $A$. After composing with its inverse it commutes with $A$ and is the multiplication by a unit. So $\dim\mathcal N=\dim\Der A+1+h+l$. Insert this and $r=h+R$ in Lemma~\ref{normalizer}(i).

(v) If $d>0$, the map $P\to J$ is not injective, so by Lemma~\ref{normalizer}(ii) it is onto. Hence $r-d=h+l$. Let $\mathcal B=C_\g(K)$ and $S_0=\g/\mathcal B$, which we identify with $J$. Choose lifts of $S_0$. For $y\in\mathcal B$ the map $s\mapsto[y,s]$ is a cocycle $S_0\to K$, since $y$ centralizes $K$. Adding an element of $K$ to $y$ adds a coboundary. Changing the lifts of $S_0$ changes the cocycle by a map into $Z(\g)$, because $[\mathcal B,\mathcal B]\subset Z(\g)$ by the Jacobi identity. If the cocycle of $y$ is a coboundary plus a map into $Z(\g)$, then $[y+k,\g]\subset Z(\g)$ for some $k\in K$. As $Z(\g)$ is a line, Lemma~\ref{rankone} gives $y\in K$. So $d\le\dim H^1(S_0,K)-e_0$, where $e_0$ is the dimension of the image of $\Hom(S_0,Z(\g))$ in $H^1(S_0,K)$. By \eqref{eq:extra}, $\dim H^1(S_0,K)=\mu+l$. Dually $H^1(S_0,K)^*$ is the space of cycles $\sum e_i\otimes a_i$ modulo boundaries, and a map into $Z(\g)$ pairs with the constant terms of the $a_i$. These constant terms vanish for the letters $x_i$, as the $x_i$ are independent modulo $J^2$, and they are arbitrary for the letters that form a basis of $J^2$. So $e_0=l$.

(vi) $P\to J$ is injective, so $r\le h+l$. Lemma~\ref{insertion}(iii) gives $\dim\Der\g-n\ge\mu+l-1$. Let $H$ be a general hyperplane ideal, $S=H/K$, and $T$ a maximal torus of $\Aut H$ that preserves $K$. Let $T_0$ be the connected kernel of its action on $S$. It commutes with the action of $S$ on $N$. So it is determined up to a finite group by its action on $N/SN$, and $\dim T\le(r-1)+\dim N/SN$. Now use Lemma~\ref{marked}. If $R>0$ then $S$ still generates $J$ and $SN=JN$. If $R=0$ then $N/SN$ is the quotient of $S$ by a general line of variables, that is $\CC[T]/T^k$.
\end{proof}

\begin{lemma}\label{hsmall}
$h\le5$, and $h\le4$ if $d=0$. Moreover $l<2h$ if $d>0$, $R\le4$ if $d=0$, and $h=3$, $k=2$ if $d=R=0$.
\end{lemma}
\begin{proof}
Let $d>0$. With $R=l+d$ the left side of (iv) is $\beta+c+l(\mu-h)+\binom l2+d(\mu-h)-\binom{d+1}2$. For $1\le d\le\mu$ the last two terms are at least $-\binom{h+1}2$, and $l(\mu-h)+\binom l2\ge\binom{l+1}2$. If $l\ge2h$ this and $\beta\ge h$ contradict (iv). If $l<2h$ and $h\ge6$ then $q>0$ and $c\ge h-1$. With (ii) and $\binom{l+1}2-hl\ge-\binom h2$ the left side of (iv) exceeds the right side by at least $\frac13(h^3-h)-2h^2+h-2>0$.

Let $d=0$, $R>0$. By (vi) $\mu+l\le2(h+R)$, and $\mu+l\ge q+a=\binom{h+1}2$. So $R\ge\frac14h(h-3)$. In (iv) use $\beta\ge h$. With $\mu-h\ge1$, $l\ge R$ we get $\binom{R+1}2\le h^2-h+1$, and with $\mu-h+l\ge\frac12h(h-1)$ we get $\frac12R(h^2-h-1-R)\le h^2-h+1$. For $h=5$ the first gives $3\le R\le6$, which contradicts the second. For $h\ge6$ we have $5\le R<2h$, and the concave left side of the second is too large at both ends. For $h\le4$ the first inequality gives $R\le4$.

Let $d=R=0$. Then $r=h\ge3$. If $k\ge3$ then $a=\binom{h+1}2$ and $J^{k-1}\ne0$, so $l\ge\binom{h+1}2+k-3$, but (vi) and $\mu\ge h+1$ give $l\le h-2+k$. This is impossible. So $k=2$, $\binom{h+1}2\le\mu+l\le2h+1$, and $h=3$.
\end{proof}

\begin{calculation}\label{calc:zone}
All integers $(h,l,a,\mu,d,R)$ with $n=h+R+1+h+l\ge8$ and $r\geq 3$ that satisfy Lemma~\ref{z1bounds}, with the largest of the lower bounds for $\beta$ and $c$ in (i)--(iii), are listed. The bound for $h$ is relaxed to $h\le7$. Those with $l>a$ have $(h,l,a,\mu)=(2,2,1,3)$ with $R=1$, $d=0$ or $d=2,3$; $(3,2,1,5)$; or $(3,3,2,4)$. In all of them $R\le7$. Those with $l=a$ and $h\ge4$ have $(h,l,\mu)=(4,3,7),(4,4,6),(4,5,5)$ and $1\le R\le10$. Those with $l=a$ and $h\le3$ have $(h,l,\mu)=(2,1,3)$, $(2,1,4)$, $(2,2,3)$, $(2,3,3)$, $(3,1,5)$, $(3,1,6)$, $(3,2,4)$, $(3,2,5)$, $(3,3,4)$.
\end{calculation}

\subsection{Class at least five}
Here $l>a$.

\emph{$(h,l,a,\mu)=(2,2,1,3)$.} Then $J^2/J^3$ and $J^3$ are lines and $J^4=0$. The product of three elements of $E=J/J^2$ is a cubic form on $E$ whose derivatives are all multiples of the quadratic form $E\times E\to J^2/J^3$. So it is a cube $\ne0$, and the quadratic form is the square of the same linear form. We can choose $x,y$ with $xy\in J^3$, $y^2\in J^3$, $x^3\ne0$. After adding a multiple of $x^2$ to $y$ we have $A=\CC[x,y]/(xy,\,y^2-\epsilon x^3,\,x^4)$. If $\epsilon\ne0$, the relation $x^4=0$ follows from the others, and $\mu=2$. So $\epsilon=0$. For a derivation, $Dx\in J$ is arbitrary and $Dy\in\ang{y,x^3}$. Hence $c=8-6=2$, and $\beta=\mu-1=2$. Then (iv) fails for $R=1$ and for $d=2$, $R=4$. There remains $d=3$.

\emph{$(3,2,1,5)$ and $(3,3,2,4)$.} Then $J^4=0$, $\dim J^3=1$ and $\mu=q=6-a$. Put $E=J/J^2$ and $\mathcal D=\mathcal Q^\perp\subset\Sym^2E^*$, $\dim\mathcal D=a$. The generators of $I$ can be chosen with independent initial quadrics. So an element of $I$ of order at least three has its cubic part in $E\mathcal Q$, and $E\mathcal Q$ is the space of all initial cubics. As $\dim J^3=1$, the cubics in $\Sym^3E^*$ all of whose derivatives lie in $\mathcal D$ form a line $\CC F$. The number of essential variables of $F$ is at most $a\le2$. If it is two, $\mathcal D$ is a pencil of binary quadrics. It contains a square $X^2\ne0$. Then $X^3\in\CC F$, a contradiction. So $F=X^3$, and $\mathcal D\cap XE^*=\CC X^2$, because $XY\in\mathcal D$ with $Y\notin\CC X$ would give the further cubic $X^2Y$.

We bound $c$ from below. The linear part of a derivation preserves the line $\CC X$, which is two conditions. For $a=2$ it also preserves the image of $\mathcal D$ in $\Sym^2(E^*/\CC X)$, which is a line; this is at least one more condition. The identity of $E$ satisfies these conditions, but it is not the linear part of a derivation. Otherwise the semisimple part of this derivation would be a derivation with the same linear part, $A$ would be graded and generated in degree one, and its ideal would be generated by $\mathcal Q$, as $\mu=\dim\mathcal Q$. But all elements of $\mathcal Q$ vanish at the point $X\in E^*$, since $X^2\in\mathcal D$. So $A$ would be infinite-dimensional. This is one more condition. Now consider derivations with linear part zero. They induce $\Theta\colon E\to J^2/J^3$. Differentiating the relations in $\mathcal Q$ we see that the bilinear form $(e,e')\mapsto e\,\Theta(e')+e'\,\Theta(e)$ with values in $J^3=\CC$ vanishes on $\mathcal Q$. Since the triple product is $X^3$, these forms run through $XE^*$ when $\Theta$ varies, and they vanish on $\mathcal Q$ only if they are in $\CC X^2$. These are two conditions. So $c\ge2+1+2=5$ for $a=1$ and $c\ge6$ for $a=2$. By (i), $\beta\ge\mu+1$. Since $\mu-h+l=4$ and $0\le R\le7$, the left side of (iv) is at least $\beta+c+\frac12R(7-R)\ge11>10$, a contradiction.

\subsection{Class four}
Now $J^3=0$ and $l=a$. With lifts of a basis $x_1,\dots,x_h$ of $E=J/J^2$ we have $A=\CC\oplus E\oplus J^2$ as a graded algebra, and the product is given by the space $\mathcal D=\mathcal Q^\perp\subset\Sym^2E^*$, $\dim\mathcal D=l$. Let $m_3$ be the dimension of the space of cubics on $E$ whose first derivatives all lie in $\mathcal D$.

\begin{lemma}\label{z1four}
In class four $\mu=q+m_3$, $c$ is the dimension of the $\GL(E)$-orbit of $\mathcal D$, and
\[ \beta\ge\tfrac13(h^3-h)-hl+m_3+\Bigl(l\tbinom h2-h\tbinom h3+\tbinom h4\Bigr)_+ . \]
\end{lemma}
\begin{proof}
The Koszul complex splits by degree. In degree three it is $\Lambda^3E\to\Lambda^2E\otimes E\to E\otimes J^2$, and its first map is injective. The dual of the homology at the last place consists of the elements of $E^*\otimes\mathcal D$ that are symmetric, which are the cubics in question. This gives $\mu$ and the part of $\beta$ of degree three. The part of degree four is the cokernel of $\Lambda^3E\otimes E\to\Lambda^2E\otimes J^2$, whose kernel contains $\Lambda^4E$. Every linear map preserving $\mathcal D$ extends to an automorphism of $A$, and adding elements of $J^2$ to the $x_i$ is an automorphism.
\end{proof}

\emph{$h=4$.} For $(l,\mu)=(3,7),(4,6),(5,5)$ we have $m_3=0$ and the lemma gives $\beta\ge11,13,15$. Also $c\ge3$, $\mu-h+l=6$ and $\frac12R(11-R)\ge5$ for $1\le R\le10$. So the left side of (iv) is at least $19>17$.

\emph{$h=3$, $l=3$.} Here $\mu=4$, so $m_3=1$. With $\beta\ge6$ from Lemma~\ref{z1four}, (iv) requires $c\le4$ (Calculation~\ref{calc:fam}). Let $F$ span the line of cubics. Then $c$ is at least the dimension of the orbit of $\CC F$. If $F$ has three essential variables, its derivatives span a three-dimensional space of quadrics. Take a basis of it with distinct leading monomials. Multiplying by the three variables gives at least $9-3=6$ distinct leading monomials, since the multiples of two quadratic monomials have at most one in common. So the orbit of $F$ has dimension at least six, and $c\ge5$. If $F$ is a product of three different linear forms in two variables, the orbit of $\CC F$ has dimension $2+3=5$. If $F=X^2Y$, then $X^2\in\mathcal D$ and $X^3$ is another such cubic. So $F=X^3$, and $XM\notin\mathcal D$ for $M\notin\CC X$. Hence $\mathcal D/\CC X^2$ maps isomorphically onto a pencil of binary quadrics on $X=0$. Scaling $X$ to zero we obtain a net spanned by $X^2$ and this pencil in the closure of the orbit of $\mathcal D$. Up to coordinates it is $\ang{X^2,Y^2,Z^2}$ or $\ang{X^2,Y^2,YZ}$. The orbits of these have dimensions $6$ and $5$ (Calculation~\ref{calc:fam}), so $c\ge5$.

\emph{$h=3$, $l=2$.} We need the pencils of conics. If $\mathcal D$ contains a nonsingular form, its equivalence class is given by the Segre symbol, because at most three points on the line of parameters have no moduli \cite[Ch.~XIII]{HP}. This gives the types $[111]$, $[21]$, $[3]$, $[(11)1]$, $[(21)]$. Let all members be singular. A pencil contains a form of rank two, since two independent squares have a sum of rank two. Write it as $xy$, and a second member modulo it as $\alpha x^2+\gamma y^2+\delta xz+\epsilon yz+\zeta z^2$. The vanishing of all determinants gives $\zeta=\delta\epsilon=\gamma\delta^2+\alpha\epsilon^2=0$. If $\delta$ or $\epsilon$ is not zero, the members have a common linear factor and the pencil is equivalent to $\ang{xz,yz}$. Otherwise it is a pencil of binary quadrics, $\ang{x^2,y^2}$ or $\ang{x^2,xy}$.

\emph{$h\le3$, $l=1$, and $h=2$.} For $l=1$ the type is the rank of the form. If the rank is $h$, then $\soc A=J^2$ has dimension one, which is excluded by $b\ge2$. For $h=2$, $l=2$ there are the two pencils of binary quadrics, and for $l=3$ we have $\mathcal D=\Sym^2E^*$.

\begin{calculation}\label{calc:fam}
For each of these spaces $\mathcal D$ the numbers $c$ and $m_3$ were computed by exact linear algebra:
\begin{center}
\begin{tabular}{@{}lcc@{\qquad}lcc@{\qquad}lcc@{}}
\toprule
$h=2$ & $c$ & $m_3$ & $h=3$ & $c$ & $m_3$ & $h=3$ & $c$ & $m_3$\\ \midrule
$x^2$ & 1 & 1 & $xy$ & 4 & 0 & $xy,\,z^2$ & 6 & 1\\
$x^2,y^2$ & 2 & 2 & $x^2$ & 2 & 1 & $2xy+z^2,\,x^2$ & 5 & 1\\
$x^2,xy$ & 1 & 2 & $x^2-y^2,\,y^2-z^2$ & 8 & 0 & $xz,\,yz$ & 4 & 0\\
$\Sym^2$ & 0 & 4 & $xy,\,x^2+z^2$ & 7 & 0 & $x^2,\,y^2$ & 4 & 2\\
 & & & $xy,\,2xz+y^2$ & 6 & 0 & $x^2,\,xy$ & 3 & 2\\
 & & & $x^2,y^2,z^2$ & 6 & 3 & $x^2,\,y^2,\,yz$ & 5 & 3\\
\bottomrule
\end{tabular}
\end{center}
With these values of $c$, $\mu=q+m_3$ and the bound of Lemma~\ref{z1four}, and $\beta\ge\mu+1$ for $h=3$, the inequalities of Lemma~\ref{z1bounds} leave the following cases. In class four: for $h=2$, $x^2$ with $d=1,2,3$; $x^2,y^2$ with $d=3$; $x^2,xy$ with $d=2,3$, and with $d=0$, $R=1$. For $h=3$, $xy$ with $d=R=0$ and with $d=4,5$; $x^2$ with $d=R=0$ and with $d=6$; $xz,yz$ with $d=R=0$ and with $d=3,4$; and each of $[111]$, $[21]$, $[3]$ with $d=4$. In the case $h=l=3$, $\mu=4$, they give $c\le4$.
\end{calculation}

\subsection{The remaining actions}
\emph{The case $\mathcal D=\ang{x^2,xy}$, $d=0$, $R=1$.} Here $r=3$, $n=8$, and the dimensions of $Z(\g)\subset[\g,K]\subset K\subset\g$ are $1,3,5,8$. Consider the laws for which $[\g,K]$, $[\g,[\g,K]]$ and $[\g,\g]$ are contained in the terms $F_3$, $F_1$ and $F_5$ of this fixed flag, with $F_5$ abelian and $F_1$ central. They are given by $3\cdot2\cdot3+3\cdot2\cdot1+3\cdot5=39$ numbers. The Jacobi identity gives $6$ equations for the commutation of the actions on $K/F_3$ with values in $F_1$ and $3$ for three letters, with values in $F_3$. So the family has dimension at least $30$ at $\g$. All its members near $\g$ are isomorphic to $\g$, and isomorphisms preserve the flag, whose terms are characteristic. The group of the flag has dimension $41$. So $\dim\Der\g\le11$. But Lemma~\ref{insertion}(iii) gives $\dim\Der\g\ge3+1+5-1+4=12$. This is a contradiction.

In all other cases the action of $P$ on $K$ is determined by $A$ up to equivalence. If $d>0$, then $P\to J$ is onto, and we can choose letters that act as $x_1,\dots,x_h$, as a basis of $J^2$, and $d$ letters that act by zero. If $d=R=0$, the letters act as $x_i$ plus elements of $J^2$. These elements can be removed by an automorphism of $A$, as $J^3=0$. So by Lemma~\ref{normalizer}(iii) there are $18$ explicit linear actions of groups $\mathcal S$ on spaces $H^2(P,K)$, and for a rigid $\g$ this action has an open orbit consisting of classes of algebras isomorphic to $\g$. The Lie algebra of $\mathcal S$ consists of the pairs $(k,a)$ with $[k,\rho(p)]=\rho(ap)$, and it acts on cocycles by $w\mapsto k\,w(p,q)-w(ap,q)-w(p,aq)$.

\begin{calculation}\label{calc:sclass}
For the $18$ actions the space $H=H^2(P,K)$, the Lie algebra $\operatorname{Lie}\mathcal S$ and the linear span $\mathcal L\subset\gl(H)$ of its action were computed over $\QQ$. Let $H_0\subset H$ be the subspace of classes that have a representative vanishing on all pairs containing one of the $d$ letters with zero action. It is $\mathcal S$-invariant. The result is as follows, where the last column gives the reason why no open orbit exists, or refers to Table~\ref{tab:six}.
\begin{center}\small
\begin{tabular}{@{}llcccl@{}}
\toprule
$\mathcal D$ or $A$ & $d$ & $n$ & $\dim H$ & $\dim\mathcal L$ & reason\\ \midrule
$h=2$: $x^2$ & $1,2,3$ & $8,9,10$ & $9,14,20$ & & Table~\ref{tab:six}\\
$x^2,y^2$ & $3$ & $12$ & $27$ & $28$ & fiber $6<9$\\
$x^2,xy$ & $2,3$ & $11,12$ & $20,27$ & $20,29$ & fiber $7<9$, $7<9$\\
$\CC[x,y]/(xy,y^2,x^4)$ & $3$ & $12$ & $27$ & $28$ & fiber $6<9$\\
$h=3$: $xy$ & $0$ & $8$ & $6$ & & Table~\ref{tab:six}\\
$xy$ & $4,5$ & $13,14$ & $41,51$ & $41,54$ & $H/H_0$: $25<30$, $35<40$\\
$x^2$ & $0$ & $8$ & $8$ & & Table~\ref{tab:six}\\
$x^2$ & $6$ & $15$ & $71$ & $71$ & $H/H_0$: $53<57$\\
$xz,yz$ & $0$ & $9$ & $5$ & & Table~\ref{tab:six}\\
$xz,yz$ & $3,4$ & $14,15$ & $35,44$ & $31,42$ & $\dim\mathcal L<\dim H$\\
$[111]$, $[21]$, $[3]$ & $4$ & $15$ & $44$ & $44,45,46$ & $H/H_0$: $25,26,27<30$\\
\bottomrule
\end{tabular}
\end{center}
\end{calculation}
We explain the reasons. An orbit has dimension at most $\dim\mathcal L$. An open orbit on $H$ maps onto an open orbit on $H/H_0$, and the entries give the dimension of the span of the action on $H/H_0$ and $\dim H/H_0$. In the four cases marked \emph{fiber}, an explicit point $\bar v\in H/H_0$ has an open orbit. An open orbit on $H$ would meet the fiber $v+H_0$ over $\bar v$ in an open subset, and the tangent directions along the fiber at $v+w$ come from the elements $D\in\mathcal L$ with $D\bar v=0$. They are the values $Dv+Dw$. These are affine functions of $w$ with values in $H_0$, and the span of all these affine functions has the dimension given first, which is less than $\dim H_0$.

\begin{table}[ht]
\caption{Six laws with an open orbit in their family. The basis is $e_0,\dots,e_{n-1}$: first the letters in the order $x_1,\dots,x_h$, basis of $J^2$, letters with zero action, then the basis of $K$ dual to $1,x_1,\dots,x_h$, basis of $J^2$. The entry $ij{:}k$ means that $[e_i,e_j]$ contains $+e_k$, and $ij{:}{-}k$ that it contains $-e_k$. A letter acts on $K$ by $[p,k]=\rho(p)k$, where $\rho(p)$ is the transpose, with sign $+$, of the multiplication by the corresponding $x_i$ or basis element of $J^2$, or zero.}\label{tab:six}
\small
\begin{tabular}{@{}lllll@{}}
\toprule
$\mathcal D$, $d$ & $[\text{letters},\text{letters}]$ & $I$ & $\varphi$ & increase\\ \midrule
$x^2$, 1 & 02:$-7$, 03:7, 13:$-6$, 23:5 & $3,\dots,7$ & 01:$-3$, 12:7 & $\gamma_2$: $4\to5$\\
$x^2$, 2 & 01:8, 02:7, 03:$-8$, 14:$-7$, 23:$-6$, 24:5, 34:$-5$ & $4,\dots,8$ & 12:4, 13:$-4$ & $\gamma_2$: $4\to5$\\
$x^2$, 3 & 03:8, 04:$-9$, 12:8, 13:7, 15:8, 24:6, 24:$-7$, 34:6, 35:$-6$ & $5,\dots,9$ & 13:5 & $\gamma_2$: $4\to5$\\
$xy$, 0 & 01:$-7$, 02:$-6$, 12:5, 12:$-6$ & $3,5$ & 14:5 & $\gamma_5$: $0\to1$\\
$x^2$, 0 & 01:$-6$, 02:$-5$, 02:$-7$, 12:5, 12:$-6$ & $3,4,5$ & 16:5 & $\gamma_3$: $2\to3$\\
$xz,yz$, 0 & 01:$-5$, 02:7, 12:8 & $3,6$ & 24:6 & $\gamma_5$: $0\to1$\\
\bottomrule
\end{tabular}
\end{table}

For the six cases in Table~\ref{tab:six} we have an explicit law $\g_0$ of the family.
\begin{calculation}\label{calc:six}
For each row of Table~\ref{tab:six}: $\g_0$ satisfies the Jacobi identity, its derived ideal is $K$, and $\mathcal L$ maps onto $H$ at its class. The span $I$ of the listed vectors is an ideal of $\g_0$, the bilinear map $\varphi$ has values in $I$ and vanishes if one argument is in $I$, and $\g_0+s\varphi$ satisfies the Jacobi identity for $s=\pm1$, hence for all $s$. At $s=1$ the dimension of the stated term of the lower central series is larger than at $s=0$.
\end{calculation}
So the class of $\g_0$ has an open orbit in $H$. It meets the open orbit of $\g$, hence $\g\cong\g_0$. The laws $\g_0+s\varphi$ have the same action on $I$ and the same quotient by $I$ as $\g_0$, so they are nilpotent. This is a motion. The proof of Theorem~\ref{zone} is complete.\qed
\section{More letters than generators of the radical}\label{sec:redundant}

From now on $\g$ is a rigid algebra of dimension $n\ge8$ with $K=\g'$ abelian. By Lemma~\ref{b2} and Theorem~\ref{zone} we have $l\ge1$, $b\ge2$, $r\ge3$ and $z\ge2$. Recall $h=\dim J/J^2$, $R=r-h$ and $d=\dim C_\g(K)/K$. In this section $R>0$. We show that $z=2$, that $\g$ has class four, and that $\g$ belongs to a finite list of numerical types.

We use the following notation for the rest of the paper:
\[ E=J/J^2,\qquad X=N/JN,\qquad Y=JN/J^2N,\qquad \dim X=z,\quad\dim Y=u . \]
The multiplication $E\otimes X\to Y$ is surjective. Its kernel, of dimension
\[ a=zh-u, \]
is the space of linear parts of the relations of $N$. Let $I\subset E$ be the space of letters that act by zero from $X$ to $Y$, $i=\dim I$, and $w=h-i$. The operators in $J$ that map $N$ into $J^2N$ form a space $I+J^2$ of dimension $i+l$. It embeds into $\Hom(X,J^2N)$, because an operator in $J$ is determined by its values on lifts of $X$. So
\begin{equation}\label{eq:il}
 i+l\le zv .
\end{equation}
We have $J^2N=J^2\tilde X$ for a space $\tilde X$ of lifts of $X$, hence $v\le zl$. Let $v_2=\dim J^2N/J^3N$.

\subsection{A general hyperplane ideal}
\begin{lemma}\label{gen}
Let $R>0$ and let $H$ be a general hyperplane ideal. Then $H/K$ maps onto $J/J^2$, $H'=K$, and
\begin{equation}\label{eq:JE}
 J\cdot\End_A(N)\subset J .
\end{equation}
\end{lemma}
\begin{proof}
As $P\to J/J^2$ has a nonzero kernel, a general hyperplane $S=H/K$ of $P$ maps onto $J/J^2$. So $S$ generates $J$ as an ideal, and $[\g,K]=JK=[H,K]\subset H'$. Let $x\notin H$.

Suppose $e=\dim K/H'>0$ for general $H$. Let $0\ne\lambda\in(K/H')^*$, extended to $H$ by zero on a complement of $K$, and $0\neq\zeta\in Z(\g)$. By Lemma~\ref{centerin} $\zeta\in H'$. The map $\lambda\otimes\zeta\colon H\to K$ kills $H'$ and has central values. So $\ad x|_H+s\lambda\otimes\zeta$ is a derivation of $H$. On $K$ the operator $\lambda\otimes\zeta$ commutes with $P$, its products with $P$ are zero, and its square is zero. So we obtain nilpotent laws $\g_s$ in which $K$ is an abelian ideal with abelian quotient. For small $s$ we have $\g_s\cong\g$, so $\g_s'=K$, and the radical $J_s$ of the operator algebra of $\g_s$ has the same dimension as $J$. But $J_s$ contains the algebra generated by $S$, which is $J$. So $J_s=J$ and
\[ \lambda\otimes\zeta\in J\qquad(\lambda\in(K/H')^*,\ \zeta\in Z(\g)). \]
Let $L$ be the space of all $\lambda\in(K/[\g,K])^*$ with $\lambda\otimes Z(\g)\subset J$ and $\lambda(Z(\g))=0$. For $\lambda\in L$ let $\beta_\lambda=\lambda([\cdot,\cdot])\in\Lambda^2P^*$. The map $\lambda\mapsto\beta_\lambda$ is injective. For general $S=\ker\sigma$, $\sigma\in P^*$, the space $(K/H')^*$ is the space of those $\lambda\in L$ for which $\beta_\lambda$ vanishes on $S$, that is, is a multiple of $\sigma$. It has dimension $e$. Each nonzero $\beta_\lambda$ is divisible only by the $\sigma$ in a space of dimension at most two. Counting pairs $(\sigma,\lambda)$ up to scalars we get $\dim L\ge(r-1)+(e-1)-1+1=r+e-2$. The space $L\otimes Z(\g)\subset J$ has products zero with $J$. As $J^2\ne0$, it is not all of $J$, and
\[ \dim J=h+l\ge z(r+e-2)+1 . \]
If $d>0$, then $h+l=r-d$ by Lemma~\ref{normalizer}(ii), a contradiction since $z\ge2$, $e\ge1$, $r\ge3$. Let $d=0$. Then $C_H(K)=K$, and Corollary~\ref{strict} gives $t(H)\le\dim H/H'-1=r+e-2$. With Lemmas~\ref{insertion}(iii), \ref{marked} and \ref{module}
\[ (h-1)+R(z-1)+l\le\mu-z+R(z-1)+l\le\dim\Der\g-n\le(r-1)+(r+e-2)=2r+e-3 , \]
where $\mu+Rz-z+h+l-r=\mu-z+R(z-1)+l$ was used. Together with the bound for $h+l$ we get $z(r+e-2)+R(z-1)\le2r+e-3$, which is false for $z\ge2$, $R\ge1$, $e\geq1$. So $H'=K$.

For \eqref{eq:JE} let $F\in\End_A(K)$ and $p\in S$ with a lift $\tilde p\in H$. The map $\Delta$ with $\Delta(k)=pFk$ on $K$ and $\Delta(y)=F[\tilde p,y]$ for lifts $y$ of a basis of $S$ is a derivation of $H$, by the computation in Lemma~\ref{insertion}(ii), which uses only that $F$ commutes with the action of $H$. On $K$, $x+spF$ is a sum of commuting nilpotent operators. So $\ad x|_H+s\Delta$ defines nilpotent laws, and as before $x+spF\in J$ for small $s$. Hence $pF\in J$. Since $J=AS$ and $F$ commutes with $A$, $JF\subset J$. Transposition gives the statement for $N$.
\end{proof}

Let $T$ be a maximal torus of $\Aut H$ and $t=\dim T$. It preserves $K=H'$, hence it acts on $H/K$, by conjugation on $J$, and on $J/J^2$. By Corollary~\ref{strict}
\begin{equation}\label{eq:tr}
 t\le r-2 .
\end{equation}
Indeed $H/C_H(K)$ is the image of $H$ in $J$. For $d=0$ it has dimension $r-1\ge2$. For $d>0$ it is $J$, as $C_\g(K)\not\subset H$, and $\dim J=h+l\ge2$. Lemmas~\ref{insertion}(iii) and \ref{marked} give
\begin{equation}\label{eq:mc}
 \mu-z+R(z-1)+l\le f(H)+t\le r-1+t .
\end{equation}

\begin{lemma}\label{rays}
Let a torus $T_0$ act on $N$ and, compatibly, on $E$, with one character on $X$, and suppose that the characters on $E$ span a space of rank $t_0$. Group the letters of a basis of weight vectors of $E$ such that two letters are in one group if their weights are positive rational multiples of each other, or both zero. Let $h_1,\dots,h_c$ be the sizes of the groups. Then $c\ge t_0$,
\[ \mu\ge\sum_g(h_g+z-1)=h+(z-1)c, \]
and if $\mu_g$ denotes the number of relations of $N$ with weights in the $g$-th ray, then $v_2\ge\sum_g\bigl(z\tbinom{h_g+1}2-h_g\mu_g\bigr)$.
\end{lemma}
\begin{proof}
We may assume that the character on $X$ is zero, choose lifts of $E$ and $X$ that are weight vectors, and a minimal system of relations that are weight vectors. Let $N_g$ be the quotient of $N$ by the submodule generated by the letters outside the group $g$. It is a module over the polynomial ring $S_g$ in the letters of $g$ with $z$ generators. By Lemma~\ref{module} it has at least $h_g+z-1$ minimal relations. They are images of relations of $N$ whose weights occur in $S_g\otimes X$ in positive degree, so they lie in the ray of $g$. The rays are disjoint. This gives the bound for $\mu$. In degree two the relations of $N_g$ span at most $h_g\mu_g$ dimensions of $\Sym^2\otimes X$, as in \eqref{eq:quad} below. So $\dim J^2N_g/J^3N_g\ge z\binom{h_g+1}2-h_g\mu_g$. These are quotients of $J^2N/J^3N$ with weights in different rays. Hence their dimensions add up to at most $v_2$.
\end{proof}

For every module $N$ as above
\begin{equation}\label{eq:quad}
 z\tbinom{h+1}2-v_2\le ha+(\mu-a)\le h\mu .
\end{equation}
Indeed the left side is the dimension of the space of degree-two parts of those relations that have no linear part. It is spanned by the products of letters with $a$ relations that have independent linear parts, and by the quadratic parts of the $\mu-a$ other relations in a minimal system.

\begin{lemma}\label{full}
Suppose \eqref{eq:JE} holds. If $v=zl$ then $i+l\ge z^2l$. If $z=2$, $l=2$ and $v=3$ then $i\ge2$. If $l=1$ then $v^2\le i+1$.
\end{lemma}
\begin{proof}
Let $\mathcal R$ be the kernel of $A\otimes X\to N$ for a choice of lifts of $X$, and $\mathcal R_2=\mathcal R\cap(J^2\otimes X)$, of dimension $zl-v$. We have $\mathcal R\subset J\otimes X$, so $J\mathcal R\subset\mathcal R_2$. Let $M\in\End X$ with $(1\otimes M)\mathcal R_2\subset\mathcal R_2$ and $p\in J$. Then $pM$ maps $\mathcal R$ into $\mathcal R_2$ and defines an element of $\End_A(N)$. So by \eqref{eq:JE} the operators $p'pM$ with $p,p'\in J$ belong to $J$. They map $N$ into $J^2N$, so they belong to $I+J^2$.

If $v=zl$ then $\mathcal R_2=0$, and the operators $J^2\otimes\End X$ are independent.

If $l=1$, then $J^2=\CC\epsilon$ and $\mathcal R_2=\epsilon\otimes\ker(\epsilon|_X)$. The $M$ preserving $\ker(\epsilon|_X)$ give a space of operators $\epsilon M$ of dimension $v^2$.

Let $z=l=2$ and $\mathcal R_2=\CC(c,d)$ in coordinates with respect to a basis of $X$, $c,d\in J^2$. If $c,d$ are dependent, three independent matrices preserve $\mathcal R_2$. We get $J^2\otimes\ang M$ of dimension six, modulo the operators with values in $\mathcal R_2$, which have dimension at most two. So $i+l\ge4$. If $c,d$ are independent, write $p\,Q=\varphi_Q(p)(c,d)$ for $Q\in\mathcal R$, $p\in J$. For $Q=(Q_1,Q_2)$ and $Q'$ in $\mathcal R$ we have $\varphi_{Q'}(Q_1)d=Q_1Q_2'=\varphi_Q(Q_2')c$, so both are zero. Likewise $Q_1Q_1'=\varphi_{Q'}(Q_1)c=0$ and $Q_2Q_2'=0$. So all coefficients of elements of $\mathcal R$ annihilate $\mathcal R$. If some $\varphi_Q(p)=1$, then $Q_jM$ for $j=1,2$ and all $M$ kill $\mathcal R$ and define elements of $\End_A(N)$, and $pQ_1M=cM$, $pQ_2M=dM$. If all $\varphi_Q=0$ then $J\mathcal R=0$ and all $pM$ define endomorphisms. In both cases $J^2\otimes\End X$ gives a space of dimension at least $8-2$ in $I+J^2$, so $i\ge4$.
\end{proof}

\subsection{Elements centralizing \texorpdfstring{$K$}{K}}
Let $d>0$. By Lemma~\ref{normalizer}(ii) $P\to J$ is onto, so $r=h+l+d$ and $R=l+d$. We have $[C_\g(K),C_\g(K)]\subset Z(\g)$ by the Jacobi identity.

\begin{lemma}\label{tworow}
Let $z=2$. Then $[x,\g]\not\subset Z(\g)$ for every $x\notin K$.
\end{lemma}
\begin{proof}
Suppose $[x,\g]\subset Z=Z(\g)$. Let $H$ be a general hyperplane ideal. Then $x\notin H$, $H'=K$, and $D=\ad x|_H\colon H\to Z$ is a derivation with central values, so $D(K)=0$. Put $V=H/K$, $\dim V=r-1$. For any linear map $F\colon V\to Z$ the algebra $H$ with an additional element $x$ acting by $F$ is a nilpotent Lie algebra. Let $\lambda,\kappa\in V^*$ be independent, $\{\zeta_1,\zeta_2\}$ a basis of $Z$, and $F=\lambda\otimes\zeta_1+\kappa\otimes\zeta_2$. Consider the laws with $[x,h]=F(h)$ and
\[ [h,h']_s=[h,h']+s(\lambda\wedge\kappa)(h,h')\,x\qquad(h,h'\in H). \]
The new terms in the Jacobi identity are $s(\lambda\wedge\kappa)\wedge F=0$, and $\lambda\wedge\kappa$ vanishes on $K$. So these are Lie laws, and they are nilpotent. All pairs $(F,s)$ together form an irreducible family containing $\g$. So for general $F$ the dimension of the derived ideal is the same for $s=0$ and for general $s$. For $s=0$ it is $K$ and contains $Z=F(V)$. For $s\ne0$ it contains $Z$ and projects onto $K$ along $x$. Equality of the dimensions means that $(\lambda\wedge\kappa)(\omega)=0$ for all $\omega\in\Lambda^2H$ whose bracket is in $Z$. So $\lambda\wedge\kappa=\theta([\cdot,\cdot])$ for some $\theta\in(K/Z)^*$. This is a linear condition on $\lambda\wedge\kappa$. As it holds for general $\lambda,\kappa$, it holds for all elements of $\Lambda^2V^*$.

Now return to $\g$ and write $D=\lambda\otimes\zeta_1+\kappa\otimes\zeta_2$ for the given $D$. For $\varphi\in V^*$ choose $\theta_1,\theta_2\in(K/Z)^*$ with $\varphi\wedge\lambda=\theta_1([\cdot,\cdot])$, $\varphi\wedge\kappa=\theta_2([\cdot,\cdot])$. Let $\Delta(h)=\varphi(h)x$ for lifts $h$ of $V$, $\Delta(k)=\theta_1(k)\zeta_1+\theta_2(k)\zeta_2$ on $K$, $\Delta(x)=0$. Then $\Delta$ is a derivation of $\g$: for $h,h'\in H$ both sides are $(\varphi\wedge D)(h,h')$, and for $x,h$ both are zero because $\Delta(Z)=0$. So $\exp\Delta$ maps $H$ to the hyperplane ideal $\{h+\varphi(h)x\}+K$. Hence the orbit of $H$ under $\Aut\g$ has dimension $r-1$. The derivations counted in Lemma~\ref{insertion}(iii) map $\g$ into $K$ and preserve $H$. So $\dim\Der\g\ge(r-1)+(\mu+Rz+\dim K-z+h+l)$, and Lemma~\ref{marked} with $f(H)\le r-1$ gives $\mu-z+R(z-1)+l\le t\le r-2$. For $z=2$, $R=l+d$ and $r=h+l+d$ this is $\mu+l\le h$. But $\mu\ge h+1$.
\end{proof}

\begin{corollary}\label{dbound}
Let $z=2$. Then $d\le\mu-a$.
\end{corollary}
\begin{proof}
Choose lifts of $S_0=\g/C_\g(K)\cong J$. For $y\in C_\g(K)$ the map $s\mapsto[y,s]$ is a cocycle $S_0\to K$. If it is a coboundary plus a map into $Z(\g)$, then $[y+k,\g]\subset Z(\g)$ for some $k\in K$, and $y\in K$ by Lemma~\ref{tworow}. So $d$ is at most the codimension of the image of $\Hom(S_0,Z(\g))$ in $H^1(S_0,K)$. By \eqref{eq:extra} $\dim H^1(S_0,K)=\mu+zl$. The image consists of the functionals on $H_1$ that depend only on the class in $S_0\otimes X$ of a cycle in $S_0\otimes N$. These classes are $\ker(E\otimes X\to Y)$ for the letters $x_1,\dots,x_h$ and everything for the letters that form a basis of $J^2$. So its dimension is $a+zl$.
\end{proof}

\begin{lemma}\label{tfaithful}
If $K$ is an indecomposable $A$-module, then $T$ acts on $J/J^2$ with finite kernel. So $t\le h$.
\end{lemma}
\begin{proof}
A torus acting trivially on $J/J^2$ acts trivially on $J$. Let $T_1$ be the connected kernel of the action on $J$ and suppose $T_1\ne1$. It commutes with $A$, so it acts on the indecomposable module $K$ by one character $\chi$. Let $C=C_\g(K)$ and $R_0=(C\cap H)/K$, of dimension $d-1$. Choose $T_1$-stable lifts $S_1\subset H$ of $J$, of weight zero, and lifts $y_j$ of a basis of $R_0$ by weight vectors with weights $\omega_j$. Since $C\not\subset H$ we can take $x\in C$.

\emph{Claim: $\chi\ne0$, all $\omega_j$ are in $\{0,\chi\}$.} First let $z=2$. Suppose $\omega_j\ne\chi$. Then $[y_j,S_1]=0$, and $[y_j,C]\subset Z(\g)$. So $[y_j,\g]\subset Z(\g)$, contrary to Lemma~\ref{tworow}. So all $\omega_j=\chi$, and $\chi\neq0$ as $T_1$ acts nontrivially on $H$.

Let $z\ge3$. By Lemma~\ref{principle}, applied to the pairs of a cocycle in $Z^2(P,K)$ and a hyperplane of $P$, we may assume that the pair $(\g,H)$ is general. A cocycle in $Z^2(J\oplus C/K,K)$ consists of a cocycle on $J$, a linear map from $C/K$ to $Z^1(J,K)$, and an arbitrary alternating form $\eta$ on $C/K$ with values in $Z(\g)$. So the classes $f_y\in H^1(J,K)$, $y\in R_0$, form a general linear map $R_0\to H^1(J,K)$, and $\eta|_{R_0}$ is general and independent of it. If $[y,S_1]=0$, and $S_1$ differs from fixed lifts of $J$ by a map $\tau\colon J\to R_0$ modulo $K$, then $f_y$ is the class of $-\eta(y,\tau(\cdot))$. If this holds for all $y\in R_0$, then $f|_{R_0}$ belongs to a family with $(h+l)(d-1)$ parameters. But $f|_{R_0}$ is a general element of a space of dimension $(d-1)\dim H^1(J,K)\ge(d-1)(h+l+z-1)$ by Lemma~\ref{module}. So if $d\ge2$, then $\omega_j=\chi$ for some $j$. Next, $\eta(y_j,y_k)\ne0$ only if $\omega_j+\omega_k=\chi$. So $R_0$ is the orthogonal sum with respect to $\eta$ of the subspaces belonging to the pairs $\{\omega,\chi-\omega\}$. A general alternating form on $\CC^m$ with values in $\CC^z$, $z\ge3$, has no orthogonal decomposition into parts of dimensions $m_1,m_2>0$, since this is $zm_1m_2$ conditions and the decompositions have $2m_1m_2$ parameters. So all $\omega_j$ belong to $\{0,\chi\}$. If $\chi=0$, all weights on $H$ are zero, which is impossible.

\emph{End of the proof.} Replace $T_1$ by a one-parameter subgroup and scale such that $\chi=1$. This is a grading of $H$ with degrees $0$ and $1$. Here $H_0$ contains $S_1$, so $\dim H_0\ge h+l\ge2$. The map $\ad x|_H$ has values in $K\subset H_1$. So it has no component of negative degree. This contradicts Proposition~\ref{grading}(ii).
\end{proof}

\begin{lemma}\label{split}
$K$ is an indecomposable $A$-module if $d>0$.
\end{lemma}
\begin{proof}
Let $K=M_1\oplus M_2$ with $M_1,M_2\ne0$. If $A$ acts on one of the summands through $\CC$, we call this summand $M_2$ and choose the decomposition such that $\dim M_2=1$. By \eqref{eq:JE} with the projections, $J=J_1\oplus J_2$ with $J_i$ acting on $M_i$ only. Write $N_i=M_i^*$, and $h_i,l_i,z_i,\dots$ for the numbers belonging to $N_i$ over $A_i=\CC+J_i$. Then $h=h_1+h_2$ and so on. The letters of $J_2$ act by zero on $N_1$. So by \eqref{eq:extra}
\begin{equation}\label{eq:splitmu}
 \mu=\mu_1+h_2z_1+\mu_2+h_1z_2,\qquad \beta=\sum_{i\ne j}\bigl(\beta_i+h_j\mu_i+\tbinom{h_j}2z_i\bigr).
\end{equation}

\emph{The case $z\ge3$.} By Lemma~\ref{module} $\mu_i\ge z_i+h_i-1$, also if $h_2=0$, $z_2=1$. So $\mu\ge z+h-2+h_2z_1+h_1z_2\ge z+2h-2$. By \eqref{eq:mc} and \eqref{eq:tr} $\mu-z+R(z-1)+l\le2r-3$. With $R=l+d$, $r=h+l+d$ this gives $1+(z-2)l+(z-3)d\le0$, a contradiction.

\emph{The case $z=2$.} Then $N_i$ has one generator, $N_i\cong A_i$. As the map $P\to J$ is onto with a kernel of dimension $d$, $\dim\mathcal S=\dim\mathcal N+rd$ in Lemma~\ref{normalizer}(iii), and with \eqref{eq:extra} we get
\begin{equation}\label{eq:N2}
 \beta+l\mu+d(\mu+l-h-1)+l^2+h\le\dim\mathcal N .
\end{equation}
Let $b_i=\dim\soc A_i$. An element of $\operatorname{Lie}\mathcal N$ has diagonal blocks normalizing $J_1,J_2$. Its off-diagonal blocks $N_i\to N_j$ kill $J_iN_i$ and have values in $\soc N_j$. So as in Lemma~\ref{z1bounds}
\[ \dim\mathcal N=\sum_i\bigl(h_i(h_i+l_i)-c_i+1+h_i+l_i+b_i\bigr),\qquad c_i=h_i(h_i+l_i)-\dim\Der A_i\ge0. \]

Suppose $h_1,h_2\ge1$. Let $\phi_i=\beta_i+\mu_i+\binom{h_i}2-h_i^2+c_i-b_i$. Using $d\ge1$, $\mu_i\ge h_i$ and $h_1l_2+h_2l_1\ge l$, the left side of \eqref{eq:N2} exceeds the right side by at least
\[ \phi_1+\phi_2+2h_1h_2+lh+l^2+l-3 . \]
If $l_i=0$, then $A_i$ has $\mu_i=\binom{h_i+1}2$, $\beta_i=\frac13(h_i^3-h_i)$, $b_i=h_i$, and $\phi_i=\frac13(h_i^3-h_i)-h_i\ge-1$. If $l_i>0$, then $b_i\le h_i+l_i-1$, $\beta_i\ge\mu_i-1$ and $\mu_i\ge\binom{h_i+1}2-l_i$ give $\phi_i\ge-3l_i$. So if $l_1,l_2>0$ the excess is at least $l^2-2l-3+lh+2h_1h_2>0$. If $l_2=0$ it is at least $l^2-2l-4+lh+2h_1h_2$, which is positive unless $h=2$, $l=1$. In this case $A_1=\CC[T]/T^3$, $A_2=\CC[T]/T^2$, and \eqref{eq:N2} reads $7+2d\le8$ after subtracting $2$ from both sides. This is false.

Suppose $h_2=0$, so $N_2=\CC$ with zero action. Write $\mu_1,\beta_1,b_1,c$ for the numbers of $A_1$, $h_1=h$, $l_1=l$. Then \eqref{eq:N2} is
\begin{equation}\label{eq:triv}
 \beta_1+\tbinom h2+l\mu_1+d(\mu_1+l-1)+l^2\le h^2-c+3+l+b_1 .
\end{equation}
Also $d\le\mu-a=\mu_1$ by Corollary~\ref{dbound}. If $h=1$ then $\mu_1=b_1=1$, $\beta_1=0$, so $d=1$ and $l=1$, and $n=7$. If $h\ge3$, then $b_1\le h+l-1$, $\beta_1\ge\mu_1-1$ and $\mu_1\ge\binom{h+1}2-l$ show that the left side minus the right side is at least $(l+1)\mu_1-h+l^2-2l-4$. This is positive, since $\mu_1\ge h$, and $\mu_1\ge\binom{h+1}2-1\geq 5$ if $l=1$. If $h=2$ then $b_1=\beta_1=\mu_1-1$, and the difference is $l\mu_1+d(\mu_1+l-1)+l^2+c-6-l>0$ for $l\ge2$. Let $h=2$, $l=1$. The product $E\otimes E\to J^2=\CC$ is a quadratic form, and $c$ is the dimension of its orbit up to scalars. For rank one $c=1$, $\mu_1=3$, and \eqref{eq:triv} is false. For rank two $c=2$, $\mu_1=2$, and \eqref{eq:triv} leaves only $d=1$. So
\[ N=\CC[x,y]/(x^2,y^2)\oplus\CC,\qquad n=9,\quad r=4, \]
and the letters act as $x,y,xy,0$. This is one fixed action. By Calculation~\ref{calc:split} the group $\mathcal S$ has no open orbit on $H^2(P,K)$, against Lemma~\ref{normalizer}(iii).
\end{proof}

\begin{calculation}\label{calc:split}
For this action $\dim H^2(P,K)=12$ and $\dim\mathcal S=15$. Let $e$ span the dual of the second summand of $N$ and let $1^*$ be the vector dual to $1$ in the basis $1,x,y,xy$ of the first summand. Let $H_0\subset H^2(P,K)$ be the space of classes of cocycles that have values in $\CC e$ on all pairs of the four letters, except that the letters acting by $0$ and by $xy$ may have a value in $\CC1^*\oplus\CC e$. Then $\dim H_0=7$, $H_0$ is invariant under $\operatorname{Lie}\mathcal S$, and the action of $\operatorname{Lie}\mathcal S$ on the five-dimensional quotient has a linear span of dimension $4$. So all orbits in the quotient have dimension at most $4$.
\end{calculation}

\subsection{Center of dimension at least three}
\begin{proposition}\label{rz3}
If $z\ge3$ then $R=0$.
\end{proposition}
\begin{proof}
Let $R>0$. We have $t\le h$: for $d>0$ by Lemmas~\ref{tfaithful} and \ref{split}, and for $d=0$ because $H/K\subset J$, so a torus acting trivially on $J/J^2$ acts trivially on $H/K$ and on $H$. A subtorus of $T$ of dimension at least $t-z+1$ acts on $X$ with one character. So by Lemmas~\ref{module} and \ref{rays}
\begin{equation}\label{eq:rayz}
 \mu\ge h+(z-1)\max(1,t-z+1).
\end{equation}

\emph{Let $d>0$.} Then \eqref{eq:mc} is
\begin{equation}\label{eq:mcd}
 \mu+(z-1)l+(z-2)d\le h+z-1+t,
\end{equation}
so $\mu+(z-1)l\le2h+1$. Let $z\ge4$. If $h=1$ then $\mu\ge z$, a contradiction. If $h\ge2$, then \eqref{eq:quad} and $v_2\le zl$ give $\mu\ge\frac z2(h+1)-\frac z2l$, and $\mu+(z-1)l\ge2(h+1)$, a contradiction. Let $z=3$. From \eqref{eq:rayz} and \eqref{eq:mcd} we get $2l+d\le t$ and $t+2l+d\le6$. So $l=d=1$, $t=3$ and $\mu=h+2$. Now \eqref{eq:quad} gives $\binom h2\le v_2\le3$, and $h\ge t=3$. So $h=3$, $v=3=zl$, and Lemma~\ref{full} gives $9\le i+1\le4$, a contradiction.

\emph{Let $d=0$.} Put $s=\mu-h-z+1\ge0$. The map $P\to J$ is injective, so $1\le R\le l$. By \eqref{eq:mc} $s+l+(z-2)R\le t$, and $t\le h+R-2$. If $t\ge z$, \eqref{eq:rayz} gives $(z-1)(t-z)\le s$, hence $(z-2)(t+R)+l\le z(z-1)$. This also holds if $t<z$, because then $R=l=1$. Inserting the lower bound for $t$ we get
\[ (z-2)\bigl((z-1)R+s\bigr)+(z-1)l\le z(z-1). \]
For $R\ge2$, $l\ge2$ the left side is too large. So $R=1$, $t\le h-1$, and $z-2+l+\frac{z-2}{z-1}s\le z$. Hence $l\le2$, and $s=0$ if $l=2$. By \eqref{eq:quad}
\begin{equation}\label{eq:zq}
 (z-2)\tbinom h2\le hs+v_2,\qquad v_2\le zl .
\end{equation}
If $l=2$, then $h\ge t+1\ge z+1$, and \eqref{eq:zq} gives $z=3$, $h=4$, $v_2=v=6=zl$. Lemma~\ref{full} gives $18\le i+2\le6$, a contradiction. Let $l=1$. Then $J^3=0$, $v_2=v$, $h\ge t+1\ge s+z$, and $(z-2)s\le z-1$. For $z\ge4$ we have $s\le1$, and \eqref{eq:zq} is false for $s=0$, $h\ge z$ and for $s=1$, $h\ge z+1$. Let $z=3$. If $s=0$, then \eqref{eq:zq} gives $h=v=3$, and $9\le i+1\le4$ by Lemma~\ref{full}. If $s=1$, then $h=4$, $v\ge2$, $\mu=7$. The letters in $I$ give $3i$ linear relations, so $3i\le7$ and $i\le2$. But $4\le v^2\le i+1$. If $s=2$, then $t=4$, $\mu=h+4$ and $h\ge5$. By Lemma~\ref{rays} the number $c\ge2$ of groups is two, and each has $\mu_g=h_g+2$. So $v_2\ge\binom{h_1}2+\binom{h_2}2\ge4$, but $v_2\le3$.
\end{proof}

\subsection{Pencils}\label{ss:pencils}
Let $z=2$. The multiplication $W\otimes X\to Y$, where $W=E/I$, $\dim W=w$, is a two-dimensional space of maps $A_x\colon W\to Y$, $x\in X$. The maps have no common kernel and their images span $Y$. Let $q$ be the largest rank of an $A_x$, and
\[ \rho=w-q,\qquad\sigma=u-q . \]
By the theorem of Kronecker \cite[Ch.~XII]{Ga} the pencil is a direct sum of blocks. For a basis $x_0,x_1$ of $X$ these are: $\rho$ \emph{right blocks} $W_0\to Y_0$ with $\dim W_0=\epsilon+1$, $\dim Y_0=\epsilon$, where $A_{x_0},A_{x_1}$ map the basis $e_0,\dots,e_\epsilon$ to $f_0,\dots,f_{\epsilon-1},0$ and to $0,f_0,\dots,f_{\epsilon-1}$; $\sigma$ \emph{left blocks}, which are the transposes of right blocks, with $\dim W_0=\epsilon$, $\dim Y_0=\epsilon+1$; and a \emph{regular part} on which the general $A_x$ is bijective. All indices $\epsilon$ are at least one. Let $\epsilon_+$ and $\epsilon_-$ be the sums of the indices of the right and the left blocks and $\delta$ the size of the regular part. Then
\begin{equation}\label{eq:kron}
 \epsilon_++\epsilon_-+\delta=q,\qquad \rho+\sigma\le q,\qquad \tfrac12\max(w,u)\le q\le\min(w,u).
\end{equation}
The regular part is a direct sum of Jordan blocks. Let $\eta$ be the sum of $\min(m,m')$ over all unordered pairs of different Jordan blocks with the same eigenvalue, $m,m'$ being their sizes. So $0\le\eta\le\binom\delta2$.

\begin{lemma}\label{pencil}
\begin{enumerate}
\item[(i)] The pairs of endomorphisms $(\alpha,\gamma)$ of $W$ and $Y$ with $\gamma A_x=A_x\alpha$ for all $x\in X$ form a space of dimension at most
\[ C_0=(\rho+\sigma)(q+1)-q+2\delta+2\eta\ \le\ q^2-(\rho+\sigma)(q-\rho-\sigma). \]
\item[(ii)] The kernel of $\Lambda^jW\otimes X\to\Lambda^{j-1}W\otimes Y$ has dimension at least $(j+2)\binom\rho j$ for $j\geq1$. For $j=2$ it has dimension at least
\[ k_2=\max\Bigl(2\tbinom\rho2+(\rho-1)_+\epsilon_++\rho\delta+\eta,\ \ 2\tbinom w2-wu+(\sigma+1)(\epsilon_-+\delta)+\eta\Bigr), \]
and for $j=3$ at least $k_3=2\binom\rho3+\binom{(\rho-1)_+}2\epsilon_++\binom\rho2\delta+\rho\eta$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Consider the spaces of homomorphisms between blocks. A homomorphism from a left block of index $\epsilon$ to a pencil $(A_0,A_1)$ is a sequence $p_1,\dots,p_\epsilon$ of vectors in its first space with $A_1p_j=A_0p_{j+1}$, up to the order of the indices. So the dimension is $(\epsilon'-\epsilon+1)_+$ for a left block of index $\epsilon'$, $\epsilon+\epsilon'$ for a right block of index $\epsilon'$, and $m$ for a Jordan block of size $m$. Transposition interchanges left and right and reverses the arrows. There are no homomorphisms from right blocks to left blocks or Jordan blocks, nor from Jordan blocks to left blocks. Between Jordan blocks of sizes $m,m'$ with the same eigenvalue the dimension is $\min(m,m')$. The homomorphisms between left blocks contribute at most $\sigma+(\sigma-1)\epsilon_-$ if $\sigma>0$, those between right blocks at most $\rho+(\rho-1)\epsilon_+$, those from left to right blocks $\rho\epsilon_-+\sigma\epsilon_+$, those between singular blocks and the regular part $(\rho+\sigma)\delta$, and the regular part $\delta+2\eta$. The sum is at most $C_0$. As $\eta\le\binom\delta2$ and $\delta\le q-\rho-\sigma$, $2\delta+2\eta\le\delta(\delta+1)$, which gives the second bound.

(ii) For a right block let $e(\tau)=\sum\tau^je_j$. Then $(A_{x_1}-\tau A_{x_0})e(\tau)=0$. For different right blocks with vectors $e^{(1)},\dots,e^{(j)}$ the element $e^{(1)}(\tau)\wedge\dots\wedge e^{(j)}(\tau)\otimes(x_1-\tau x_0)$ is in the kernel for every $\tau$. So its coefficients with respect to $\tau$ are in the kernel. It is a polynomial of degree $1+\sum\epsilon$, and its coefficients are independent since each coordinate is a monomial in $\tau$ and all degrees occur. This gives $2+\sum\epsilon\ge j+2$ elements. Different sets of blocks give independent elements. This proves the first statement, and summing $2+\sum\epsilon$ over the sets of $j$ right blocks gives the first two terms in $k_2,k_3$. A Jordan block of size $m$ and eigenvalue $\tau_0$ has a vector $e(\tau)$ with the same property modulo $(\tau-\tau_0)^m$. Together with $j-1$ right blocks it gives $m$ elements, the first $m$ coefficients at $\tau_0$. Two Jordan blocks with the same eigenvalue and $j-2$ right blocks give $\min(m,m')$ elements. Different sets of blocks give elements in different summands of $\Lambda^jW\otimes X$. This gives $k_3$ and the first bound in $k_2$. For the second bound we estimate the cokernel of $\Lambda^2W\otimes X\to W\otimes Y$ from below by the cokernel of the same map for the sum of the left and the regular blocks. There $\dim W=\epsilon_-+\delta=:m$, $\dim Y=m+\sigma$, and the cokernel has dimension at least $m(m+\sigma)-2\binom m2+\eta=(\sigma+1)m+\eta$.
\end{proof}

\begin{lemma}\label{chains}
Let $z=2$ and let $k_2',k_3'$ be lower bounds for the kernels in Lemma~\ref{pencil}(ii) for $j=2,3$. Put
\[ M=\Bigl(wu-2\tbinom w2+k_2'\Bigr)_+,\quad F=\Bigl(\tbinom w2u-2\tbinom w3+k_3'\Bigr)_+,\quad k_2''=k_2'+i(2w-u)+2\tbinom i2 . \]
Then $\mu\ge a+M-v_2$, and
\[ \beta\ge\max\bigl(\mu-2,\ \max(k_2'',\,h(h-1-u)+v)+F+iM-hv\bigr). \]
Moreover $v_2\le v$, and $v_2\le v-1$ if $J^3\ne0$.
\end{lemma}
\begin{proof}
For a letter $e\in I$ and $p\in E$ the boundary of $e\wedge p\otimes x$ is $e\otimes px$ up to sign. So the cokernel of $\Lambda^2E\otimes X\to E\otimes Y$ is that of $\Lambda^2W\otimes X\to W\otimes Y$, of dimension at least $M$. The image in $E\otimes Y$ of the cycles in $E\otimes JN$ is the kernel of $E\otimes Y\to J^2N/J^3N$, because $E\cdot J^2N=J^3N$. So it has codimension $v_2$, and the boundaries map to zero in the cokernel. So there are $M-v_2$ classes in $H_1$ with representatives in $E\otimes JN$, and $a$ further ones with independent classes in $E\otimes X$. This gives the bound for $\mu$.

For $\beta$, the boundaries of $\Lambda^2E\otimes N$ lie in the kernel of $E\otimes JN\to J^2N$, and their projection to $E\otimes Y$ has codimension at least $M'$, the true dimension of the cokernel. So there are at least $2\binom h2+\binom h2(u+v)-h(u+v)+\max(v,M')$ dimensions of cycles in $\Lambda^2E\otimes N$. The boundaries of $\Lambda^3E\otimes N$ lie in $\Lambda^2E\otimes JN$. Their projection to $\Lambda^2E\otimes Y$ has codimension at least $F+iM$: for zero or one factor in $I$ the cokernel is that for $W$ in degree three, and $I$ tensor that in degree two. And $2\binom h2-hu+M'$ is the dimension of the kernel of $\Lambda^2E\otimes X\to E\otimes Y$, which is at least $k_2''$, by sorting according to the number of factors in $I$. Finally $\beta\ge\mu-2$ since the kernel of a surjection of a free module of rank $\mu$ onto the module of relations has rank $\mu-2$. The last statement is clear since $v=\sum_{j\geq2}\dim J^jN/J^{j+1}N$.
\end{proof}

\begin{lemma}\label{normbound}
Let $z=2$. Then $\dim\mathcal N\le C_0+\min\bigl(uv,\,w(i+l)\bigr)+2\dim N$.
\end{lemma}
\begin{proof}
An element $k\in\operatorname{Lie}\mathcal N$ acts on $X,Y,W$. The images of two lifts of a basis of $X$ cost at most $2\dim N$. Suppose $k$ kills these lifts. Then it acts on $W$ and $Y$ by a pair as in Lemma~\ref{pencil}(i). Suppose that this pair is zero too. Then $k(JN)\subset J^2N$ and $[k,p]\in I+J^2$ for lifts $p$ of $W$. Since $IJN\subset J^3N$, $N$ is generated by the two lifts under the letters in $W$. So $k$ is determined by the $[k,p]$, $p\in W$. This is the bound $w(i+l)$. On the other hand let $k$ vanish on lifts of $Y$. We show $k(JN)\subset J^jN$ for all $j$ by induction. This holds for $j=2$. If it holds for $j$ and $p\in J$, then $[k,p]$ maps the two lifts of $X$ into $k(JN)\subset J^jN$. As $[k,p]\in J$ commutes with $A$, it maps $N$ into $J^jN$ and $JN$ into $J^{j+1}N$. So $k(J^2N)\subset J\,k(JN)+[k,J]JN\subset J^{j+1}N$, and $k(JN)\subset J^{j+1}N$ because $k$ vanishes on lifts of $Y$. So $k=0$. This is the bound $uv$.
\end{proof}

\subsection{Center of dimension two}
Let $z=2$, $R>0$. As in the proof of Proposition~\ref{rz3}, $T$ acts on $E$ with finite kernel, $t\le h$, and $t\le r-2$. Moreover
\begin{equation}\label{eq:tq}
 t\le q+1 .
\end{equation}
To see this let $T'$ be a subtorus of dimension at least $t-1$ with one character $\alpha$ on $X$. Let $T''\subset T'$ be a connected subgroup acting trivially on $W$. The letters in $I$ act by zero on $\bigoplus J^jN/J^{j+1}N$, so $T''$ acts on this space by $\alpha$, hence on $N$ by scalars, and trivially on $J$. So $T''=1$ and the characters of $T'$ on $W$ have rank at least $t-1$. The pencil is the direct sum of the parts $W_\chi\to Y_{\chi+\alpha}$ for the characters $\chi$ of $T'$ on $W$, and each part contributes at least one to the rank $q$. So $t-1\le q$.

By \eqref{eq:mc} (see \eqref{eq:mcd}), and by Lemmas~\ref{module} and \ref{rays} for $T'$,
\begin{equation}\label{eq:mu2}
 \mu+l\le h+1+t,\qquad \mu\ge h+\max(1,t-1).
\end{equation}
So $l\le2$. We also have $v\le l$ if $q=u$: then $JN=J\tilde x+J^2N$ for a lift $\tilde x$ of a general $x\in X$, so $JN=J\tilde x$ and $J^2N=J^2\tilde x$. Finally, Lemma~\ref{normalizer} gives
\begin{equation}\label{eq:up}
\begin{aligned}
 \beta&\le\dim\mathcal N-R\mu-R(R-1)-(h+l)-r(l-R)&&(d=0),\\
 \beta&\le\dim\mathcal N+rd-R\mu-R(R-1)-(h+l)&&(d>0).
\end{aligned}
\end{equation}
For $d=0$ this is part (i), for $d>0$ it is \eqref{eq:N2}.

\begin{calculation}\label{calc:redundant}
All integers $(h,i,l,R,d,v,u,q,\mu)$ with $2\le h\le87$, $n=h+R+2+u+v\ge8$ are listed that satisfy: $l\in\{1,2\}$; $v\le2l$; $i+l\le2v$; $i\ge3l$ if $v=2l$, $i\ge2$ if $(l,v)=(2,3)$ (Lemma~\ref{full}); \eqref{eq:kron}; $v\le l$ if $q=u$; $1\le R\le l$ if $d=0$; $R=l+d$, $d\le\mu-a$ if $d>0$; $\mu\ge\max(h+1,a,a+M-v)$; $\mu+l\le h+1+\min(h,q+1,r-2)$; and \eqref{eq:up}, where $\beta$ is replaced by its lower bound in Lemma~\ref{chains} and $\dim\mathcal N$ by its upper bound in Lemmas~\ref{pencil}(i) and \ref{normbound}. Here $k_2'=4\binom\rho2$, $k_3'=5\binom\rho3$. There are $85$ solutions with $d=0$ and $54$ with $d>0$, and all have $h\le6$.
\end{calculation}
The restriction $h\ge2$ is no loss: if $h=1$, then $\mu\geq2$, $t\le1$ and \eqref{eq:mu2} give $l=1$, so $d>0$ as $r\ge3$, but an indecomposable module over $\CC[T]/T^m$ has $z=1$. The restriction $h\le87$ is no loss either. Let $h\ge88$. Since $i\le2v-l\le6$, $w\ge82$. Put $\rho=\xi w$, $0\le\xi\le\frac12$. As $u\ge q=w-\rho$,
\[ F\ge w^3\bigl(\tfrac16-\tfrac\xi2+\tfrac56\xi^3\bigr)+w^2\bigl(\tfrac12+\tfrac\xi2-\tfrac52\xi^2\bigr)+w\bigl(\tfrac53\xi-\tfrac23\bigr)\ge\tfrac{w^3}{60}-\tfrac{2w}3 . \]
The minimum of the first bracket is $\frac16-\frac1{3\sqrt5}>\frac1{60}$, and the second bracket is positive. On the other hand $\dim\mathcal N\le h^2+uv+2(2+u+v)\le h^2+12h+12$, and the terms subtracted in \eqref{eq:up} are at least $2h$ (use $\mu\ge h+1$). So $F\le\beta+hv\le h^2+14h+12$ with $h\le w+6$. This is false for $w\ge82$.

\subsection{Class at least five}
We show that in the remaining cases the class is four.
\begin{lemma}\label{cube}
Let $z=l=2$ and $J^3\ne0$. Then there are letters $x,y_1,\dots,y_{h-1}$ whose images in $E$ are a basis, with
\[ J^2=\ang{x^2,x^3},\quad x^4=0,\quad xy_j=0,\quad y_jy_k=c_{jk}x^3 . \]
\begin{enumerate}
\item[(i)] Let $v=2$. If $c=(c_{jk})\neq0$ then $\mu\ge(h-1)(u-h+2)+1+\binom{h-u+2}2$. If $c=0$ then $\mu\ge(h-1)(u-h+2)+\max(2,\,1+\binom{h-u+1}2)$. In particular $\mu\ge2h$ if $u=h$. Moreover
\[ \beta\ge\tfrac12h(h-3)(u+4)+u+2+\mu-2\tbinom h3-(h-1)(h-2)-\begin{cases}h-1&(c\ne0)\\0&(c=0).\end{cases} \]
\item[(ii)] If $v=2$, $u=h-1$ and $\mu=h+1$, then $\dim\mathcal N\le2h+7$ and $\beta\ge\binom{h+1}3$.
\item[(iii)] If $v=3$, $h=3$ and $i=2$, then $\mu=6$.
\item[(iv)] If $v=2$ and $c=0$, then $\dim\mathcal N\le u^2+u+h+8$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $J^3\ne0$ and $l=2$, $J^3$ is a line and $J^4=0$. The symmetric trilinear form on $E$ with values in $J^3$ is not zero, so there is a letter $x$ with $x^3\ne0$. Then $x^2,x^3$ is a basis of $J^2$. From any other letter we can subtract multiples of $x$ and $x^2$ so that its product with $x$ vanishes. Then $x y_jy_k=0$, and so $y_jy_k\in\CC x^3$.

(i) We have $J^2N=x^2N$. As $v=2$, $x^2$ has rank two and $x^3$ rank one on $N$. Choose lifts $t,f$ of a basis of $X$ with $x^3t=:s_0\ne0$ and $x^2f=0$. This is possible by changing $f$ by multiples of $t$ and $xt$. Let $G$ be the span of $s_0,xf,y_jt,y_jf$. Then $xG=0$, and $JN=\ang{xt,x^2t}\oplus G$, $\dim G=u$. The $y_j$ kill $xN$, and $y_jy_kt=c_{jk}s_0$, $y_jy_kf=0$. So $y_jG\subset\CC s_0$.

We count boundaries in $E\otimes N$. Those of $\Lambda^2E\otimes\ang{xt,x^2t}$ span $\ang{y_j}\otimes\ang{x^2t,s_0}$, of dimension $2(h-1)$. Those of $\Lambda^2E\otimes G$ lie in $E\otimes s_0$, and add at most $x\otimes s_0$, which occurs only if $c\ne0$. The remaining ones come from $\Lambda^2E\otimes\ang{t,f}$, of dimension $h(h-1)$. Consider $\varphi\colon E\to G/\CC s_0$, $p\mapsto pf$. If $c\ne0$, the image of $\varphi$ is killed by the functionals $y_j$ on $G/\CC s_0$, which are not all zero as $c\ne0$. So $\dim\ker\varphi\ge h-(u-2)$, otherwise $\dim\ker\varphi\ge h-(u-1)$. For $p,p'\in\ker\varphi$ the boundary of $p\wedge p'\otimes f$ lies in $E\otimes s_0$, which is contained in the span of the previous boundaries and $x\otimes s_0$. So the rank of $\Lambda^2E\otimes N\to E\otimes N$ is at most
\[ 2(h-1)+1+h(h-1)-\tbinom{\dim\ker\varphi}2, \]
and at most $2(h-1)+h(h-1)$ if $c=0$. The rank of $E\otimes N\to N$ is $u+2$ and $\dim N=u+4$. This gives the bounds for $\mu=h(u+4)-(u+2)-\rk$. For $u=h$ they are $2h$ in both cases.

Similarly, the boundaries of $\Lambda^3E\otimes N$ have dimension at most $2\binom h3$ for $\ang{t,f}$, $2\binom{h-1}2$ for $\ang{xt,x^2t}$, and, as $y_jG\subset\CC s_0$, those of $\Lambda^3E\otimes G$ add at most $x\wedge y_j\otimes s_0$ and only if $c\ne0$. With $\beta=\binom h2(u+4)-\bigl(h(u+4)-(u+2)-\mu\bigr)-\rk$ this is the bound for $\beta$.

(ii) By (i) $c=0$, and the bound for $\beta$ is $\binom{h+1}3$. The number $\mu=h+1$ means that the rank of $\Lambda^2E\otimes N\to E\otimes N$ is $2(h-1)+h(h-1)$. So $\Lambda^2E\otimes\ang{t,f}$ maps injectively to the quotient of $E\otimes N$ by $\ang{y_j}\otimes\ang{x^2t,s_0}$. The boundaries have no component in $x\otimes x^2t$. So modulo $E\otimes\ang{x^2t,s_0}$ the kernel of this map has dimension at most one, and its elements have boundaries with a nonzero component in $x\otimes s_0$. Since $\dim\ker\varphi\ge2$, it follows that $\dim\ker\varphi=2$, and the kernel is spanned by $p\wedge p'\otimes f$ for a basis $p,p'$ of $\ker\varphi$. The $x\otimes s_0$-component is not zero. So we may choose $p\in x+\ang{y_j}$, $p'\in\ang{y_j}$, and then $p'f\ne0$. After scaling $p'f=s_0$, and after subtracting a multiple of $p'$ from $p$ we have $pf=0$. We replace $x$ by $p$, which changes neither $x^2,x^3$ nor the relations since $c=0$, and put $y_1=p'$. Now consider the pencil $\ang{y_1,\dots,y_{h-1}}\otimes\ang{t,f}\to G/\CC s_0$. The map given by $f$ has kernel $\CC y_1$, so it is surjective, as $\dim G/\CC s_0=h-2$. So there are no left blocks and one right block. As $\Lambda^2\ang{y_j}$ contains no $x$, the kernel in degree two is zero, and $\delta=0$ by Lemma~\ref{pencil}(ii). So the pencil is a single right block of index $h-2$. We can choose the $y_j$ and elements $g_1=s_0,g_2,\dots,g_{h-1}$ of $G$ with
\[ y_jf=g_j,\qquad y_jt=g_{j+1}\ (j<h-1),\qquad y_{h-1}t=0. \]
For $y_jt$ this holds at first modulo $s_0$, and then exactly after subtracting multiples of $x^3$ from the $y_j$. So $N$ is determined up to isomorphism, with basis $t,f,xt,x^2t,g_1,\dots,g_{h-1}$.

Let $k\in\operatorname{Lie}\mathcal N$. The image $kt$ has $h+3$ parameters, and $kf\in\ker x^2$, since $[k,x^2]\in J^2$ kills $f$. This has dimension $h+1$. Write $[k,x]=\alpha x+\sum\nu_jy_j+\gamma x^2+\theta x^3$. The equation $[k,x]f=-xkf\in\CC s_0$ gives $\nu_j=0$ for $j\ge2$ and determines $\nu_1$ by $kf$. So there are three more parameters. These data determine $k$ on $t,f,xt,x^2t,g_1$. Suppose that they vanish. Then $x[k,y_j]=0$, so $[k,y_j]=\sum_ka_{jk}y_k+b_jx^3$. Hence $kg_j=[k,y_j]f=\sum_ka_{jk}g_k$ and $kg_{j+1}=[k,y_j]t=\sum_{k}a_{jk}g_{k+1}+b_jg_1$, where $g_h=0$. Let $\nu$ be the nilpotent map $g_j\mapsto g_{j+1}$ on $G$. Then $k\nu-\nu k$ is the map $g_j\mapsto b_jg_1$, which we call $B$. Taking traces with $\nu^m$ gives $0=\tr(B\nu^m)=b_{m+1}$ for $m=0,\dots,h-2$. So $B=0$, $k$ commutes with $\nu$ on $G$, and $kg_1=0$ gives $k=0$ on $G$. Altogether $\dim\mathcal N\le(h+3)+(h+1)+3$.

(iii) Here $w=1$ and $u\le2w=2$. Since $v=3$, $x^2N$ has dimension three, and $N$ is generated by two elements $t,f$ under $x$, with basis $t,xt,x^2t,x^3t,f,xf,x^2f$. The $y_j$ commute with $x$ and $xy_j=0$. So they kill $xN$ and have values in $\ker x=\ang{x^3t,x^2f}$. The boundaries in $E\otimes N$ of $x\wedge y_j\otimes N$ have dimension $10$: for $xt,x^2t,xf$ and $t,f$ they are, up to sign, $y_j\otimes x^2t$, $y_j\otimes x^3t$, $y_j\otimes x^2f$, and $y_j\otimes xt$, $y_j\otimes xf$ modulo $x\otimes\ker x$. The boundaries of $y_1\wedge y_2\otimes N$ lie in $\ang{y_1,y_2}\otimes\ker x$, hence in their span. So $\mu=21-5-10=6$.

(iv) We use the notation of (i). As $c=0$, all letters kill $G$. The space $G$ is the intersection of $JN$ with $\soc N$. So $G$ is invariant under $\operatorname{Lie}\mathcal N$. Let $k\in\operatorname{Lie}\mathcal N$. The vector $kt$ has $u+4$ parameters. As $[k,x^2]\in J^2$ kills $f$, $kf$ lies in $\ker x^2$, of dimension $u+2$. The element $[k,x]\in J$ has $h+2$ parameters. These data determine $k$ on $t$, $f$, $xt$, $x^2t$ and $s_0=x^3t$. On the rest of $G$ there are at most $(u-1)u$ further parameters.
\end{proof}

\begin{proposition}\label{r2}
Let $R>0$. Then $z=2$, $J^3=0$, and the numbers of $\g$ are among those of Calculation~\ref{calc:redundant}.
\end{proposition}
\begin{proof}
Only $J^3=0$ has to be proved. If $J^3\ne0$ then $l=2$, $v\ge2$ and $\mu\ge a+M-v+1$ by Lemma~\ref{chains}. These solutions, with $v=2$, were compared with the two alternatives of Lemma~\ref{cube}(i).
\begin{calculation}\label{calc:five}
The solutions in Calculation~\ref{calc:redundant} with $l=2$, $v\ge2$, $\mu\ge a+M-v+1$ have $v=2$, or $h=3$, $i=2$, $v=3$, $u=2$, $\mu=4$. Those with $v=2$ that satisfy Lemma~\ref{cube}(i), for $c\neq0$ or for $c=0$, and \eqref{eq:up} have $d=0$, $u=h-1$ and $\mu=h+1$, with $h\le4$.
\end{calculation}
The case $v=3$ is excluded by Lemma~\ref{cube}(iii). In the others, \eqref{eq:up} and Lemma~\ref{cube}(ii) give
\[ \tbinom{h+1}3+R(h+1)+R(R-1)+(h+2)+(h+R)(2-R)\le2h+7 . \]
For $R=1$ this is $\binom{h+1}3+h\le3$, and for $R=2$ it is $\binom{h+1}3+h\le1$. As $h\ge2$, and $h\geq3$ for $R=1$ because $t\le r-2$ in \eqref{eq:mu2}, both are false.
\end{proof}
The cases with $z=2$ and class four, for all values of $R$, are treated in Section~\ref{sec:four}.
\section{As many letters as generators of the radical}\label{sec:minimal}

In this section $\g$ is a rigid algebra of dimension $n\ge8$ with $K=\g'$ abelian and $R=0$. By Lemma~\ref{normalizer}(ii) the map $P\to J$ is injective, so $d=0$, and $P\to E=J/J^2$ is bijective. We identify $P$ with its image in $J$, and $r=h$. We have $l\ge1$, $b\ge2$, $r\ge3$, $z\ge2$. Put
\[ m=r-1,\qquad s=\mu-z-m,\qquad \kappa=\mu-a=s+u-(z-1)(r-1). \]
Here $s\ge0$ by Lemma~\ref{module}, and $\kappa\ge0$ is the number of relations of $N$ in a minimal system beyond those with independent linear parts.

Let $H$ be a general hyperplane ideal and $S=H/K=\ker\lambda_S\subset P$, $\lambda_S\in P^*$. Let $x$ be a letter outside $S$ and $T$ a maximal torus of $\Aut H$ that preserves $K$ (Lemma~\ref{torus}), $t=\dim T$. So $T$ acts on $S$, $K$ and $N$. Put
\[ e=\dim K/H',\quad j=\dim K/(H'+JK),\quad z_S=\dim N/SN\ge z,\quad \tau=\max(0,s+l-m). \]
Let $\nu$ be the least order of a nonzero element of the kernel of $\Sym P\to A$, and $a_2=\dim J^2/J^3$. Since $P\cong J/J^2$, $\nu\ge2$.

\subsection{The torus and the hyperplane}
\begin{lemma}\label{m1}
\begin{enumerate}
\item[(i)] $s+l\le t\le m+e-1$.
\item[(ii)] Let $T_0$ be the connected kernel of the action of $T$ on $S$. It has at least $\dim T_0+1$ different characters on $N/SN$, and the trivial character is one of them. So $t\le m+z_S-1$ and $z_S\ge\tau+1$.
\item[(iii)] $\nu\le3$, $l\ge(\nu-2)\binom{r+1}2$, $x^\nu\in SA$, $z_S\le\nu z$, $j\le m$ and $j\le e\le\nu j$.
\item[(iv)] $z_S+(m-1)(\tau+1)\le\nu(m+s)$.
\item[(v)] $b\ge\binom r2-\binom{r-j}2$.
\item[(vi)] $z_S\le z+(\nu-1)\lfloor u/r\rfloor$. If $z_S>z$, then there is $\theta\in X^*$, $\theta\neq0$, such that $\lambda_S\otimes\theta\in P^*\otimes X^*$ vanishes on the kernel of $P\otimes X\to Y$. If $i>0$ then $z_S=z$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) By Lemma~\ref{insertion}(iii) $\dim\Der\g-n\ge\mu-z+l=s+m+l$, and by Lemma~\ref{marked} it is at most $m+t$. The second inequality is Corollary~\ref{strict}, which applies since $z\ge2$ and $H/C_H(K)=S$ has dimension $m\ge2$.

(ii) Since $K/JK=K/[\g,K]$ is spanned by brackets of letters and is not zero, and since $r\ge3$, the brackets of lifts of a general $S$ do not all lie in $JK$. Choose $T_0$-invariant lifts of $S$. So the trivial character occurs on $K/JK$ and on $N$. The module $N$ is generated over $S$ by weight vectors lifting a basis of $N/SN$, and $T_0$ acts trivially on $S$. So $N$ and $N/SN$ have the same characters. A subtorus acting trivially on $S$ and $N$ acts trivially on $H$. So the characters span a space of rank $\dim T_0$, and there are at least $\dim T_0+1$ of them. Finally $\dim T_0\ge t-m\geq s+l-m$.

(iii) All products of fewer than $\nu$ letters are as in the polynomial ring. So $l\ge\sum_{2\le c<\nu}\binom{r+c-1}c\ge(\nu-2)\binom{r+1}2$. Let $f=f_\nu+\cdots$ be a relation of order $\nu$. Modulo $S$ it becomes $f_\nu(\lambda_S)x^\nu+\cdots$ up to normalization, and $f_\nu(\lambda_S)\ne0$ for general $S$. As $x$ is nilpotent, $x^\nu\in SA$. Hence $N/SN$ is generated by $z$ elements over $\CC[x]/(x^\nu)$, and $z_S\le\nu z$. The space $H'$ contains $SK$ and is an ideal of $\g$, so $K/H'$ is also a module over $\CC[x]/(x^\nu)$, and it has $j$ minimal generators. So $j\le e\le\nu j$. As $K$ is spanned by $H'$, $JK$ and the brackets $[x,S]$, $j\le m$. Now (i) gives $(\nu-2)\binom{r+1}2\le l\le(\nu+1)m-1$. Since $\binom{r+1}2\ge3(r-1)$, this implies $\nu\le3$.

(iv) The module $N$ over $S$ is the sum of at least $\tau+1$ nonzero submodules, the weight spaces of $T_0$. By Lemma~\ref{module} for each of them, $\dim H_1(S;N)\ge z_S+(m-1)(\tau+1)$. The Koszul complexes of $S$ and $P$ give an exact sequence
\[ H_1(S;N)\xrightarrow{x}H_1(S;N)\to H_1(P;N)\to N/SN\xrightarrow{x}N/SN . \]
The kernel of the last map has the dimension of its cokernel, which is $z$. So the cokernel of the first map has dimension $\mu-z=m+s$. As $S$ acts on $H_1(S;N)$ by zero, $x^\nu\in SA$ acts by zero. So $\dim H_1(S;N)\le\nu(m+s)$.

(v) Let $\mathcal F=(K/JK)^*\subset\Lambda^2P^*$, $\dim\mathcal F=b$. The forms in $\mathcal F$ that vanish on $S$ are the annihilator of $H'+JK$, so they form a space $\lambda\wedge L_\lambda$ with $\lambda=\lambda_S$, $L_\lambda\subset P^*/\CC\lambda$, $\dim L_\lambda=j$. Take a general basis $\lambda_1,\dots,\lambda_r$ of $P^*$ and divide $P^*$ successively by $\lambda_1,\lambda_2,\dots$. In the $c$-th step the image of $\mathcal F$ loses at least the image of $\lambda_c\wedge L_{\lambda_c}$. For fixed $\lambda_c$ and general $\lambda_1,\dots,\lambda_{c-1}$ this has dimension $\min(j,r-c)$. The sum of these numbers is $\binom r2-\binom{r-j}2$.

(vi) The number of Jordan blocks of $x$ on $N/SN$ of size at least two is $\dim JN/(SN+J^2N)$. This is the dimension of the space of all $\theta\in X^*$ for which $\lambda_S\otimes\theta$ belongs to $Y^*\subset P^*\otimes X^*$. For $r$ independent general $\lambda_S$ these subspaces of $Y^*$ are independent. So the number is at most $\lfloor u/r\rfloor$. Each block has size at most $\nu$. If $z_S>z$ there is at least one. If $i>0$ then $Y^*\subset W^*\otimes X^*$ with a proper subspace $W^*\subset P^*$, which does not contain a general $\lambda_S$.
\end{proof}

\begin{lemma}\label{m2}
Let $z_S=z$, and let $q$ be the rank of the map $P\to Y$, $p\mapsto p\xi$, for general $\xi\in X$. Then $t\le q+z-1$. If $z=2$, then $t-1$ is at most the number of blocks of the pencil $S/(S\cap I)\otimes X\to Y$, and this number is at most
\begin{equation}\label{eq:vis}
\begin{cases}
\rho+\sigma+\delta & \text{if } i>0,\\
\sigma+1+(\delta-1)_+ &\text{if } i=0,\ \rho=0,\\
\sigma+\delta+\epsilon_+ &\text{if } i=0,\ \rho=1,\\
\rho-1+\sigma+\delta&\text{if } i=0,\ \rho\ge2,
\end{cases}
\end{equation}
where $\rho,\sigma,\delta,\epsilon_+$ are the numbers of Section~\ref{ss:pencils} for the pencil $W\otimes X\to Y$.
\end{lemma}
\begin{proof}
We have $SN=JN$, and by commutativity $S^cN=J^cN$ for all $c$. So $T$ acts on $N/SN=X$ and on all layers $J^cN/J^{c+1}N$. Let $T'\subset T$ be a subtorus of dimension at least $t-z+1$ with one character $\alpha$ on $X$, and $T''\subset T'$ a connected subgroup that acts trivially on $S/(S\cap I)$. The letters in $I$ act by zero on all layers. So $T''$ acts by $\alpha$ on all layers, hence on $N$, and then trivially on $S$. By Lemma~\ref{m1}(ii) $\alpha$ is trivial on $T''$, so $T''=1$. So there are at least $t-z+1$ different characters $\chi$ of $T'$ on $S/(S\cap I)$. The weight space of $\chi$ is mapped by $X$ to the weight space of $\chi+\alpha$ in $Y$, and not to zero. So for general $\xi$ each $\chi$ contributes at least one to the rank. This proves $t-z+1\le q$. For $z=2$ the restricted pencil is the direct sum of at least $t-1$ nonzero pencils, and each contains at least one block.

We count the blocks of the restricted pencil. It has no common kernel and its images span $Y$, since $SN=JN$. If $i>0$, then $S\to W$ is onto, and there are $\rho+\sigma$ singular and at most $\delta$ regular blocks. Let $i=0$, so $S$ is a general hyperplane of $W$. For a pencil the number of regular blocks at a parameter $\xi\in\PP(X)$ is the dimension of the kernel at $\xi$ minus the number of right blocks. Let $\rho=0$. The restriction has no right block, $\sigma+1$ left blocks, and at each of the finitely many $\xi$ with a kernel the dimension of the kernel drops by one. So there are at most $(\delta-1)_+$ regular blocks. Let $\rho\ge1$. The restriction has $\rho-1$ right and $\sigma$ left blocks. The number of regular blocks at $\xi$ stays the same unless $S$ contains the whole kernel at $\xi$, and then it increases by one. This does not happen at the finitely many parameters of the regular part. At other $\xi$ the kernel has dimension $\rho$ and is spanned by values of polynomial vectors. For $\rho\ge2$ no kernel in this one-parameter family is contained in a general $S$. For $\rho=1$ the kernel is spanned by a vector $e(\xi)$ whose coordinates are forms of degree $\epsilon_+$, and $\lambda_S(e(\xi))=0$ has at most $\epsilon_+$ solutions.
\end{proof}

\subsection{Quadratic forms}\label{ss:quadrics}
We regard $Y^*$ as a subspace of $P^*\otimes X^*$. Put
\[ \mathcal Q=(P^*\otimes Y^*)\cap(\Sym^2P^*\otimes X^*),\qquad \mathcal B=(J^2/J^3)^*\subset\Sym^2P^*,\qquad V_2=J^2N/J^3N . \]
So $\mathcal Q$ is the dual of the cokernel of $\Lambda^2P\otimes X\to P\otimes Y$. By evaluation of products of two letters on $X$, $V_2^*\subset\mathcal Q$ and $V_2^*\subset\mathcal B\otimes X^*$. If $\lambda\otimes\theta\in Y^*$, then $\lambda^2\otimes\theta\in\mathcal Q$. If $L\subset P^*$ and $L\otimes\theta\subset Y^*$, then $\Sym^2L\otimes\theta\subset\mathcal Q$.

\begin{lemma}\label{m3}
\begin{enumerate}
\item[(i)] $ru-z\binom r2\le\dim\mathcal Q\le\kappa+v_2$. In particular $\mathcal Q=V_2^*$ if $\kappa=0$.
\item[(ii)] $(z-2)\binom r2\le rs+v_2$.
\item[(iii)] If $z_S>z$ then $\kappa+v_2\ge\binom{r+1}2$.
\item[(iv)] $v_2\le\frac{zl-v}{z-1}+z\binom{u-q+1}2$, and $v_2\leq v-1$ if $J^3\ne0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The first inequality compares dimensions. The second one is the bound $\mu\ge a+\dim\mathcal Q-v_2$, whose proof in Lemma~\ref{chains} is valid for all $z$.

(ii) Insert $u=(z-1)m-s+\kappa$ in $ru-z\binom r2\le\kappa+v_2$.

(iii) By Lemma~\ref{m1}(vi) for general $\lambda_S$ there is $\theta\ne0$ with $\lambda_S^2\otimes\theta\in\mathcal Q$. Choose a basis of $X$. For a dense set of $\lambda_S$ one and the same coordinate of $\theta$ is not zero. So the corresponding projection $\mathcal Q\to\Sym^2P^*$ has an image containing $\lambda_S^2$ for a dense set of $\lambda_S$. So it is onto.

(iv) Let $\xi_0\in X$ be general. For $\Phi\in V_2^*$ and $\xi\in X$ let $\Phi_\xi\in\mathcal B$ be the form $(p,p')\mapsto\Phi(pp'\xi)$. The map $\Phi\mapsto\Phi_{\xi_0}$ has rank at most $a_2$. Let $\Phi_{\xi_0}=0$. If $p'\xi=p_0\xi_0$ in $Y$, then $\Phi_\xi(p,p')=\Phi_{\xi_0}(p,p_0)=0$. So each $\Phi_\xi$ is a symmetric form on a quotient of $P$ that embeds in the quotient of $Y$ by $P\xi_0$, of dimension $u-q$. So $v_2\le a_2+(z-1)\binom{u-q+1}2$. Moreover $v-v_2=\dim J^3N\le z(l-a_2)$. Eliminate $a_2$. If $J^3\ne0$ then $J^3N\ne0$.
\end{proof}

\begin{lemma}\label{m4}
Let $\kappa=0$.
\begin{enumerate}
\item[(i)] If $a_2=1$ then $b\ge u$.
\item[(ii)] $a_2=2$ and $v_2>z$ is impossible.
\item[(iii)] If $z=3$, $J^3=0$, $l=2$ and $v=3$, then $b\ge u$.
\end{enumerate}
\end{lemma}
\begin{proof}
We have $\mathcal Q=V_2^*\subset\mathcal B\otimes X^*$. So $\lambda\otimes\theta\in Y^*$, $\theta\ne0$, implies $\lambda^2\in\mathcal B$.

(i) Let $B$ span $\mathcal B$ and $p\in P$ with $B(p,p)\ne0$. Then $J^2=\CC p^2+J^3$. By induction $J^c=\CC p^c+J^{c+1}$ for $c\ge2$, because $p'p^c=(p'p)p^{c-1}$. So $p^2,\dots,p^{l+1}$ is a basis of $J^2$, $p^{l+2}=0$ and $J^3=pJ^2$. From every letter we can subtract a multiple of $p$ such that the product of the difference $p'$ with $p$ is in $J^3$. Then $p'p=cp$ with $c\in J^2$. Put $D=p'-c$. Then $Dp=0$, so $DJ^2=0$. For $p''\in P$ the element $Dp''\in J^2$ is killed by $p$. So $Dp''=\lambda(p'')p^{l+1}$ with $\lambda\in P^*$, $\lambda(p)=0$. Suppose $\lambda\ne0$. Since $DJ^2=0$, $D$ induces a map $Y\to N$, $p''\xi\mapsto\lambda(p'')p^{l+1}\xi$. Composing it with a linear function on $N$ that does not vanish on $p^{l+1}N$ we get $\lambda\otimes\theta\in Y^*$ with $\theta\ne0$. So $\lambda^2\in\CC B$, which contradicts $\lambda(p)=0\ne B(p,p)$. Hence $DJ=0$. So on $JK$ every letter acts as a polynomial in $p$ without constant term. So the kernel of $p$ on $JK$ is contained in $Z(\g)$, and $p\,JK=J^2K=p^2K$ has dimension $\rk p^2=\dim p^2N=\dim J^2N=v$. So $z+u+v-b=\dim JK\le z+v$.

(ii) Let $0\ne B\in\mathcal B$. Since $v_2>z=\dim(\mathcal B/\CC B)\otimes X^*$, there is $\theta\ne0$ with $B\otimes\theta\in V_2^*=\mathcal Q$. So $\lambda\otimes\theta\in Y^*$ for all $\lambda$ in the row space $L=\{B(p,\cdot)\}$ of $B$, and $\Sym^2L\subset\mathcal B$. So $\dim L=1$. Thus all elements of $\mathcal B$ are squares. But the sum of two independent squares has rank two.

(iii) Now $v_2=v=3$, $a_2=l=2$, and $\mathcal Q=V_2^*$ has dimension three. By the argument in (ii), if $B\otimes\theta\in\mathcal Q$ with $B,\theta\neq0$, then $B$ has rank one. Fix $B\in\mathcal B$ of rank at least two, and $A_0$ with $\mathcal B=\ang{A_0,B}$. Then $\mathcal Q\cap(B\otimes X^*)=0$, so
\[ \mathcal Q=\{A_0\otimes\theta+B\otimes G\theta:\theta\in X^*\} \]
for some $G\in\End X^*$. Let $\mathcal R\subset Y^*$ be the span of all contractions $\Phi(p,\cdot)$, $\Phi\in\mathcal Q$, $p\in P$. The elements of $Y$ annihilated by $\mathcal R$ are killed by all letters, as $J^3=0$. So $b=\dim\soc N\ge v+u-\dim\mathcal R$, and it suffices to show $\dim\mathcal R\le3$.

Decompose $X^*$ into Jordan chains of $G$. Let $\theta_1,\theta_2,\dots$ be a chain for the eigenvalue $c$, $G\theta_1=c\theta_1$, $G\theta_2=c\theta_2+\theta_1$, and put $A_1=A_0+cB$. Then $A_1\otimes\theta_1\in\mathcal Q$, so $A_1=\lambda^2$ up to a factor, and $\lambda\otimes\theta_1\in Y^*$. If the chain has length one, it contributes this one element to $\mathcal R$. Otherwise $\lambda^2\otimes\theta_2+B\otimes\theta_1\in\mathcal Q$. Contraction with $p\in\ker\lambda$ gives $B(p,\cdot)\otimes\theta_1\in Y^*$. If $B(p,\cdot)\notin\CC\lambda$, then $\Sym^2\ang{\lambda,B(p,\cdot)}\otimes\theta_1\subset\mathcal Q$ and $\dim\mathcal B\ge3$, a contradiction. So $B=\lambda\lambda'$ with $\lambda'$ independent of $\lambda$. The contractions of the second element are spanned by $\lambda\otimes\theta_1$ and $\lambda\otimes\theta_2+\frac12\lambda'\otimes\theta_1$. If the chain had a third vector, contraction of $\lambda^2\otimes\theta_3+\lambda\lambda'\otimes\theta_2$ with an element of $\ker\lambda$ would give $\lambda\otimes\theta_2\in Y^*$, hence $\lambda'\otimes\theta_1\in Y^*$, and again $\Sym^2\ang{\lambda,\lambda'}\otimes\theta_1\subset\mathcal Q$. So each chain of length $c$ has $c\le2$ and contributes at most $c$ to $\dim\mathcal R$.
\end{proof}

\subsection{More derivations}
\begin{lemma}\label{m5}
\begin{enumerate}
\item[(i)] Let $\mathcal J$ be the space of those elements of $J\cdot\End_A(N)$ that map $N$ into $J^2N$. Then $t\ge s+\dim\mathcal J-i$.
\item[(ii)] If $v=zl$ then $t\ge s+z^2l-i$.
\item[(iii)] If $v=zl-1$ then $t\ge s-i+(z^2-z+1)l-z$, or $l\ge2$ and $t\ge s-i+2z^2-z-2+l$.
\item[(iv)] Let $c$ be the least integer with $\binom{c+1}2\ge l$, and $c\ge2$ if $J^3\ne0$. Then
\[ t\ge s-r+c+\Bigl(zb-z\tbinom r2-\kappa+\max(m+u,\,ru-v_2)\Bigr)_+ . \]
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For $F\in\End_A(K)$ and $p\in P$ the formulas $\Delta(k)=pFk$, $\Delta(y)=F[p,y]$ define a derivation of $\g$, by the computation in Lemma~\ref{insertion}(ii). So all elements of $J\cdot\End_A(K)$ are restrictions to $K$ of derivations of $\g$. With the derivations killing $K$ and Lemma~\ref{marked} we get
\begin{equation}\label{eq:m5}
 s+D-r\le t
\end{equation}
if the restrictions to $K$ of derivations $\g\to K$ form a space of dimension at least $D$.
The $r-i$ letters of a complement of $I$ are independent modulo $\mathcal J$. So $D=r-i+\dim\mathcal J$ is possible.

(ii), (iii) Let $\mathcal R$ be the kernel of $A\otimes X\to N$ for a choice of lifts, and $\mathcal R_2=\mathcal R\cap(J^2\otimes X)$, of dimension $zl-v$. As in Lemma~\ref{full}, $J\mathcal R\subset\mathcal R_2$, and if $M\in\End X$ and $1\otimes M$ preserves $\mathcal R_2$, then $pM\in\End_A(N)$ for $p\in J$, so $J^2M\subset\mathcal J$. If $\mathcal R_2=0$ we get $J^2\otimes\End X$ of dimension $z^2l$.

Let $\mathcal R_2=\CC c$, $c=\sum c_k\otimes\xi_k$ for a basis $\xi_k$ of $X$. If $c=\epsilon\otimes\xi$, then a space of dimension $z^2-z+1$ of matrices $M$ preserves $\CC c$. An element of $J^2\otimes\End X$ acts by zero on $N$ only if it has values in $\mathcal R_2$. So $\dim\mathcal J\ge(z^2-z+1)l-z$. Otherwise the $c_k$ span a space of dimension $c'\ge2$, and $l\ge2$. For $Q=\sum Q_k\otimes\xi_k\in\mathcal R$ and $p\in J$ write $pQ=\varphi_Q(p)c$. For $Q,Q'\in\mathcal R$
\[ \varphi_{Q'}(Q_k)c_{k'}=Q_kQ'_{k'}=\varphi_Q(Q'_{k'})c_k . \]
Given $k$, choose $k'$ with $c_{k'}\notin\CC c_k$. So $\varphi_{Q'}(Q_k)=0$. Thus all coefficients $Q_k$ kill $\mathcal R$, and $Q_kM\in\End_A(N)$ for all $M$. If $\varphi_Q(p)=1$ for some $p,Q$, then $pQ_kM=c_kM$. So $\mathcal J$ contains $\ang{c_k}\otimes\End X$ and $J^2$, and $\dim\mathcal J\ge c'z^2+(l-c')-z\ge2z^2-2+l-z$. If all $\varphi_Q$ vanish, then $J\mathcal R=0$, all $pM$ are in $\End_A(N)$, and $\dim\mathcal J\ge z^2l-z$.

(iv) A linear map $\varphi\colon K/JK\to Z(\g)$ commutes with the letters and its products with them are zero. It is the restriction of a derivation of $\g$ that maps $\g$ into $K$ if the cocycle $\varphi([\tilde p,\tilde p'])$ is a coboundary. Its class is in the image of $H^2(P,Z(\g))\to H^2(P,K)$. Let $D_1$ be the dimension of this image. It is the rank of $H_2(P;N)\to H_2(P;X)=\Lambda^2P\otimes X$. In the exact sequence
\[ H_2(P;N)\to\Lambda^2P\otimes X\to H_1(P;JN)\to H_1(P;N)\to P\otimes X\to Y \]
the map $H_1(P;N)\to P\otimes X$ has rank $a$. So
\[ D_1=z\tbinom r2-\dim H_1(P;JN)+\mu-a=z\tbinom r2+\kappa-\dim H_1(P;JN). \]
The module $JN$ has $u$ generators. So $\dim H_1(P;JN)\ge u+r-1$ by Lemma~\ref{module}, and it is at least $ru-v_2$, the dimension of the kernel of $P\otimes Y\to V_2$. At least $zb-D_1$ independent $\varphi$ extend to derivations. They kill $JK$. Let $c_1$ be the dimension of the space of restrictions of the elements of $J$ to $JK$. These are also restrictions of derivations by Lemma~\ref{insertion}(ii). So $D=(zb-D_1)_++c_1$ is possible in \eqref{eq:m5}. The product of two elements of $J$ depends only on their restrictions to $JK$. So $\binom{c_1+1}2\ge l$. If $J^3\ne0$, there is a letter $p$ with $p^3\ne0$, and $p,p^2$ are independent on $JK$.
\end{proof}

\begin{lemma}\label{m6}
Let $a_2<r$. Then $J^2$ is spanned by products of at least two elements of $S$, and $J^2\End_S(N)\subset J^2$. So $J^2$ is the direct sum of the spaces $J^2\pi_\chi$, where $\pi_\chi$ are the projections of $N$ onto the weight spaces of $T_0$. If $z_S=z$, then $v\le(z-\tau)l$.
\end{lemma}
\begin{proof}
Suppose the products of two elements of $S$ do not span $J^2$ modulo $J^3$. Then for general $S$ there is a nonzero form in $\mathcal B$ divisible by $\lambda_S$. Each form has at most two linear factors. So $\dim\PP(\mathcal B)\ge\dim\PP(P^*)$ and $a_2\ge r$. Hence modulo products of higher length a product of $x$ with another letter can be replaced by products of pairs of elements of $S$. Applying this repeatedly to products of length $c$, for $c=2,3,\dots$, we get the first claim.

Let $p\in S$, $F\in\End_S(K)$, and choose a lift $\tilde p\in H$. As in the proof of Lemma~\ref{gen}, $\Delta(k)=pFk$, $\Delta(y)=F[\tilde p,y]$ is a derivation of $H$ with values in $K$. The derivations $\ad x|_H+\varepsilon\Delta$ are nilpotent: $pF$ maps $S^cK$ to $S^{c+1}K$, so on the layers $S^cK/S^{c+1}K$ they act as $x$. They define nilpotent laws in which $K$ is an abelian ideal with abelian quotient. For small $\varepsilon$ the law is isomorphic to $\g$. Then its derived ideal is $K$, and the square of the radical of its operator algebra has dimension $l$. This square contains the products of elements of $S$, hence $J^2$. So it is equal to $J^2$. So $p'(x+\varepsilon pF)\in J^2$ and $p'pF\in J^2$ for $p'\in S$. This gives $J^2F\subset J^2$, and the statement for $N$ by transposition.

The $\pi_\chi$ commute with $S$. Let $N_\chi=\pi_\chi N$. By Lemma~\ref{m1}(ii) there are at least $\tau+1$ of them, and if $z_S=z$ each is generated over $S$ by at most $z-\tau$ elements. So $\dim J^2N_\chi\le(z-\tau)\dim J^2\pi_\chi$.
\end{proof}

\begin{lemma}\label{block}
Let $s+l\ge r$, $\nu=2$, $a_2<r$, $z_S=z$ and $b<2r-3$. Then $z\ge3$, and $b\geq r-1$. If $z=3$ then $b-1\le\max(3,2l-v)$.
\end{lemma}
\begin{proof}
As $b<\binom r2-\binom{r-2}2$, we have $j\le1$ by Lemma~\ref{m1}(v), and $t\ge r=m+1$ gives $e\ge2$. So $j=1$, $e=2$, $b\ge r-1$, and $x$ acts on $K/H'$ by one Jordan block of size two. Let $K=\bigoplus K_\chi$ be the decomposition into weight spaces of $T_0$. There are at least two characters, one is trivial, and we write $K_0$ for its weight space. Choose $T_0$-invariant lifts of $S$. Then $H'$ is spanned by $SK$ and elements of $K_0$. So $K/H'$ contains $K_\chi/SK_\chi\neq0$ for each $\chi\ne0$.

Consider the blocks $x_{\chi\psi}\colon K_\psi\to K_\chi$ of $x$. For $p\in S$ the operator $px\in J^2$ preserves the decomposition, by Lemma~\ref{m6}. So for $\chi\ne\psi$ the image of $x_{\chi\psi}$ lies in the common kernel $K^S$ of $S$. It has dimension $z_S=z$, so it is $Z(\g)$, which is contained in $H'$ by Lemma~\ref{centerin}. So the action of $x$ on $K/H'$ preserves the weight spaces. A single Jordan block is indecomposable. Hence there is exactly one nontrivial character. Let $M$ be its weight space. Then $K_0\subset H'$ and $K/H'=M/SM$.

Suppose $\dim M^S=1$. Then $M^*$ is generated by one element over $S$. So every endomorphism of $M^*$ that commutes with $S$ is a polynomial in the elements of $S$. Hence $x_{MM}$ acts on $M/SM$ by a scalar, which is zero. This is false. So $\dim M^S\ge2$, and $z=\dim M^S+\dim K_0^S\ge3$.

Let $z=3$. Then $\dim M^S=2$ and $\dim K_0^S=1$. As $T_0$ has only one nontrivial character, $\dim T_0=1$. So the weights $\theta_1,\dots,\theta_m$ of $T$ on a basis $p_1,\dots,p_m$ of weight vectors of $S$ are independent. The module $N_0=K_0^*$ is generated over $S$ by one weight vector $n_0$, of weight $-\chi_0$ say. Different monomials in the $p_k$ have different weights. So those with $p^\alpha n_0\ne0$ give a basis of $N_0$, and the maximal ones among them a basis of the common kernel of $S$ on $N_0$. This is the dual of $K_0/SK_0$. Since $K_0\subset H'$, the weights on $K_0/SK_0$ are sums $\theta_k+\theta_{k'}$ with $k\ne k'$. So for each maximal monomial $\chi_0=\sum\alpha_k\theta_k+\theta_{k'}+\theta_{k''}$ with $k'\ne k''$. So all maximal monomials have the same degree. If it is $0$ there is one. If it is $1$ there are at most three, since $\chi_0$ involves at most three $\theta$'s. If it is at least two, their number is at most $v_0=\dim J^2N_0$. By Lemma~\ref{m6} $J^2=J^2\pi_0\oplus J^2\pi_M$. Here $\dim J^2\pi_0=v_0$, as $N_0$ is generated by one element, and $\dim J^2M^*\le2(l-v_0)$. So $v\le2l-v_0$. Altogether $\dim K_0/SK_0\le\max(3,2l-v)$. Finally $H'+JK=K_0+JK$ has codimension $j=1$ in $K$, so $b-1=\dim(K_0+JK)/JK\le\dim K_0/SK_0$.
\end{proof}

\begin{lemma}\label{fourchar}
The case $z=r=3$, $\nu=2$, $z_S=4$, $s+l=5$, $a_2<3$ is impossible.
\end{lemma}
\begin{proof}
Here $m=2$ and $\dim T_0\ge3$. So the four characters on $N/SN$ are different. Each weight space $N_\chi$ is generated over $S$ by one element, and each $K_\chi^S$ is a line. As in the last proof the diagonal blocks of $x$ act by scalars on $K_\chi/SK_\chi$, and the other blocks have image in $K^S$. The space $K^S$ has dimension four and contains $Z(\g)\subset H'$. So its image in $K/H'$ has dimension at most one, and lies in one weight space. So in $K/H'$ the map $x$ is block triangular with scalars in the diagonal blocks. These are zero, since $x$ is nilpotent, and $x$ has rank at most one on $K/H'$. But $e\ge t-m+1\ge4$, so $j\ge3>m$, a contradiction.
\end{proof}

\subsection{Bounds for the second homology}
\begin{lemma}\label{m7}
For $c=2,3$ let $k_c'$ be a lower bound for the dimension of the kernel of $\Lambda^cW\otimes X\to\Lambda^{c-1}W\otimes Y$. Put $M=(wu-z\binom w2+k_2')_+$ and $F=(\binom w2u-z\binom w3+k_3')_+$. Then $M\le\dim\mathcal Q$ and
\begin{equation}\label{eq:bl}
 \beta\ge\max\Bigl(r-1+s,\ z\tbinom r2-r(u+v)+\max(v,M)+F+iM\Bigr).
\end{equation}
This holds also with $W$ replaced by $P$, $i$ by $0$, and $k'_2=k_3'=0$. If $z=2$ and $s=0$, then $\beta=\binom{r+1}3$ and $b=r-1$. Moreover
\begin{equation}\label{eq:bu}
 \beta\le r^2+z\dim N-r-l,\qquad \beta\le\dim\mathcal N-rl-r-l .
\end{equation}
\end{lemma}
\begin{proof}
The bound \eqref{eq:bl} is proved as in Lemma~\ref{chains}; there the coefficient $2$ is $z$. We have $\beta\ge\mu-z$, since the kernel of a surjection of a free module of rank $\mu$ onto the module of relations has rank $\mu-z$. Let $z=2$, $s=0$. Then $N$ is a module of finite length over the local ring of the affine space $P^*$ at the origin with two generators and $r+1$ relations. So it is resolved by the Buchsbaum--Rim complex \cite{BR}, \cite[A2.6]{Ei}, which is minimal. Its second term has rank $\binom{r+1}3$, and its last one, the $r$-th, has rank $r-1$. The latter is $\dim\operatorname{Tor}_r(N,\CC)=\dim\soc N=b$. The first inequality in \eqref{eq:bu} is Lemma~\ref{normalizer}(iii). Indeed a pair $(k,a)\in\mathcal S$ is determined by $a$ and the images under $k$ of lifts of a basis of $X$. The second one is Lemma~\ref{normalizer}(i).
\end{proof}

Let $C_0$ be a bound for the dimension of the space of pairs $(\alpha,\gamma)\in\End W\times\End Y$ compatible with $W\otimes X\to Y$. As in Lemma~\ref{normbound}, whose proof is valid for all $z$,
\begin{equation}\label{eq:nz}
 \dim\mathcal N\le C_0+\min\bigl(uv,w(i+l)\bigr)+z\dim N .
\end{equation}
For $z=2$ we use the number $C_0$ of Lemma~\ref{pencil}(i) and the following refinement.

\begin{lemma}\label{layers}
Let $z=2$. Put $v'=v$ if $q=u$ and $v'=\lceil v/2\rceil$ otherwise. In \eqref{eq:nz} $\min(uv,w(i+l))$ can be replaced by the minimum $C_1$ of $uv$, $w(i+l)$ and $(u-\epsilon_+)v+\epsilon_+(i+l-v')$, and by $\min(C_1,v)$ if $i=0$, $q=u$, $v=l$ and $\eta=0$. If $\delta>0$ the bound can be lowered by one.
\end{lemma}
\begin{proof}
If $\delta>0$, the general rank $q$ drops at a finite nonempty set of points of $\PP(X)$. The group $\mathcal N$ preserves it. So the action of $\operatorname{Lie}\mathcal N$ on $X$ lies in a proper subspace of $\gl(X)$, and the images of the lifts of $X$ cost at most $2\dim N-1$.

Let $\mathcal K\subset\operatorname{Lie}\mathcal N$ be the space of elements that kill lifts $\tilde X$ of $X$ and act by zero on $W$ and $Y$. Put $V_c=J^cN$, $\mathcal K_c=\{k\in\mathcal K:k(JN)\subset V_c\}$ and $B_c=\{a\in J:aN\subset V_c\}$. So $\mathcal K=\mathcal K_2$ and $B_2=I+J^2$. We have seen in the proof of Lemma~\ref{normbound} that for $k\in\mathcal K_c$ one has $[k,J]\subset B_c$ and $k(J^2N)\subset V_{c+1}$. So $\mathcal K_c/\mathcal K_{c+1}$ embeds into the space of maps $G\colon Y\to V_c/V_{c+1}$, and for $p\in J$ the pair
\[ (G(px_0),G(px_1))\in\Hom(X,V_c/V_{c+1})\cong(V_c/V_{c+1})^2 \]
belongs to the image $D_c$ of $B_c/B_{c+1}$, because $k(p\xi)=[k,p]\xi$ for $\xi\in\tilde X$. Here $x_0,x_1$ is any basis of $X$. We take it general. The space $B_c/B_{c+1}$ embeds into $\Hom(X,V_c/V_{c+1})$, and $\sum_c\dim D_c=i+l$. Let $q_c$ be the rank of the evaluation $D_c\to V_c/V_{c+1}$ at $x_1$, or at $x_0$. As $J^c\subset B_c$ and $J^c\tilde X$ spans $V_c$, $2q_c\ge\dim V_c/V_{c+1}$. If $q=u$, then $J\tilde x_0=JN$, hence $J^c\tilde x_0=V_c$ and $q_c=\dim V_c/V_{c+1}$. So $\sum_cq_c\ge v'$.

Consider a right block with $Y_0=\ang{f_0,\dots,f_{\epsilon-1}}$, and put $g_k=G(f_k)$ for $0\le k<\epsilon$. Then $(g_0,0)$, $(g_1,g_0),\dots,(g_{\epsilon-1},g_{\epsilon-2})$, $(0,g_{\epsilon-1})$ belong to $D_c$. So there are at most $\dim D_c-q_c$ parameters for $g_k$ if $g_{k-1}$ is given. The values of $G$ on the remaining $u-\epsilon_+$ basis vectors of $Y$ are at most $(u-\epsilon_+)\dim V_c/V_{c+1}$ parameters. The sum over $c$ is the bound in the lemma.

Let $i=0$, $q=u$, $v=l$, $\eta=0$. Then $\sum\dim D_c=\sum q_c=v$, so the evaluations at $x_0$ and $x_1$ are bijective on $D_c$, and $D_c$ is the graph of a linear map $\Gamma_c$. In a right block we get $g_0=0$, then $g_1=0$, and so on. There are no left blocks. On the regular part, where $A_{x_0}=1$ and $A_{x_1}$ is a Jordan matrix $\Lambda$, we have $G\Lambda=\Gamma_cG$. As $\eta=0$ there is one Jordan block for each eigenvalue, so $\Lambda$ has a cyclic vector, and $G$ is determined by its value there. This gives $\sum_c\dim V_c/V_{c+1}=v$ parameters.
\end{proof}

For $z=3$ we use the pencil given by two general vectors $\xi_1,\xi_2$ of $X$. Let $W_1$ be their common kernel in $W$, $\dim W_1=w-w_0$, and let $Y_0\subset Y$ be the span of the images, $\dim Y_0=u_0$. Then $W/W_1\otimes\ang{\xi_1,\xi_2}\to Y_0$ is a pencil of general rank $q$ as in Section~\ref{ss:pencils}.
\begin{lemma}\label{pairs}
Let $z=3$. Then $2w_0\ge w+q$ and $2u_0\ge u+q$. Let $C_0'$, $k_2$, $k_3$ be the numbers of Lemma~\ref{pencil} for this pencil, and $o=w-w_0$. Then we may take
\[ C_0=\min\bigl(C_0'+wo+u(u-u_0),\,w^2,\,u^2\bigr), \]
\[ k_2'=\max\bigl(\lceil\tfrac32K_2\rceil,3\tbinom{w-q}2\bigr),\quad K_2=k_2+o(2w_0-u_0)+2\tbinom o2, \]
\[ k_3'=\max\bigl(\lceil\tfrac32K_3\rceil,3\tbinom{w-q}3\bigr),\quad K_3=k_3+ok_2+\tbinom o2(2w_0-u_0)+2\tbinom o3 . \]
\end{lemma}
\begin{proof}
Let $\xi_1,\xi_2,\xi_3$ be a general basis. The common kernels of $\xi_1,\xi_2$ and of $\xi_1,\xi_3$ have intersection zero and lie in the kernel of $\xi_1$, of dimension $w-q$. So $2o\le w-q$. The spans of the images of these two pairs have sum $Y$, and their intersection contains the image of $\xi_1$. So $2u_0-q\ge u$.

A compatible pair $(\alpha,\gamma)$ preserves $W_1$ and $Y_0$. If it induces zero on $W/W_1$ and $Y_0$, then $\alpha$ has values in $W_1$ and $\gamma$ kills $Y_0$. Each of $\alpha,\gamma$ determines the other. This gives $C_0$.

The kernel of $\Lambda^cW\otimes\ang{\xi_1,\xi_2}\to\Lambda^{c-1}W\otimes Y$ has dimension at least $K_c$. This follows by sorting according to the number of factors in $W_1$. Let $\mathcal K$ be the kernel of $\Lambda^cW\otimes X\to\Lambda^{c-1}W\otimes Y$. For the three pairs of basis vectors these kernels have the same dimension $K$, and they are the kernels of the three coordinate projections $\mathcal K\to\Lambda^cW$. Since $\mathcal K$ embeds into the product of the three images, $\dim\mathcal K\le3(\dim\mathcal K-K)$. So $\dim\mathcal K\ge\frac32K$. Finally $\mathcal K$ contains $\Lambda^c(\ker\xi_k)\otimes\xi_k$ for $k=1,2,3$.
\end{proof}

We also use these facts, which hold for all $z$: $u\le zw$; $\max(w,u)\le zq$ and $q\le\min(w,u)$, since $z$ general vectors of $X$ have no common kernel and their images span $Y$; $i+l\le zv$ by \eqref{eq:il}; $v\le zl$; and $v\le l$ if $q=u$, because then one general vector of $X$ generates $JN$ under $J$. Finally $b\le\min(\binom r2,\dim K-1)$, and $b\ge v$ if $J^3=0$, since then $J^2N\subset\soc N$.

\subsection{Center of dimension at least four}
\begin{proposition}\label{rmany}
$z\le3$.
\end{proposition}
\begin{proof}
Let $z\ge4$. By Lemma~\ref{m3}(ii) and $v_2\le zl$
\begin{equation}\label{eq:many}
 (z-2)\tbinom r2\le rs+zl .
\end{equation}
By Lemma~\ref{m1} $s+l\le(\nu+1)m-1$, $s+l\le m+\nu z-1$, and $\nu=3$ implies $\binom{r+1}2\le4(r-1)-1$, so $r\le5$.

Let $r\ge20$. Then $\nu=2$. If $r<z$, then \eqref{eq:many} gives $(z-2)\binom r2\le z(3m-1)<3zm$ and $r<6z/(z-2)\le12$. So $r\ge z$, and $(z-2)m/2\le s+l\le\min(3m-1,m+2z-1)$. The first bound gives $z<8$, and the second one $m\le(4z-2)/(z-4)\le18$ if $z>4$. So $z=4$. Then $s+l\le r+6$, and \eqref{eq:many} gives $r-1\le s+4l/r\le r+6-l+l/5$. So $l\le8$. Also $s\le r+6-l$ and $\kappa\ge0$ give $u\ge3(r-1)-s\ge2r-9+l$. We compare the lower bound \eqref{eq:bl}, with $W$ replaced by $P$, and the first upper bound in \eqref{eq:bu}. The difference is
\[ \tbinom r2(4+u)-r(u+v)+v-4\tbinom r3-\bigl(r^2+4(4+u+v)-r-l\bigr). \]
It increases with $u$ and decreases with $v\le4l$. For $u=2r-9+l$ and $v=4l$ it equals, with $c=l-1$ and $y=r-14$,
\[ c\bigl(\tfrac12y^2+\tfrac{17}2y+6\bigr)+\tfrac13y^3+10y^2+\tfrac{245}3y+103>0 . \]
This is a contradiction. So $r\le19$.
\begin{calculation}\label{calc:many}
There are no integers $r,z,\nu,l,s,u,v,b$ with $3\le r\le19$, $z\ge4$, $\nu\in\{2,3\}$, $l\ge1$, $b\ge2$ that satisfy Lemma~\ref{m1}(i)--(vi) for some $z_S,e,j$, \eqref{eq:many}, $u\le rz$, $v\le zl$, $\kappa\ge0$, $ru-z\binom r2\le\kappa+v$, $b\le\min(\binom r2,\dim K-1)$, the inequality between \eqref{eq:bl} with $W$ replaced by $P$ and the first bound in \eqref{eq:bu}, and the lower bounds for $t$ in Lemma~\ref{m5}(ii) and (iv) with $i\le r$, $v_2\leq v$. By Lemma~\textup{\ref{m1}(iv)} $z\le\nu(m+s)$, so this is a finite list.
\end{calculation}
This excludes the remaining values of $r$.
\end{proof}

\subsection{Center of dimension three and class at least five}
\begin{proposition}\label{rthree}
If $z=3$ then $J^3=0$ and $r\le46$.
\end{proposition}
\begin{proof}
Let $z=3$ and $r\ge47$. Then $\nu=2$, $z_S\le6$, and $s+l\le m+5=r+4$. Put $u=r+c$. From $\kappa\ge0$ we get $s\ge r-2-c$ and $l\le c+6$. Let $c\ge0$. As in the proof of Proposition~\ref{rmany} the difference of \eqref{eq:bl} and \eqref{eq:bu} is smallest for $v=3l$, $l=c+6$, and is then
\[ (5+c)\tbinom r2-2r^2-(4c+20)r-8c-39 . \]
This increases with $c$ and $r$ and is $8$ for $c=0$, $r=47$. This is a contradiction. Let $c<0$. Then $z_S=3$ by Lemma~\ref{m1}(vi), $s+l\le m+2=r+1$ and $l\le c+3\le2$. So $s\ge r-2-c\ge r-1$ and $s+l\ge r$. Moreover $b<\dim K\le3+(r-1)+6<2r-3$. By Lemma~\ref{block} $r-1\le b\le1+\max(3,2l-v)\le4$, a contradiction. So $r\le46$.

\begin{calculation}\label{calc:threehigh}
Let $z=3$, $3\le r\le46$ and $J^3\ne0$. All integers $(r,i,l,s,u,v,q,b,z_S,\nu)$ with $n\ge8$ are listed that satisfy the conditions of Lemmas~\ref{m1}, \ref{m2}, \ref{m3}, \ref{m5}, the last statement of Lemma~\ref{m6} when $l-1<r$, the facts before Proposition~\ref{rmany}, and for which there are numbers $w_0,u_0,\rho,\sigma,\epsilon_\pm,\delta,\eta$ of a pencil such that $M\le\kappa+v_2$ and the bounds of Lemmas~\ref{m7} and \ref{pairs} and \eqref{eq:nz} for $\beta$ are compatible. Here $v_2$ is replaced by its upper bound in Lemma~\ref{m3}(iv), except that in the condition of Lemma~\ref{m3}(iii) only $v_2\le v-1$ is used. There are $204$ solutions, and $r\le9$. For each solution and each value $a_2\in\{1,\dots,l-1\}$ with $\max(1,v-3(l-a_2))\leq\min(v-1,3a_2)$ at least one of the following holds: $\kappa=0$, $a_2=1$, $b<u$; or $\kappa=0$, $a_2=2$, $v-3(l-a_2)>3$; or the hypotheses of Lemma~\ref{block} are satisfied and $b-1>\max(3,2l-v)$; or the hypotheses of Lemma~\ref{fourchar} are satisfied.
\end{calculation}
Here $v_2$ satisfies $v-3(l-a_2)\le v_2\le\min(v-1,3a_2)$ and $v_2\geq1$. So Lemmas~\ref{m4}(i), (ii), \ref{block} and \ref{fourchar} exclude all solutions.
\end{proof}
The case $z=3$, $J^3=0$ is treated in Section~\ref{sec:four}.

\subsection{Center of dimension two and many letters}
\begin{proposition}\label{rlarge}
If $z=2$ then $r\le15$.
\end{proposition}
\begin{proof}
Let $z=2$ and $r\ge16$. Then $\nu=2$, $z_S\le4$ and $t\le r+2$. If $u<r$ then $z_S=2$ and $t\le q+1$ by Lemmas~\ref{m1}(vi) and \ref{m2}, and $\kappa\ge0$ gives $s\ge r-1-u$. So
\begin{equation}\label{eq:lmax}
 l\le l_0=\begin{cases}q+u-r+2&(u<r)\\r+2&(u\ge r)\end{cases}\ \le2u-r+2,\qquad r\le2u+1 .
\end{equation}
By the first inequality in Lemma~\ref{pencil}(ii) and $\epsilon_+\ge\rho$ we can take $k_2'=4\binom\rho2+\eta$, $k_3'=5\binom\rho3+\rho\eta$ in Lemma~\ref{m7}. On the other hand
\[ \dim\mathcal S\le\min(r^2,C_0+wi)+2\dim N . \]
Indeed, suppose that $(k,a)\in\operatorname{Lie}\mathcal S$, $k$ kills lifts of $X$, and the induced maps on $W$ and $Y$ are zero. Then $[k,p]\in I$ for $p$ in a complement of $I$ in $P$. These elements determine $k$, as in Lemma~\ref{normbound}, and $k$ determines $a$. With Lemma~\ref{normalizer}(iii) we obtain
\begin{equation}\label{eq:large}
 r(r-1)-r(u+v)+v+F+iM\le\min(r^2,C_0+wi)+2(2+u+v)-r-l .
\end{equation}
The left side minus the right side decreases with $v$. With $v=2l$ or $v=l$ it decreases with $l$. So we may put $l=l_0$, and $v=l_0$ if $q=u$, $v=2l_0$ otherwise. We may also put $\delta=q-\rho-\sigma$ in $C_0$, and let $\eta$ be any integer with $0\le\eta\le\binom\delta2$.

\emph{Let $u\ge40$.} We claim $F\ge\frac1{12}(u^3-4u)$. Let $g(w)=\binom w2u-2\binom w3$. Then $g(w+1)-g(w)=w(u-w+1)$. We have $w\ge u/2$. So for $w\le u$ the value $g(w)$ is at least that at $\lceil u/2\rceil$, which is $\frac1{12}(u^3-4u)$ for even $u$ and $\frac1{24}(u^2-1)(2u+3)$ for odd $u$. Let $w=u+c$, $0\le c\le u$. Then $\rho\ge c$ and
\[ F\ge g(w)+5\tbinom c3=\tfrac16u^3-\tfrac12c^2(u-c)+\tfrac12u^2+\tfrac32c(u-c)-\tfrac23u+c . \]
As $c^2(u-c)\le\frac4{27}u^3$, this is at least $\frac5{54}u^3-\frac13u$. This proves the claim. With $r^2$ on the right side and $M\ge0$, \eqref{eq:large}, $v\le2l$ and \eqref{eq:lmax} give
\[ \tfrac1{12}(u^3-4u)\le ru+(2r+1)l+2u+4\le r(5u+3-2r)+4u+6\le\tfrac18(5u+3)^2+4u+6 . \]
For $u=40+c$ the left side minus the right side, multiplied by $24$, is $2c^3+165c^2+3406c+69>0$. This is a contradiction.

\emph{Let $u\le39$.} Then $r\le79$.
\begin{calculation}\label{calc:large}
For $16\le r\le79$, $1\le u\le39$ and all $q,w$ with $\max(w,u)\le2q$, $q\le w\leq r$, $q\le u$, $2w\geq u$, $\rho+\sigma\le q$, $l_0\ge1$, these are $124645$ cases, and for all $\eta$ with $0\le\eta\le\binom\delta2$, the left side of \eqref{eq:large} minus the right side is at least $29$.
\end{calculation}
This proves the proposition.
\end{proof}

\subsection{Center of dimension two and at most fifteen letters}
\begin{calculation}\label{calc:tworows}
Let $z=2$ and $3\le r\le15$. All integers $(r,i,l,s,u,v,q,b,z_S,\nu)$ with $n\ge8$ are listed that satisfy the conditions of Lemmas~\ref{m1}, \ref{m2}, \ref{m3}, \ref{m5}, the last statement of Lemma~\ref{m6} when $l<r$, or $l=r$ and $J^3\ne0$, the facts before Proposition~\ref{rmany}, and for which there are numbers $\rho,\sigma,\epsilon_\pm,\delta,\eta$ with \eqref{eq:kron}, $0\le\eta\le\binom\delta2$ and $t-1$ at most \eqref{eq:vis} if $z_S=2$, such that $M\le\kappa+v_2$ and the bounds for $\beta$ in Lemmas~\ref{m7}, \ref{pencil} and \ref{layers} are compatible. Again $v_2$ is replaced by its upper bound.
\begin{enumerate}
\item[(a)] For $J^3\ne0$ there are $30$ solutions. In $25$ of them, for each possible $a_2$, the hypotheses of Lemma~\ref{block} hold or Lemma~\ref{m4}\textup{(i)}, \textup{(ii)} is violated. The other five, and the possible values of the numbers of the pencil, are in Table~\ref{tab:five}.
\item[(b)] For $J^3=0$ there are $97$ solutions, and $r\le6$.
\end{enumerate}
\end{calculation}
\begin{table}[ht]
\caption{The five remaining cases with $z=2$, $R=0$ and class at least five. Here $\mu=s+r+1$ and $M$ is the number in Lemma~\ref{m7}.}\label{tab:five}
\begin{tabular}{@{}ccccccccll@{}}
\toprule
$r$&$i$&$l$&$s$&$u$&$v$&$q$&$b$&$(\epsilon_+,\epsilon_-,\delta,\eta;M)$& excluded by\\ \midrule
$3$&$0$&$2$&$0$&$2$&$2$&$2$&$2$&$(1,0,1,0;1)$&Lemma~\ref{cube}(ii)\\
$3$&$2$&$2$&$0$&$2$&$3$&$1$&$2$&$(0,1,0,0;2)$&Lemma~\ref{cube}(iii)\\
$4$&$0$&$2$&$1$&$3$&$2$&$3$&$3$&$(2,0,1,0;1)$, $(1,0,2,0;2)$&Lemma~\ref{cube}(i), (iv)\\
$4$&$1$&$3$&$0$&$3$&$4$&$2$&$3$&$(1,1,0,0;3)$&quadratic forms\\
$4$&$0$&$3$&$0$&$4$&$4$&$3$&$3$&$(1,2,0,0;4)$, $(2,1,0,0;4)$&quadratic forms\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{twohigh}
If $z=2$ then $J^3=0$.
\end{proposition}
\begin{proof}
It remains to exclude the cases in Table~\ref{tab:five}.

\emph{First row.} Here $h=3$, $u=h-1$, $v=2$, $\mu=4=h+1$. By Lemma~\ref{cube}(ii) $\dim\mathcal N\le13$ and $\beta\ge4$. But \eqref{eq:bu} gives $\beta\le13-6-5=2$.

\emph{Second row.} Here $\mu=4$, and $\mu=6$ by Lemma~\ref{cube}(iii).

\emph{Third row.} Here $h=4$, $u=3$, $v=2$, $\mu=6$. In Lemma~\ref{cube}(i) $c\ne0$ gives $\mu\ge7$. So $c=0$ and $\beta\ge11$. By Lemma~\ref{cube}(iv) $\dim\mathcal N\le24$. But \eqref{eq:bu} gives $\dim\mathcal N\ge11+8+6=25$.

\emph{The last two rows.} Since $\kappa=s+u-3$, we have $M-\kappa=3$, and $v_2\ge3$ by Lemmas~\ref{m3}(i) and \ref{m7}. As $l=3$ and $J^3\ne0$, $a_2\le2$. The space $V_2^*\subset\mathcal Q$ consists of pairs $(Q_0,Q_1)$ of symmetric forms, the values at the basis vectors $x_0,x_1$ of $X$, and both $Q_0,Q_1$ belong to $\mathcal B$. They are forms on $W$, as $Y^*\subset W^*\otimes X^*$. The condition $\Phi\in P^*\otimes Y^*$ means that the relations of $W\otimes X\to Y$ hold in each argument. For a right block with basis $e_0,\dots,e_\epsilon$ and a left block with basis $c_0,\dots,c_{\epsilon'-1}$ of its first space they are
\begin{gather*}
 Q_1(e_0,\cdot)=0,\quad Q_0(e_\epsilon,\cdot)=0,\quad Q_0(e_k,\cdot)=Q_1(e_{k+1},\cdot)\ (0\le k<\epsilon),\\
 Q_1(c_k,\cdot)=Q_0(c_{k+1},\cdot)\ (0\le k<\epsilon'-1).
\end{gather*}
So $Q_0(e_k,e_{k'})=Q_1(e_{k+1},e_{k'})=Q_0(e_{k+1},e_{k'-1})$, and continuing we reach zero. So $Q_0$ and $Q_1$ vanish on pairs of vectors of the right block.

Let $\epsilon'=1$, $\epsilon\le2$. The pair is given by $Q_0(c_0,c_0)$, $Q_1(c_0,c_0)$ and the numbers $h_k=Q_0(e_k,c_0)=Q_1(e_{k+1},c_0)$, $0\le k<\epsilon$. Since $v_2\ge3>\epsilon$, there is a nonzero pair in $V_2^*$ with all $h_k=0$. So the form $c_0^{*2}$ belongs to $\mathcal B$. There is also a pair with $h\ne0$. The values of $Q_0$ and $Q_1$ at $(e_k,c_0)$, $k=0,\dots,\epsilon$, are the vectors $(h_0,\dots,h_{\epsilon-1},0)$ and $(0,h_0,\dots,h_{\epsilon-1})$, which are independent. So $Q_0,Q_1,c_0^{*2}$ are three independent elements of $\mathcal B$, a contradiction.

Let $\epsilon'=2$, $\epsilon=1$. Then $Q_0(e_0,c_1)=Q_1(e_0,c_0)=0$, $Q_0(e_0,c_0)=Q_1(e_1,c_0)=Q_0(e_1,c_1)=0$ and $Q_1(e_1,c_1)=Q_0(e_0,c_1)=0$. So the forms live on the left block, and their values at $(c_0,c_0),(c_0,c_1),(c_1,c_1)$ are $(y_0,y_1,y_2)$ and $(y_1,y_2,y_3)$. Since $a_2\le2$, there is a nonzero linear equation that is satisfied by both triples for all elements of $V_2^*$. It gives two independent equations for $(y_0,\dots,y_3)$. So $v_2\le2$, a contradiction.
\end{proof}
So for $R=0$ only the class four is left, with $z=2$ and the numbers in Calculation~\ref{calc:tworows}(b), or with $z=3$.
\section{Class four}\label{sec:four}

In this section $\g$ is a rigid algebra of dimension $n\ge8$ with $K=\g'$ abelian and of class four, so $J^3=0$ and $l\ge1$. By Propositions~\ref{r2}, \ref{rmany}, \ref{rthree}, \ref{rlarge} and \ref{twohigh} every rigid $\g$ with abelian derived ideal and $n\ge8$ is of this kind, and one of the following holds:
\begin{itemize}
\item $z=3$, $R=0$, $r\le46$;
\item $z=2$, $R>0$, and the numbers of $\g$ are in Calculation~\ref{calc:redundant};
\item $z=2$, $R=0$, and the numbers of $\g$ are in Calculation~\ref{calc:tworows}(b).
\end{itemize}

\subsection{The laws}\label{ss:laws4}
Put $V=J^2N$. Then $J V=0$. Choosing complements we identify
\[ K=X^*\oplus Y^*\oplus V^*,\qquad K_1=X^*=Z(\g),\quad K_2=X^*\oplus Y^*=\{k\in K:[\g,[\g,k]]=0\}. \]
With lifts of $P$ the law is given by the action, which consists of
\[ M\in\Hom(Y^*,P^*\otimes X^*),\quad C\in\Hom(V^*,P^*\otimes Y^*),\quad B\in\Hom(V^*,P^*\otimes X^*), \]
and by the three components $\omega,\psi,\gamma$ of the bracket $\Lambda^2P\to K$ in $X^*,Y^*,V^*$. We write $p\cdot$ for the values of $M,C,B$ at $p\in P$, and $\wedge$ for the product of forms on $P$ combined with composition. The Jacobi identity is equivalent to
\begin{equation}\label{eq:four}
 M\wedge C=0,\qquad C\wedge\gamma=0,\qquad M\wedge\psi+B\wedge\gamma=0 .
\end{equation}
The first equation has values in $\Lambda^2P^*\otimes\Hom(V^*,X^*)$, the second one in $\Lambda^3P^*\otimes Y^*$, and the third one in $\Lambda^3P^*\otimes X^*$. All solutions are nilpotent laws for which $K$ is an abelian ideal with abelian quotient. For $\g$ the map $M$ is injective and is the inclusion $Y^*\subset P^*\otimes X^*$, $C$ is injective with image $V^*=V_2^*\subset\mathcal Q$, and $\gamma\colon\Lambda^2P\to V^*$ is onto, since $[\g,K]\subset K_2$. If $\gamma_s$, $s=1,\dots,v$, are the coordinates of $\gamma$ with respect to a basis of $V^*$, this means that they are independent.

Let $\mathcal G$ be the group of linear automorphisms of the space $\g$ that preserve the flag $K_1\subset K_2\subset K\subset\g$. It acts on the solutions of \eqref{eq:four}. Its unipotent radical does not change $M,C,\gamma$. So it acts on these tensors through $\GL(P)\times\GL(X)\times\GL(Y)\times\GL(V)$, and
\[ \dim\mathcal G=r^2+z^2+u^2+v^2+G_0,\qquad G_0=zu+zv+uv+r\dim K . \]

\begin{lemma}\label{fixdata}
Let $\mathcal D$ be some of the tensors $M,C,\gamma$ of $\g$, and $\mathcal G_{\mathcal D}\subset\mathcal G$ their stabilizer. Let $\mathcal L$ be the variety of all laws \eqref{eq:four} for which these tensors are the same as for $\g$.
\begin{enumerate}
\item[(i)] The laws in $\mathcal L$ isomorphic to $\g$ form one orbit of $\mathcal G_{\mathcal D}$, and this orbit is open in $\mathcal L$.
\item[(ii)] If all components of $\mathcal L$ through $\g$ have dimension at least $f$, then $\dim\Der\g\le\dim\mathcal G_{\mathcal D}-f$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\g_1\in\mathcal L$ and let $\phi\colon\g\to\g_1$ be an isomorphism. Then $\g_1'\subset K$, $K_1\subset Z(\g_1)$ and $K_2\subset\{k\in K:[\g_1,[\g_1,k]]=0\}$. The dimensions are the same as for $\g$, so these are equalities, and $\phi\in\mathcal G$. As the tensors in $\mathcal D$ are determined by the law and the flag, $\phi\in\mathcal G_{\mathcal D}$. The orbit is open since the orbit of $\g$ in $N_n$ is open. In particular $\Aut\g\subset\mathcal G_{\mathcal D}$, and the orbit has dimension $\dim\mathcal G_{\mathcal D}-\dim\Aut\g$.
\end{proof}
On the other hand Lemma~\ref{insertion}(iii) gives
\begin{equation}\label{eq:need}
 \dim\Der\g\ge n+\mu-z+R(z-1)+l .
\end{equation}

\begin{lemma}\label{fixCg}
Let $c$ be the dimension of the span of the rows of $C$, that is, of the smallest subspace $Y_C^*\subset Y^*$ with $C\in\Hom(V^*,P^*\otimes Y_C^*)$. Let $o=r-1$ if $v<\binom r2$ and $o=0$ otherwise. Then
\[ \dim\Der\g\le r^2-o+u(u-c)+z^2+G_0-\Bigl(rz(u+v)+(z+u)\tbinom r2-z\min\bigl(rc,\,v\tbinom r2\bigr)-z\tbinom r3\Bigr). \]
\end{lemma}
\begin{proof}
Fix $C$ and $\gamma$. An element of the stabilizer of $(C,\gamma)$ in $\GL(P)\times\GL(Y)\times\GL(V)$ is determined on $V$ by its part $g_P$ in $\GL(P)$, because $\gamma$ is onto. The element $g_P$ preserves the $v$-dimensional space $\ang{\gamma_1,\dots,\gamma_v}\subset\Lambda^2P^*$. If $v<\binom r2$, the orbit of this subspace has dimension at least $r-1$. This is proved as in Lemma~\ref{z1bounds}(iii), since $\Lambda^2P^*$ is irreducible. If $g_P=1$, then $C$ is fixed by the part in $\GL(Y)$, which acts on $Y_C^*$ trivially. This leaves $u(u-c)$ parameters. The unknowns are $M,B,\psi,\omega$. The first equation in \eqref{eq:four} is linear in $M$ and involves only the restriction of $M$ to $Y_C^*$, so it is equivalent to at most $z\min(rc,v\binom r2)$ equations. The last one gives $z\binom r3$. The second one is satisfied. Now use Lemma~\ref{fixdata} and Krull's theorem.
\end{proof}

\subsection{Center of dimension three}
\begin{calculation}\label{calc:threefour}
Let $z=3$, $3\le r\le46$, $J^3=0$. All integers $(r,i,l,s,u,v,q,b,z_S,\nu)$ with $n\ge8$ that satisfy the conditions listed in Calculation~\ref{calc:threehigh}, with $J^3=0$ in place of $J^3\ne0$, and $b\ge v$ are enumerated. There are $297$ solutions, and $r\le9$. Those for which \eqref{eq:need} and Lemma~\ref{fixCg} are compatible for some $c\in\{1,\dots,u\}$ have
\[ (r,l,s,u,v,b)\in\{(3,1,2,2,1,2),\ (4,2,2,4,3,3),\ (5,2,3,5,3,4),\ (5,2,3,5,4,4)\} . \]
\end{calculation}
\begin{proposition}\label{fourthree}
$z=2$.
\end{proposition}
\begin{proof}
Let $z=3$. In all four cases $\kappa=s+u-2(r-1)=0$, and $a_2=l$, $v_2=v$. The second and the third case contradict Lemma~\ref{m4}(iii), as $b<u$. The last one contradicts Lemma~\ref{m4}(ii). In the first case $n=9$. By the proof of Lemma~\ref{m4}(i) there is $p\in P$ such that every letter is the sum of a multiple of $p$, an element of $J^2$ and an operator that kills $JN$. So $C=c_0\otimes y_1$ with $c_0\in P^*$, $y_1\in Y^*$, and $C\wedge\gamma=0$ gives $\gamma=c_0\wedge d_0$, where we drop the one-dimensional factor $V^*$. Fix $C$ and $\gamma$. An element of $\gl(P)\times\gl(Y)\times\gl(V)$ in the stabilizer preserves $\CC c_0$, $\ang{c_0,d_0}$ and $\CC y_1$, which are $2+1+1$ conditions, and the scalars satisfy two more equations. So this stabilizer has dimension $14-6=8$, and $\dim\mathcal G_{\mathcal D}=8+9+11+18=46$. The unknowns $M,B,\psi,\omega$ have $18+9+6+9=42$ coordinates. The equation $M(y_1)\wedge c_0=0$ amounts to $6$ equations, and the last equation in \eqref{eq:four} to $3$. So $\dim\Der\g\le46-33=13$. But by \eqref{eq:need} $\dim\Der\g\ge n+r-1+s+l=14$.
\end{proof}

\subsection{Center of dimension two: counts}
From now on $z=2$. Let $I_P\subset P$ be the space of letters that act by zero from $X$ to $Y$. So $\dim I_P=i+R=:i_P$ and $P/I_P=W$, $w=r-i_P$. The pencil $W\otimes X\to Y$ has a \emph{type}: the lists of the indices of its right and left blocks, and for its regular part the collection of partitions which give the sizes of the Jordan blocks for each eigenvalue. Let $\Delta_c$ be the rank of $\Lambda^cW\otimes X\to\Lambda^{c-1}W\otimes Y$, and let $\Sigma$ be the dimension of the stabilizer of $M$ in $\gl(P)\times\gl(X)\times\gl(Y)$. It is $i_Pr$ plus the dimension of the stabilizer of the pencil in $\gl(W)\times\gl(X)\times\gl(Y)$.

\begin{lemma}\label{fourbounds}
Let $z=2$. Each of the following numbers is an upper bound for $\dim\Der\g$.
\begin{enumerate}
\item[(i)] $\dim\mathcal G-\bigl(2ru+ruv+2rv+\binom r2\dim K-2v\binom r2-(u+2)\binom r3\bigr)$.
\item[(ii)] If $v=1$: the larger one of the numbers $\dim\mathcal G-\bigl(2ru+2r+(u+2)\binom r2-2\binom r3+f\bigr)$ for $f=u$ and for $f=2u-2r+3$.
\item[(iii)] If the pencil has at most three eigenvalues, then $v\le uw-\Delta_2$ and
\[ \dim\Der\g\le\Sigma+v^2+G_0-\Bigl(v(uw-\Delta_2)+2rv+\tbinom r2\dim K-(u+2)\tbinom r3+\sum_{c=0}^3\tbinom{i_P}c\Delta_{4-c}\Bigr). \]
\item[(iv)] Let $\Gamma$ be the space of all $\gamma\in\Lambda^2P^*\otimes V^*$ with $C\wedge\gamma=0$, and $E_C\subset\Lambda^3P^*\otimes X^*$ the span of all $M\wedge\psi$ and all $B\wedge\gamma$ with $\gamma\in\Gamma$. Let $\Sigma_C$ be the dimension of the stabilizer of $(M,C)$ in $\gl(P)\times\gl(X)\times\gl(Y)\times\gl(V)$. Then
\[ \dim\Der\g\le\Sigma_C+G_0-\dim\Gamma-(u+2)\tbinom r2-2rv+\dim E_C ,\qquad \Sigma_C\le\Sigma. \]
Moreover $\dim E_C\le2\binom w3+2i_P\binom w2+g\binom{i_P}2$, where either $g=u$ and $\dim\Gamma\ge1$, or $g=2w$ and $\dim\Gamma\ge\max(i_P,1)$. In the second case one may take $g=\min(2w,u+v)$ if $v\le2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) is Lemma~\ref{fixdata} with no tensor fixed. The bracket in the formula is the number of unknowns minus the number of equations in \eqref{eq:four}.

(ii) Here $C\in P^*\otimes Y^*$ and $\gamma\in\Lambda^2P^*$. The second equation says that every row of $C$ divides $\gamma\ne0$. So $C$ has rank one or two. The pairs $(C,\gamma)$ with $C=c_0\otimes y_1$, $\gamma=c_0\wedge d_0\ne0$ form a smooth irreducible variety of dimension $(r+u-1)+(r-1)$. Those with $C=c_1\otimes y_1+c_2\otimes y_2$ of rank two and $\gamma\in\CC c_1\wedge c_2$ form one of dimension $2(r+u-2)+1$. Over these varieties the first equation has values in a vector bundle of rank $2(r-1)$, with fiber $(c_0\wedge P^*)\otimes X^*$, or $2(2r-3)$, with fiber $(c_1\wedge P^*+c_2\wedge P^*)\otimes X^*$. The unknowns $M,B,\psi,\omega$ have $2ru+2r+(u+2)\binom r2$ coordinates, and the third equation has $2\binom r3$ components. All laws isomorphic to $\g$ with the given flag belong to the same one of these two families. So the proof of Lemma~\ref{fixdata} applies.

(iii) Fix $M$. By the first equation $C$ is a map $V^*\to\mathcal Q$, and $\dim\mathcal Q=uw-\Delta_2$. In the second equation $M\wedge(C\wedge\gamma)=\pm(M\wedge C)\wedge\gamma=0$. So its values lie in the kernel of $M\wedge\colon\Lambda^3P^*\otimes Y^*\to\Lambda^4P^*\otimes X^*$. This map is dual to $\Lambda^4P\otimes X\to\Lambda^3P\otimes Y$, and sorting by the number of factors in $I_P$ we find that its rank is $\sum_c\binom{i_P}c\Delta_{4-c}$. Three points of $\PP(X)$ can be moved to any other three. So the numbers depend only on the type.

(iv) Fix $M$ and $C$. Then $\gamma$ varies in $\Gamma$, and the third equation has values in the fixed space $E_C$. Since $C$ is injective, an element of the stabilizer is determined on $V$ by the other parts. So $\Sigma_C\le\Sigma$.

For $p'\in I_P$ and $p\in P$ the first equation gives $pC(p')=p'C(p)=0$, and $C(p')=0$ as $M$ is injective. So the coordinates $C^s_j\in P^*$ of $C$, where $1\leq s\le v$ and $1\leq j\le u$, lie in $W^*$. Choose a complement of $I_P$ and sort by the degree in $I_P^*$. The component of $\gamma$ in $\Lambda^2I_P^*$ satisfies $\sum_sC^s_j\otimes\gamma_s=0$ for all $j$. Since $C$ is injective, it is zero. So $E_C$ has components of degree $0,1,2$ only. Let $\mathcal A\subset W^*\otimes V^*$ be the space of tuples $(a_s)$ with $\sum_sa_s\wedge C_j^s=0$ for all $j$, and $\mathcal Y\subset W^*$ the span of the entries of its elements. The component of $\Gamma$ of degree one is $\mathcal A\otimes I_P^*$. So the part of $E_C$ of degree two lies in $(Y^*+\mathcal Y\otimes X^*)\otimes\Lambda^2I_P^*$. If $\mathcal A=0$ we have $g=u$, and $\Gamma\ne0$ since $\gamma\neq0$. Otherwise $\dim\Gamma\ge i_P$ and $g=2w$.

It remains to show $\dim(Y^*+\mathcal Y\otimes X^*)\le u+v$ if $\mathcal A\ne0$, $v\le2$. Let $M_j\in W^*\otimes X^*$ be the basis of $Y^*$ and $Q_s=\sum_jC^s_j\otimes M_j$. These are independent elements of $\mathcal Q\subset\Sym^2W^*\otimes X^*$, and their contractions belong to $Y^*$. Suppose first that the entries of each element of $\mathcal A$ are proportional. Let $(c_sa)\in\mathcal A$ with $a\ne0$ and $(c_s)\ne0$. Then $\sum_sc_sC_j^s\in\CC a$ for all $j$. So $\sum c_sQ_s=a^2\otimes\theta$ with $\theta\ne0$, and $a\otimes\theta\in Y^*$. Let $(c'_sa')$ be another element. If $a,a'$ are independent, then $(c_s),(c'_s)$ are proportional, since otherwise the sum does not have proportional entries. But then $a^2\otimes\theta$ and $a'^2\otimes\theta'$ are proportional, which is impossible. So $\mathcal Y=\CC a$ and the dimension is at most $u+1$. Now let $v=2$ and $(a_1,a_2)\in\mathcal A$ with $L=\ang{a_1,a_2}$ of dimension two. Modulo $L$ the equations $a_1\wedge C^1_j+a_2\wedge C_j^2=0$ give $C^s_j\in L$. So $Q_s\in\Sym^2L\otimes X^*$. The contractions of $Q_1,Q_2$ span a subspace of $Y^*\cap(L\otimes X^*)$ of dimension at least two, since otherwise $Q_1,Q_2$ are multiples of one tensor $a^2\otimes\theta$. The $C^s_j$ span $L$: if $C_j^s=c_j^sa$ for all $s,j$, then $(c_j^1a_1+c_j^2a_2)\wedge a=0$ for all $j$, and as $C$ is injective, $a_1,a_2\in\CC a$. So all elements of $\mathcal A$ with independent entries have entries in the same space $L$. For an element $(c_sa)$ we have $a^2\otimes\theta\in\Sym^2L\otimes X^*$, so $a\in L$. Hence $\mathcal Y=L$ and the dimension is at most $u+4-2$.
\end{proof}

\begin{calculation}\label{calc:four}
The solutions of Calculations~\ref{calc:redundant} and \ref{calc:tworows}(b) give $166$ different lists $(r,u,v,i_P,q,e_0)$, where $e_0=\mu-2+R+l$ is the number in \eqref{eq:need}. For the corresponding $(w,u,q)$ there are $172$ types of pencils and $1262$ pairs of a type and a list. The numbers $\Sigma$ and $\Delta_c$ were computed for one pencil of each type, by exact rank computations over $\QQ$. In all but $30$ pairs one of the bounds in Lemma~\ref{fourbounds} is smaller than $n+e_0$. The remaining ones are as follows, where $(1^c)$ denotes one eigenvalue with $c$ blocks of size one.
\begin{enumerate}
\item[(a)] $u=w\in\{3,4\}$, $v=2$, and the pencil is $(1^u)$. Bound \textup{(iv)}, with $\Sigma$ in place of $\Sigma_C$, exceeds $n+e_0$ by at most $2$ if $u=3$ and by at most $3$ if $u=4$.
\item[(b)] $u=2$, and the type, $v$ and $r$ are in Table~\ref{tab:small}.
\end{enumerate}
\end{calculation}
If the pencil has four or more eigenvalues, (iii) was not used. In (iv) only $\Sigma$ enters, and this does not depend on the eigenvalues as long as they are different: the image of the stabilizer in $\gl(X)$ has codimension $\min(3,\text{number of eigenvalues})$, and the kernel is the space of endomorphisms of the pencil, whose dimension was computed in the proof of Lemma~\ref{pencil}(i).

\begin{table}[ht]
\caption{The remaining types with $u=2$. Here $x_0,x_1$ is a basis of $X^*$, $M_1,M_2$ is a basis of $Y^*\subset W^*\otimes X^*$, and $x,y,p$ are independent covectors. The last column is the general element of $\mathcal Q\subset P^*\otimes Y^*$, written as the pair of its coordinates.}\label{tab:small}
\begin{tabular}{@{}lllccl@{}}
\toprule
type & $M_1$ & $M_2$ & $v=1$ & $v=2$ & $\mathcal Q$\\ \midrule
left block of index one & $xx_0$ & $xx_1$ & $r=3,4,5$ & $r=3,4,5$ & $(\alpha x,\beta x)$\\
$(1^2)$ & $xx_0$ & $yx_0$ & $r=3,4,5$ & $r=5$ & $(\alpha x+\beta y,\beta x+\gamma y)$\\
two eigenvalues & $xx_0$ & $y(x_0+x_1)$ & $r=3,4$ & & $(\alpha x,\beta y)$\\
one Jordan block & $xx_0+yx_1$ & $yx_0$ & $r=3,4$ & & $(\alpha y,\alpha x+\beta y)$\\
right block and $(1)$ & $xx_0+yx_1$ & $px_0$ & $r=3,4$ & & $(0,\alpha p)$\\
\bottomrule
\end{tabular}
\end{table}

In case (a) the map $M$ identifies $Y^*$ with $W^*\otimes\theta$ for one $\theta\in X^*$, and $\mathcal Q=\Sym^2W^*\otimes\theta$. The stabilizer of $M$ maps onto $\GL(W)$. So $\Sigma_C=\Sigma-o_C$, where $o_C$ is the dimension of the orbit of the plane $V^*\subset\Sym^2W^*$ under $\GL(W)$. The closure of this orbit contains a closed orbit, hence a plane fixed by a Borel subgroup. Such a plane is spanned by weight vectors and contains $x^2$, where $x$ is the highest weight vector of $W^*$. The second weight vector is mapped by the raising operators into $\CC x^2$, so the plane is $\ang{x^2,xy}$ with the second weight vector $y$. Its orbit consists of the flags $\ang x\subset\ang{x,y}$ and has dimension $(u-1)+(u-2)=2u-3$. So $o_C\ge2u-3$, which is $3$ for $u=3$ and $5$ for $u=4$. This excludes case (a).

\begin{calculation}\label{calc:seven}
In the following cases of Table~\ref{tab:small} the numbers in Lemma~\ref{fourbounds}(iv) were computed exactly for the stated $C$. In the last column \emph{needed} is the least value of $n+e_0$ in the lists with this type, $r$ and $v$. In each case the upper bound for $\dim\Der\g$ is smaller.
\begin{center}
\begin{tabular}{@{}lccccccc@{}}
\toprule
type & $r$ & $v$ & $C$ & $\Sigma_C$ & $\dim\Gamma$ & $\dim E_C$ & bound $<$ needed\\ \midrule
right block and $(1)$ & $4$ & $1$ & $(0,p)$ & $10$ & $3$ & $8$ & $11<13$\\
left block & $4$ & $2$ & $\mathcal Q$ & $17$ & $6$ & $6$ & $13<15$\\
left block & $5$ & $2$ & $\mathcal Q$ & $25$ & $8$ & $12$ & $11<17$\\
$(1^2)$ & $5$ & $1$ & $xy$ & $20$ & $1$ & $12$ & $14<16$\\
$(1^2)$ & $5$ & $1$ & $x^2$ & $21$ & $4$ & $15$ & $15<16$\\
$(1^2)$ & $5$ & $2$ & $x^2,y^2$ & $20$ & $8$ & $18$ & $12<17$\\
$(1^2)$ & $5$ & $2$ & $x^2,xy$ & $21$ & $8$ & $18$ & $13<17$\\
\bottomrule
\end{tabular}
\end{center}
\end{calculation}
These choices of $C$ are all possibilities up to the group. For the block types $\dim\mathcal Q=v$. For $(1^2)$ the space $V^*$ is a line or a plane in $\Sym^2\ang{x,y}$; a line is given by a form of rank one or two, and a plane is the annihilator of a line in the dual space.

\subsection{The small laws}
There remain the types of Table~\ref{tab:small} with $r=3$, $v=1$; with $r=4$, $v=1$, except the last one; the left block with $r=5$, $v=1$; and the left block with $r=3$, $v=2$. We now fix all three tensors $M,C,\gamma$.

\begin{lemma}\label{forms}
Up to the action of $\mathcal G$, $(M,C,\gamma)$ is one of the following. The tensor $M$ is as in Table~\ref{tab:small}. If $v=1$, then $C=(C_1,C_2)$ is one of
\[ \begin{array}{ll}
 \text{left block: }(x,0);& \text{$(1^2)$ and two eigenvalues: }(x,0),\ (x,y);\\
 \text{one Jordan block: }(0,y),\ (y,x);\quad & \text{right block and $(1)$: }(0,p).
\end{array} \]
If $C_1,C_2$ are independent then $\gamma=C_1\wedge C_2$. Otherwise let $a$ span $\ang{C_1,C_2}$. Then $\gamma=a\wedge d$, where $d$ is a covector independent of $W^*$, or $d\in W^*$ is determined modulo $a$ and up to a factor; in the case of a right block we can take $d\in\{x,y\}$. If $v=2$, then $C$ is the identity of $x\otimes Y^*$ and $\gamma=(x\wedge y,x\wedge p)$ for a basis $x,y,p$ of $P^*$.
\end{lemma}
\begin{proof}
The form of $\mathcal Q$ in Table~\ref{tab:small} follows by writing out $\sum_jC_j\wedge M_j=0$. For $v=1$, $C$ is a nonzero element of $\mathcal Q$ up to a factor.

For the left block, $\GL(X)$ with the corresponding change of $Y^*$ acts transitively on the pairs $(\alpha,\beta)\ne0$. For $(1^2)$, $\GL(W)$ acts on the forms $\alpha x^2+2\beta xy+\gamma y^2$. For two eigenvalues scale $x$ and $y$ together with $M_1$ and $M_2$, and if $\alpha=0$ interchange the two blocks. For one Jordan block, if $\alpha\ne0$, replace $x$ by $x+\lambda y$ and $M_1$ by $M_1+\lambda M_2$. This preserves the form of $M$, adds $2\lambda\alpha$ to $\beta$, and we can reach $\beta=0$.

The equation $C\wedge\gamma=0$ says that $C_1,C_2$ divide $\gamma$. This gives the form of $\gamma$ up to a factor. Multiplying $X^*,Y^*,V^*$ by one scalar fixes $M,C$ and multiplies $\gamma$ by it. If $d\notin W^*$, we can take $d$ as one of the basis covectors outside $W^*$. In the case of the right block $a=p$ and $d\in\ang{x,y}$ up to a factor. Replacing $x$ by $x-\lambda y$ and $x_1$ by $x_1+\lambda x_0$ does not change $M$ and $C$. So we can take $d=x$ or $d=y$.

Let $v=2$. Then $V^*=\mathcal Q=x\otimes Y^*$ and $x\wedge\gamma_s=0$. So $\gamma_1=x\wedge y$, $\gamma_2=x\wedge p$ with $x,y,p$ independent.
\end{proof}

For given $(M,C,\gamma)$ the third equation in \eqref{eq:four} is linear in $(B,\psi,\omega)$. So the laws with these tensors form an affine space $\mathcal L=\g_1+F$, where $F$ is the linear space of solutions of $M\wedge\psi+B\wedge\gamma=0$. By Lemma~\ref{fixdata} the group $\mathcal G_{\mathcal D}$ has an open orbit on $\mathcal L$ if $\g\in\mathcal L$. For $\g_1\in\mathcal L$ let $A_{\g_1}\colon\operatorname{Lie}\mathcal G_{\mathcal D}\to F$ be the evaluation $D\mapsto D\cdot\g_1$. It depends on $\g_1$ in an affine way.

\begin{lemma}\label{grid}
Let $\g_1\in\mathcal L$, and let $f_1,\dots,f_k\in F$ induce a basis of $F/\im A_{\g_1}$. Let $r_j$ be the rank of the linear part $B_j\colon D\mapsto D\cdot f_j$. If the rank of $A_{\g_1}+\sum t_jB_j$ is smaller than $\dim F$ for all integers $t_j$ with $0\le t_j\le r_j$, then $\mathcal G_{\mathcal D}$ has no open orbit on $\mathcal L$.
\end{lemma}
\begin{proof}
The map $\mathcal G_{\mathcal D}\times\CC^k\to\mathcal L$, $(g,t)\mapsto g(\g_1+\sum t_jf_j)$ has a surjective differential at $(1,0)$. So it is dominant, and an open orbit contains a point $\g_1+\sum t_jf_j$. At this point some minor of size $\dim F$ of $A_{\g_1}+\sum t_jB_j$ is not zero. Each minor is a polynomial in $t_1,\dots,t_k$ of degree at most $r_j$ in $t_j$, as the exterior powers of $B_j$ above the $r_j$-th vanish. If it vanishes at all the given integer points, it is zero.
\end{proof}

\begin{calculation}\label{calc:small}
Lemma~\ref{forms} gives $24$ normal forms in the remaining cases. The program takes $d$ from all vectors with coordinates $0,\pm1$ and so treats $22$ further triples, each equivalent to one of the $24$. For these $46$ triples $(M,C,\gamma)$ the space $F$ and $\operatorname{Lie}\mathcal G_{\mathcal D}$ were computed over $\QQ$.
\begin{enumerate}
\item[(a)] For $31$ of them the hypothesis of Lemma~\ref{grid} holds. This uses $2653$ points $t$ altogether. Among the $24$ normal forms there are $15$ of this kind.
\item[(b)] For each of the other $15$ there is a law $\g_1\in\mathcal L$ with integral coordinates such that $A_{\g_1}$ is onto. For this law there are an ideal $I_1$, a line in $Z(\g_1)$, and an alternating bilinear map $\varphi\colon\g_1/I_1\times\g_1/I_1\to I_1$, such that $\g_1+\varphi$ is a Lie law and has a smaller center or a derivation algebra of smaller dimension than $\g_1$.
\end{enumerate}
\end{calculation}

\begin{proposition}\label{nofour}
There is no rigid $\g$ with the properties stated at the beginning of this section.
\end{proposition}
\begin{proof}
Only the small laws are left. Suppose $\g\in\mathcal L$ for one of the triples. Then $\mathcal G_{\mathcal D}$ has an open orbit on $\mathcal L$, which consists of laws isomorphic to $\g$. This excludes the triples in (a). For those in (b) the orbit of $\g_1$ is also open in the irreducible variety $\mathcal L$. So the two orbits are equal and $\g\cong\g_1$. The terms of second order of the Jacobi identity for $\g_1+s\varphi$ vanish, because $\varphi$ has values in $I_1$ and vanishes if one argument is in $I_1$. As the identity holds for $s=0$ and $s=1$, it holds for all $s$. These laws have the same quotient by $I_1$ and the same action on $I_1$ as $\g_1$, so they are nilpotent. The dimensions of the center and of the derivation algebra for general $s$ are at most those for $s=1$. So this is a motion, a contradiction.
\end{proof}

\section{Conclusion}\label{sec:conclusion}
\begin{proof}[Proof of Theorem~\ref{main}]
Suppose that the orbit of $\g$ is open in $N_n$, $n\ge7$, and that $K=\g'$ is abelian. For $n=7$ this contradicts Proposition~\ref{dim7}. Let $n\ge8$. By Theorems~\ref{class3}, \ref{cyclic} and Lemma~\ref{b2} the class of $\g$ is at least four, and $b\ge2$, $r\ge3$. By Theorem~\ref{zone} $z\ge2$. If $R>0$, then $z=2$ and $\g$ has class four by Proposition~\ref{r2}. If $R=0$, then $z\le3$ by Proposition~\ref{rmany}, and $\g$ has class four by Propositions~\ref{rthree} and \ref{twohigh}, with $r\le46$ and $r\le15$ respectively. Proposition~\ref{nofour} excludes all these cases; for $z=3$ see Proposition~\ref{fourthree}.
\end{proof}
\section{The exact calculations}\label{sec:calc}

The programs are in the ancillary folder and are run together by \texttt{bash run.sh}. They need Python with NumPy, SymPy and python-flint and take less than a minute in total on an ordinary computer. All arithmetic is exact, over $\ZZ$ or $\QQ$, and no calculation modulo a prime is used. Each program stops with an error if a number differs from the one stated in this paper. The random choices in the programs, which are used only to find explicit points, are fixed by seeds.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Calculation & Program & Used for\\
\midrule
\ref{calc:three}, \ref{calc:two} & \path{lowclass.py} & class three\\
\ref{calc:laws} & \path{lowclass.py} & Jacobi identities of four lines of laws\\
\ref{calc:zone}, \ref{calc:fam}, \ref{calc:sclass}, \ref{calc:six} & \path{actions.py} & one-dimensional center\\
\ref{calc:split} & \path{actions.py} & one action with $z=2$ and $r>\dim J/J^2$\\
\ref{calc:redundant}, \ref{calc:five} & \path{redundant.py} & $r>\dim J/J^2$\\
\ref{calc:many}, \ref{calc:threehigh}, \ref{calc:large}, \ref{calc:tworows} & \path{minimal.py} & $r=\dim J/J^2$\\
\ref{calc:threefour} & \path{minimal.py} & class four, $z=3$\\
\ref{calc:four}, \ref{calc:seven} & \path{classfour.py} & class four, $z=2$, counts\\
\ref{calc:small} & \path{laws.py} & class four, $z=2$, small laws\\
\bottomrule
\end{tabular}
\end{center}

The program \path{minimal.py} also checks the polynomial identities that are used for large $r$ in Section~\ref{sec:minimal}.

\section*{Availability and use of AI}
\emph{Availability.} The programs are in the folder \path{papers/metabelian/ancillary} of the author's own public repository
\begin{center}
\url{https://github.com/paglijoh-code/gap-algebras-three-forms}.
\end{center}

\emph{Use of AI.} The results were discovered with AI research tools directed by the author. The text of this paper and the programs were written mainly by AI tools. AI systems also searched the literature and checked the proofs. An AI referee rederived every step of an earlier version of the proof, apart from the cited theorems, and found no gap. A second AI referee, who had not written the text, rederived the proofs of the present version and repeated its calculations with programs of its own, whose ranks were computed modulo a large prime. It found one step with a case missing, which does not occur, and asked for small corrections. All were made. Parts of the proof were also written out a second time by a separate AI system. The case lists for one-dimensional center and for the small laws of class four agree in both versions.

\emph{Reading.} The author has read the abstract and the introduction, and relies on the exact computations and on checks by AI systems for the rest. No person has checked the proofs line by line. There has been no peer review by a journal.

\emph{Formal proof.} The theorems of this paper are not formalized.

\end{document}